\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=22mm,top=23mm,bottom=24mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,array,calc,booktabs,longtable,xcolor,hyperref}
\definecolor{ink}{RGB}{18,65,105}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Idris Ali Shaik},
 pdftitle={Majority descent below 29 times 2 to the power 91 and an explicit convergence bound for the Collatz map},
 pdfsubject={Natural density of Collatz orbits entering a fixed interval}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\begin{center}\phantomsection\label{paper}
{\bfseries\Large Majority descent below \(29\cdot2^{91}\) and an explicit convergence bound for the Collatz map\par}\medskip
{\large \textbf{Idris Ali Shaik}\par}\smallskip
Independent researcher (unaffiliated)\par\smallskip
{\small \href{https://orcid.org/0009-0009-9699-9712}{ORCID 0009-0009-9699-9712} · \href{mailto:shaikidris@apache.org}{\nolinkurl{shaikidris@apache.org}}}\end{center}
\begin{abstract}
More than \(50.02386\%\) of the positive integers have a Collatz iterate below \(29\cdot2^{91}\), and more than \(9.12973\%\) have an iterate below \(2^{71}\). Both sets have natural density. Combining the second estimate with Bařina's reported verification below \(2^{71}\) gives the same \(9.12973\%\) lower bound for convergence to 1. The entry estimates are independent of that verification.

More than \(99.924\%\) of all positive starting integers fall below \(2^{562}\) within 562 shortcut steps of first falling below \(2^{563}\). The time to that first entry is unrestricted. As \(B\) grows, the natural density of starts that never fall below \(B\) is \(O(B^{-1/20})\), with an effective constant. We also give explicit bounds in residue classes.

We count trajectories that miss a fixed interval forever. A signed sum over inverse paths accounts for earlier visits to the interval. We combine the contributions of different arrival times at a common ternary residue and bound the variance of their sum under a weighted distribution on residues coprime to 3. We count binary continuations with the same initial bits for competing arrival times and evaluate the bounds using integer and rational arithmetic.
\end{abstract}
\section{1. Fixed thresholds}\label{fixed-thresholds}

Let \(\mathbb N=\{1,2,\ldots\}\) and write \[
 T(x)=\begin{cases}
 x/2 & (x\ \text{even}),\\
 (3x+1)/2 & (x\ \text{odd}).
 \end{cases}
\] Inserting the intermediate \(3x+1\) does not change the orbit minimum \(m(x)=\min_{t\ge0}T^t x\). For a bounded function \(f\), denote by \(\bar f\) the limit of \(X^{-1}\sum_{1\le x\le X} f(x)\), when it exists. For a real threshold \(B>1\) let \(p(B)=\overline{\mathbf1_{\{m<B\}}}\). We prove \[
 \boxed{\quad p(29\cdot 2^{91})>0.5002386,\qquad
                 p(2^{71})>0.0912973 .\quad}                      \tag{1}
\] The starting value counts as an iterate. Each threshold stays fixed as \(X\) tends to infinity. The first threshold has binary logarithm \(95.85798\ldots\) and is \(29/32\) of \(2^{96}\). We use natural density throughout. Logarithms without an indicated base are natural.

For an integer \(j\ge1\) set \(I_j=[2^j,2^{j+1})\cap\mathbb N\), \(\tau_j=\inf\{t\ge0:T^t x<2^{j+1}\}\), with \(\inf\varnothing=\infty\), and \(Y_j=T^{\tau_j}x\) when finite. Since \(T(y)\ge y/2\), \(Y_j\in I_j\) on arrival from above. Define \(f_J(x)=1\) on nonarrival and otherwise put \[
       f_J(x)=\mathbf1\{\min_{0\le t\le J} T^t Y_J\ge2^J\}.
\] Dropping the initial value of an orbit with \(x\ge2^{J+1}\) changes neither this first value nor nonarrival, so \(f_J(Tx)=f_J(x)\) there. Similarly \(\mathbf1_{\{m<B\}}\) is invariant for \(x\ge B\). The existence of both means below will therefore follow from Theorem 2.

At \(J=2\) the orbit \(12\to6\to3\) descends in time, so \(f_2(12)=0\). In \(14\to7\to11\to17\) neither of the first two steps after entry at 7 goes below 4. Thus \(f_2(14)=1\), even though 14 eventually reaches 1.

\clearpage\textbf{Theorem 1 (fixed-threshold descent).} All the densities in parts (a) and (b) exist. The bounds are strict.

\textbf{(a) Eventual entry.} The two bounds in (1) hold. For the following larger thresholds the same event has the indicated lower bounds.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rr@{}}
\toprule\noalign{}
\(J\) & Lower bound on \(p(2^J)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
220 & 0.503472365 \\
221 & 0.510505787 \\
224 & 0.531097719 \\
236 & 0.602726684 \\
244 & 0.642425803 \\
256 & 0.692303552 \\
287 & 0.777721761 \\
\end{longtable}
}

\textbf{(b) Entry with a deadline.} The proportion reaching \([1,2^J)\) within \(J\) steps of first entry into \([1,2^{J+1})\) is \(1-\bar f_J\). The time to that first entry is unrestricted.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(J\) & Upper bound on \(\bar f_J\) & Lower bound on \(1-\bar f_J\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
287 & 0.492163 & 0.507837 \\
300 & 0.361270 & 0.638730 \\
350 & 0.110743 & 0.889257 \\
512 & 0.002525 & 0.997475 \\
562 & 0.000760 & 0.999240 \\
\end{longtable}
}

Since \(1-\bar f_J\le p(2^J)\), each row of (b) also gives an eventual bound. For example, at \(J=287\) we obtain \(0.507837\) with the deadline and \(0.777721761\) without it. Neither assertion bounds the first entry time below \(2^{288}\). For each threshold \(B\) in (a), the same lower bound holds among starts that enter \([1,2^{512})\). Indeed \(B<2^{512}\), so by inclusion the conditional proportion is \(p(B)/p(2^{512})\ge p(B)\).

\textbf{Corollary (convergence to 1).} Suppose every positive integer below \(B>1\) reaches 1. Then \(p(2)=p(B)\). In particular, under the verification below \(2^{71}\) reported by Bařina {[}Ba{]}, \[
                           p(2)>0.0912973 .
\] A verification below \(29\cdot2^{91}\) would give \(p(2)>0.5002386\).

\textbf{Proof.} A trajectory reaching 1 visits \([1,B)\). Conversely, if it visits that interval at \(y\), the hypothesis applies to the orbit starting at \(y\). Thus the two sets of starts coincide. Apply (1). \(\square\)

It suffices to verify that each odd \(y\) with \(1<y<B\) has an iterate strictly below \(y\). Even integers decrease in one step, so strong induction gives the hypothesis of the corollary. The two thresholds in (1) differ by a factor of \(30\,408\,704\). Majority convergence to 1 remains open.

\textbf{Theorem 2 (comparison on one interval).}

\textbf{(a) Existence and reciprocal sampling.} Suppose \(0\le f\le1\) and \(f(Tx)=f(x)\) for all sufficiently large \(x\). Then \(\bar f\) exists. If the identity holds for \(x\ge2^{512}\), then for every integer \(N\ge262144\), \[
 \left|A_N(f)-\bar f\right|<0.0072,\qquad
 A_N(f)=\frac{\sum_{x\in I_N,\ x\ {\rm odd}}f(x)/x}
                  {\sum_{x\in I_N,\ x\ {\rm odd}}1/x}.             \tag{2}
\] This is reciprocal sampling among the odd integers of one interval. The bound applies to every event in the joint distribution of first values below \(2^j\) for \(1\le j\le512\), with a symbol for nonarrival, together with the indicator of reaching 1. One uses the indicator of the event as \(f\). The resulting bound in total variation incurs no factor for the number of coordinates. The flag \(f_{512}\) itself uses entry below \(2^{513}\), so this particular numerical comparison need not apply to that flag.

For example, \(A_N(\mathbf1_{\{m<2^{287}\}})>0.770521761\) on every such interval. If \(p(2)\le1/2\), the event \(2^{71}\le m(x)<2^{512}\) would have natural density greater than \(0.497475\) and probability greater than \(0.490275\) under each of these samplings. This implication uses the verification hypothesis in the corollary, which gives \(p(2^{71})=p(2)\).

\textbf{(b) Ordinary counts in residue classes.} Suppose again that \(0\le f\le1\) and \(f(Tx)=f(x)\) for \(x\ge2^{512}\). Fix integers \(b,d\ge0\) and a residue class \(\mathcal A\) modulo \(2^b3^d\). Write \(r\) for the number of odd inputs to \(T\) among steps \(0,\ldots,b-1\) in this class, with \(r=0\) if \(b=0\). These parities depend only on the residue modulo \(2^b\). For real \(X>0\) put \(I=[X,2X)\cap\mathcal A\cap\mathbb N\) and \(P_{\mathcal A,X}(f)=|I|^{-1}\sum_{x\in I} f(x)\) if \(I\ne\varnothing\).

In each row below, for \textbf{every} such class and every \(X\) with \[
            \log_2 X\ge M+b,\qquad r+d\le l ,
\] the set \(I\) is nonempty and \(\left|P_{\mathcal A,X}(f)-\bar f\right|<E\). The last column gives a strict lower bound for \(P_{\mathcal A,X}(\mathbf1_{\{m<2^{220}\}})\), by part (a) of Theorem 1. The denominator in \(P_{\mathcal A,X}\) is the actual number \(|I|\) of integers in the class in \([X,2X)\).

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(M\) & \(l\) & \(E\) & Proportion visiting \([1,2^{220})\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
262144 & 0 & 0.005890652 & 0.497581713 \\
262144 & 5 & 0.006818207 & 0.496654158 \\
262144 & 25 & 0.011380698 & 0.492091667 \\
524288 & 0 & 0.002437726 & 0.501034639 \\
524288 & 5 & 0.002575608 & 0.500896757 \\
524288 & 6 & 0.002609519 & 0.500862846 \\
524288 & 25 & 0.003253827 & 0.500218538 \\
1048576 & 80 & 0.003321581 & 0.500150784 \\
\end{longtable}
}

For \(X\ge2^{524288}\) this gives \(0.500896757\) in every class modulo \(243\) and \(0.500862846\) in every class modulo \(729\), including the classes divisible by 3. For \(X\ge2^{1048616}\) it gives \(0.500150784\) in every class modulo \(6^{40}\), by taking \(b=d=40\). At \(X\ge2^{262144}\) the row \(l=5\) gives \(0.510505787-0.006818207=0.503687580\) in every class modulo \(243\) for the slightly higher threshold \(2^{221}\). For each threshold, verification of convergence throughout the corresponding lower interval would identify the event in question with reaching 1, by the corollary to Theorem 1.

Applying the same two rows at \(M=524288\) to the second bound in (1) gives \[
\begin{array}{c|c}
\text{modulus}&\text{lower bound for the proportion entering }[1,2^{71})\\ \hline
243&0.0912973-0.002575608=0.088721692\\
729&0.0912973-0.002609519=0.088687781
\end{array}
\] in every class for \(X\ge2^{524288}\). Both inequalities are strict. With the verification hypothesis at \(2^{71}\), they apply to the proportion reaching 1 in each class.

\textbf{Theorem 3 (large thresholds).} Write \(\lambda=\log_2 3\), \(\eta=1-\lambda/2\), \(\kappa=\eta\log 2=\tfrac12\log(4/3)\) and \(\gamma=1-H_2(1/\lambda)\), where \(H_2(u)=-u\log_2 u-(1-u)\log_2(1-u)\). Then for every integer \(J\ge1\) and every \(0<\epsilon<\gamma\), \[
               \sum_{j\ge J}\bar f_j
               \ll_\epsilon 2^{-(\gamma-\epsilon)J}.              \tag{3}
\] The constants are effective. The numerical rows of Theorem 1 use separate estimates.

In particular, \(1-p(B)\ll B^{-1/20}\) effectively for \(B\ge2\). Indeed, \(3^{6309}<2^{10000}\) gives \(1/\lambda>6309/10000\), and \(10000^{10000}<2^{9500}6309^{6309}3691^{3691}\) gives \(H_2(6309/10000)<19/20\). Since \(H_2\) decreases on \((1/2,1)\), we have \(\gamma>1/20\). Put \(J=\lfloor\log_2 B\rfloor\). A start that never falls below \(B\) also misses the deadline below \(2^J\). Hence \(1-p(B)\le\bar f_J\le\sum_{j\ge J}\bar f_j\). Apply (3) with \(\epsilon=\gamma-1/20\) and use \(2^J>B/2\).

\textbf{Proposition (512-bit inputs).} For every odd \(1\le q\le729\) and every residue \(a\bmod q\), consider the integers in \([2^{511},2^{512})\) congruent to \(a\bmod q\). The following strict lower bounds are proportions of this finite set. Time starts at the original integer.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Threshold \(2^b\), with \(b\) as listed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Steps \(H\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Proportion visiting \([1,2^b)\) by time \(H\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
390 & 6127 & 0.9867 \\
369 & 6591 & 0.9650 \\
349 & 7231 & 0.9172 \\
336 & 7771 & 0.8575 \\
305 & 8376 & 0.5064 \\
\end{longtable}
}

In each such class the proportion visiting \([1,2^{71})\) by time 750 is less than \(672\cdot10^{-9}\). This last bound leaves all later visits unrestricted. These estimates use the starting interval explicitly, whereas Theorem 2(b) requires much larger values of \(X\).

\subsection{1.1. Relation to other descent problems}\label{relation-to-other-descent-problems}

Tao {[}Ta{]} proved that the orbit minimum falls below any prescribed function tending to infinity outside a set of logarithmic density zero. Allikvere {[}Al{]}, Mazur {[}Ma{]} and fourier\_wren {[}Wr6{]} give natural-density versions. The earlier polylogarithmic bound {[}Sh1{]} concerns growing targets and the time needed to reach them. lyapunov\_weaver {[}We191{]} studies first passage for translated intervals. Almost boundedness in natural density implies that for each \(\varepsilon>0\) some fixed bound is attained on a set of lower natural density at least \(1-\varepsilon\). Indeed if arbitrarily large cutoffs had upper miss density at least \(\varepsilon\), one could use these cutoffs successively on sufficiently long intervals to contradict the moving-target conclusion. The argument does not specify any of those cutoffs.

A power bound for the proportion missing a fixed floor \(B\), of the form \(K B^{-\theta}\), gives a numerical conclusion only with control of both \(K\) and the range of \(B\). Nashida {[}Na{]} gives a uniform estimate with an explicit positive exponent and an ineffective constant. fourier\_wren {[}Wr55, Wr67{]} studies the exponent and obtains a rate beyond the one-block binomial rate \(\gamma\). Younso {[}Yo, §9{]} gives an explicit finite estimate whose error increases with the source size at fixed floor. The point of (1) is to control the entire error at a specified threshold as the source tends to infinity.

Krasikov and Lagarias {[}KL{]} give a lower bound of \(X^{0.84}\) for the number of predecessors of 1 up to \(X\), for all sufficiently large \(X\). Positive-density results with logarithmic time bounds include {[}La, An, Sh2{]}. For example, {[}An{]} gives at least \(\lfloor N/2^{2^{2560}}\rfloor\) odd starts \(N/5<x<N\) reaching 1 within \(10.42818\log x\) ordinary Collatz steps, counting \(3x+1\) and the following halving separately. The corollary to Theorem 1 uses finite verification and allows unlimited time.

Valbuena {[}Va{]} obtains natural limiting laws for countable labels preserved by sufficiently high first passages. This includes existence of the densities of orbit minima and fixed first landings. We give a proof here in a form that also yields the numerical estimate (2) in a single interval. First-landing and overshoot laws are studied in {[}We102, Yo, CM{]}. The input from Fourier analysis has its origin in {[}Ta{]}. See also {[}WW, VaF{]} for estimates retaining the total time. fourier\_wren {[}Wr2{]} studies the largest Fourier coefficients of the residue distribution modulo \(3^k\) at frequencies coprime to 3, computing maxima for small \(k\) and searching for large coefficients at greater depths. Further results include certified values for selected frequencies {[}Ga318{]} and an effective asymptotic bound for the maximum {[}Wr269{]}. Appendix A gives the upper bounds needed here, including a simultaneous bound for one frequency reduced modulo several powers of 3. The need for such distribution estimates arises already in the timed problem. Counting the sites \(y\) in \(I_J\) with \(f_J(y)=1\) leaves open how often orbits first enter \([1,2^{J+1})\) at those sites.

\subsection{1.2. Organization of the proof}\label{organization-of-the-proof}

A weighted crossing of a height counts a downward step positively and an upward step negatively. For a function preserved along the orbit above a fixed height, the limiting crossing sum equals \(\kappa\bar f\). Its weights are distributions of residues modulo powers of three. Sections 2--4 establish this limit and bound the changes of the weights. Appendix A proves the Fourier estimates, including a bound for one frequency reduced at several depths.

There are two ways of using this comparison. For the timed event we use the odd part \(U(x)\) of \(3x+1\) on odd inputs. Section 5 compares the limit to a finite sum and shows how averaging consecutive depths at one height leaves a difference of two indicators on one binary word. Sections 7--9 use upper and lower restrictions on the number of odd inputs before arrival. Section 10 gives (3).

For eventual entry we can exploit a stronger restriction. At any point of an orbit missing the threshold, \textbf{every} subsequent value must stay above or at the threshold. Section 6 works with the individual steps of \(T\), retaining the sign until this restriction can be tested inside the ternary classes. It uses the bounds of §§2--3, the existence proof in §4 and two numerical schedules. The seven larger thresholds in Theorem 1(a) use the schedule of §5.2 and the estimates in Appendix C. For (1), §6.10 gives the comparison using the weights in Appendix F and the schedule in H.6.5. \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{Appendix F} derives the signed sums. \hyperref[appendix-g.-arrival-times-and-binary-continuations]{Appendix G} bounds the tests for the forward orbit. \hyperref[appendix-h.-bounds-for-the-inverse-paths]{H.1--H.3} pair these tests with inverse paths. \hyperref[h.4.-projection-to-intervals-of-digits]{H.4} separates the terms charged directly from those estimated by the second moments in \hyperref[h.5.-the-second-moment-on-a-group-of-ternary-digits]{H.5.1--H.5.4} and \hyperref[h.5.5h.5.7.-carry-moments-and-windows]{H.5.5--H.5.7}. \hyperref[h.6.-long-suffixes-and-the-comparison-with-the-limit]{H.6} bounds long suffixes and completes the comparison with the limiting density.

Appendix B proves both comparisons in Theorem 2. Appendix D gives the finite estimate for 512-bit inputs, and Appendix E describes the computations.

The proof uses exact finite parity coding. The first \(h\) input parities of \(T\) give a bijection from residues modulo \(2^h\) to binary words of length \(h\). Indeed changing the next available bit changes the state after \(h\) steps by an odd multiple of \(3^r\), where \(r\) is the number of odd inputs in the common prefix. Induction gives the bijection. We use fair bits only for complete periods or for an explicitly defined probability model.

\subsection{\texorpdfstring{1.3. A formally verified bound at \(2^{220}\)}{1.3. A formally verified bound at 2 to the power 220}}\label{a-formally-verified-bound-at-2220}

The Lean 4 formalization {[}Sh3{]} establishes majority entry at the threshold \(2^{220}\). Its two theorems are stated in \texttt{Challenge.lean}, which imports only Mathlib.

\begin{itemize}
\tightlist
\item
  The natural density \(p(2^{220})\) exists and exceeds \(0.500888187\).
\item
  For every integer \(k\ge220\), if every positive integer below \(2^k\) reaches 1 under the ordinary Collatz map, then \(p(2)\) exists and exceeds \(0.500888187\).
\end{itemize}

Every shortcut iterate is an ordinary iterate, and a shortcut step can skip only a value \(3n+1>1\). Thus the two maps agree on whether an orbit reaches 1. Under the second theorem's hypothesis, every orbit entering \([1,2^{220})\) reaches 1. The verification below \(2^{71}\) reported in {[}Ba{]} falls short of the required range.

The formal proof uses smaller finite calculations than those giving \(p(2^{220})>0.503472365\) in Theorem 1(a). The individual Fourier scan reaches depth 64 and the joint estimate covers windows of up to 110 levels. The corresponding parameters in Appendix A are 78 and 256. Beyond depth 64 the formal proof combines monotonicity in the depth with weighted Cauchy--Schwarz applied to the joint sums. It computes the short variation bounds of Appendix C directly through 12 ternary digits and starts the rows of §6.6 at \(l=20\).

The Lean kernel checks the finite calculations in {[}Sh3{]}. The two theorems use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The proof also establishes the existence statement of Theorem 2(a) as an intermediate step. The numerical estimates of this paper, including (1) and the stronger bound at \(2^{220}\), rely on the separate computations in Appendix E.

\section{2. Ternary inversion}\label{ternary-inversion}

\subsection{2.1. Gaps and Fourier coefficients}\label{gaps-and-fourier-coefficients}

In a sequence of independent fair bits let \(t_i\) be the position of the \(i\)-th one, starting at position 1. Its successive gaps, including \(t_1\), have probabilities \(2^{-e}\), \(e\ge1\). Define \[
 C_n=\sum_{i=1}^n 3^{i-1}2^{-t_i},\qquad
 D_{n,v}(y)=3^n\Pr(t_n=v,\ C_n\equiv y\bmod 3^n),\qquad
 W_n=\sum_v D_{n,v},\quad W_0=1 .
\] We use ordinary real values of dyadic rationals in inequalities and modular inverses in congruences. Write \(\langle\cdot\rangle\) for uniform average on a ternary period, \(\Pi_i\) for conditional average given the residue modulo \(3^i\), and \(\Delta_i=\Pi_i-\Pi_{i-1}\). Periodic functions are lifted to any larger ternary period as needed. Since later summands vanish modulo \(3^i\), \(\Pi_iW_n=W_i\) for \(i\le n\).

An inverse gap \(e\) from odd \(y\) gives \(x=(2^ey-1)/3\) when integral. Number the gaps \(e_i=t_i-t_{i-1}\), \(t_0=0\), starting next to \(y\). The forward gaps from a preimage \(z\) are \(e_n,\ldots,e_1\), so iteration gives \(y=3^n2^{-t_n}z+C_n\). The single congruence \(y\equiv C_n\bmod3^n\) is sufficient for integrality at every step. Reduce first modulo 3, undo the first gap and repeat. Each inverse is odd and positive when integral and the endpoint is positive odd. Grouping by the first gap gives \[
 \frac{W_{i+1}(y)}y
       =\sum_{Ux=y}\frac{W_i(x)}{x+1/3}.                           \tag{4}
\]

Put \(e(u)=\exp(2\pi\mathrm i u)\) for real \(u\). For odd \(q\) and \(z=a/2^b\) define \[
   e_q(z)=e([z]_q/q),\qquad [z]_q\equiv a(2^b)^{-1}\pmod q .
\] The inverse is taken modulo \(q\). For example, \(e_3(1/2)=e(2/3)\). We use \(\widehat F(\xi)=\langle F(y)e_q(\xi y)\rangle\). A character on \(\mathbb Z/3^n\) is primitive if \(3\nmid\xi\). Write \(\chi_n=\widehat W_n\). We record the precise Fourier input here so the finite computations in the main argument can be separated from their verification.

\textbf{Lemma 4 (Fourier bounds).} Let \(E_i\) be the decreasing table through \(i=78\) in Appendix A, extended by \(E_i=E_{78}=0.000074751\) thereafter. Put \(u(i)=E_i\min(1,(350/i)^{5/2})\) and \(c(i)=0.066\min(1,(395/(i+130))^3)\). For \(3\nmid\xi\), \[
 \begin{aligned}
 |\chi_i(\xi)|&\le u(i) &&(i\ge1),\\
 \sum_v|\widehat D_{i,v}(\xi)|&\le c(i) &&(i\ge10),\\
 \sum_{i\in I}|\chi_i(\xi)|^2/E_i^2&<4.201
       &&(I\subset[12,\infty)\text{ an interval of at most 256 integers}).
 \end{aligned}                                                       \tag{5}
\] In the last inequality the same integer \(\xi\) is reduced at every level. Also, for any fixed integer \(a\ge0\) and real \(A>0\), the following bound holds for every integer \(i\ge1\). \[
 \sup_{3\nmid\xi}\sum_v
 \left|\mathbb E\left[\mathbf1_{t_i=v} e_{3^{i+a}}(\xi C_i)\right]\right|
        \ll_{a,A}(i+1)^{-A}.                                      \tag{6}
\] The constants in (6) are computable. Appendix A gives the proof. The decay in (6) also follows from Valbuena's theorem on conductor deficits {[}VaF{]}. Use length \(i\), conductor exponent \(i+a\), seed zero and a phase at each total \(v\) making its Fourier contribution nonnegative. The resulting bound is \(C_A((a+2)/(i+a))^A\) for positive integer \(A\), with ineffective constants in {[}VaF{]}. The distinction between taking absolute values before and after summing over \(v\) will matter at the endpoints of real intervals.

\subsection{2.2. A weight for collisions of prefixes}\label{a-weight-for-collisions-of-prefixes}

For a prefix of \(m\) bits \(\epsilon_s\), put \[
 r_s=\sum_{h=1}^s\epsilon_h,\quad G_s=3^{r_s}2^{-s},\quad
 M_s=\max_{0\le l\le s}G_l,\qquad
 C^{[m]}=\tfrac13\sum_{s=1}^m\epsilon_sG_s.
\] Here \(G_0=1\). For a residue \(y\bmod 3^j\), let \(H_j(y)\) be the supremum of 1 and \(3^i2^{-t_i}\) over all gap words with \(1\le i\le j\) and \(C_i\equiv y\bmod 3^i\). The functions \(H_j\) increase with \(j\). A fixed prefix with \(r_m=j\) satisfies \(M_m\le H_j(C^{[m]})\), because each new maximum ends in a one.

\textbf{Lemma 5.} For every \(j\ge1\), \[
                     \langle\mathbf1_{3\nmid y}H_j(y)\rangle<1.354 .
                                                                    \tag{7}
\] If \(1\le j\le b,\ q=3^b,\ A=q2^{-m}\) and \(P_j(y)=q\Pr(r_m=j,\ C^{[m]}\equiv y\bmod q)\), then \[
 \left\langle P_j^2/H_j\right\rangle
 \le\mathbb E\left[\frac{2C^{[m]}+A}{M_m}\mathbf1_{r_m=j}\right].   \tag{8}
\]

\emph{Proof.} Along a word \(M_s-1=\sum_{t=1}^s(G_t-M_{t-1})_+\). Each new maximum at time \(s\) contributes its increase on a cylinder of measure \(3^{-r_s}=2^{-s}/G_s\). All its preceding records apply on that cylinder. Summing over all such words, allowing repetitions and unrestricted \(r_s\), bounds (7) above by \[
        2/3+\sum_{s\ge1}\mathbb E(1-M_{s-1}/G_s)_+ .
\] After reversing the \(s\) bits the summand is the expectation of \((1-1/\min_{1\le i\le s}G_i)_+\). There are no ties in this minimum since \(2^a\ne3^b\) for positive \(a\) and integer \(b\). Write \(N^\pm(l,c)\) for counts of words of length \(l\) with \(c\) ones staying strictly above or below 1, respectively, in \(G_i\) at all positive times. Both empty counts are 1. Split a contributing word at its minimum time \(h\ge1\). The first bit is one, the next \(h-1\) bits in reverse order stay below 1, and the remaining \(s-h\) stay above 1 relative to the minimum. Conversely these conditions and \(G_h>1\) suffice. Thus the sum after \(2/3\) is \[
 \left(\sum_{h\ge1}2^{-h}\sum_c N^-(h-1,c)(1-2^h3^{-c-1})_+\right)
 \left(\sum_{l\ge0}2^{-l}\sum_c N^+(l,c)\right).
\] Compute the counts by Pascal addition, erasing the wrong side after each step. Keep \(h\le512,\ l\le511\). Each remaining tail is at most \(0.966^{512}/(1-0.966)\), by Markov's inequality applied to \(\sqrt{G_i}\) with one-bit mean \((1+\sqrt3)/(2\sqrt2)<0.966\). The resulting upper bound for (7) is below \(1.353060\).

At fixed count \(j\) the integers \(2^m C^{[m]}\) are distinct. After the last differing bit the powers of three agree, and at that bit the difference has exactly the corresponding power of two. In one residue modulo \(q\) the integers differ by at least \(q\), so the real values \(C^{[m]}\) differ by at least \(A\). Compare the injectivity argument in Lemma 6.2 of {[}Ta{]} and the use of heights of distinct quotients in {[}VaQ{]}. Here the weight \(H_j\) also accounts for the maximum along the prefix. If a residue \(y\bmod q\) contains \(l\) values of \(C^{[m]}\), their increasing rearrangement starts at or above zero and has gaps at least \(A\). Thus \(\sum(2C^{[m]}+A)\ge l^2 A\) in that residue. Divide by the common \(H_j(y)\), use \(H_j\ge M_m\) on each word, multiply by \(2^{-m}\) and sum over \(y\bmod q\) to obtain (8). \(\square\)

\subsection{2.3. A computable second moment}\label{a-computable-second-moment}

Fix \(L=144\). In the following polynomials the coefficient index is the count \(c\) of ones. Use \[
 U_c^*=\mathbb E[\mathbf1_{r_L=c}/M_L],\qquad
 V_c^*=\mathbb E[2C^{[L]}\mathbf1_{r_L=c}/M_L],\qquad
 T_c^*=\binom Lc\sqrt{3^c/8^L}.
\] For \(m\ge L\), the right side of (8) is bounded by \[
 L_j=[z^j]\left(\frac{1+z}2\right)^{m-L}
 \left(AU^*(z)+V^*(z)+\frac{2.79z}{1-0.768z}T^*(z)\right).         \tag{9}
\] Indeed use \(M_m\ge M_L\) for the terms \(A\) and \(2C^{[L]}\) in the numerator of (8). After \(L\), use \(G_i/M_m\le\sqrt{G_i}\). The first \(L\) bits in this last estimate contribute \(T^*\). For the \(s=m-L\) remaining bits put \(b_0=(1+z)/2\) and \(a_0=(1+\sqrt3 z)/(2\sqrt2)\). Their polynomial is \[
 \frac23\,\frac{\sqrt3 z}{2\sqrt2}\sum_{i=1}^s a_0^{i-1}b_0^{s-i}
    =\frac23\,\frac{\sqrt3 z}{2\sqrt2}\frac{b_0^s-a_0^s}{b_0-a_0}.
\] The series for \(1/(b_0-a_0)\) has nonnegative coefficients of successive ratio \((\sqrt{3/2}-1)/(1-1/\sqrt2)<0.768\). Dropping \(a_0^s\) and bounding the initial multiplier by \(2.79\) gives (9).

For clarity we give the finite recursion used to compute \(U^*,V^*\). Split the word at its unique maximum \(G_i\), possibly at time zero. The first \(i\) bits reversed form a walk counted by \(N^+\). The suffix forms one counted by \(N^-\). If the two counts of ones are \(a,c\), the inverse maximum is \(2^i3^{-a}\). The contribution to \(3C^{[L]}/M_L\) from the first walk is \(\sum_h\epsilon_h/G_{h-1}\) in its reversed coordinates and from the second it is \(\sum_h\epsilon_h G_h\) in its own coordinates. Scale the first sum by three to the power of the current count of ones and the second by two to the power of the current length. At the split these factors are \(3^a\) and \(2^{L-i}\), respectively. When appending a zero, the first scaled sum is unchanged and the second doubles. On a one at time \(h\), the first becomes three times its previous value plus \(3\cdot2^{h-1}\), the second twice its previous value plus \(3^{c'}\), with \(c'\) the updated count in the second walk. Apply this to sums over the valid walks, multiplying each increment by the previous number of walks. Pair the two sides by their counts and undo the scalings. Use \(2^i3^{-a}\) for \(U^*\) and multiply the combined sum \(3C^{[L]}/M_L\) by \(2/3\) for \(V^*\). Averaging both sums with the factor \(2^{-L}\) gives the two polynomials without listing \(2^L\) words.

\section{3. Variation over several ternary digits}\label{variation-over-several-ternary-digits}

For a signed density \(F\) put \(v(F)=\langle|F|\rangle/2\). Fix \(1\le d<b,\ a=b-d\), and let \(Q=\sum_{i=a+1}^b q_i\Delta_i\). Assume that \(0\le q_i\le1\) and that each positive superlevel set is an interval or empty. We shall bound \(v(QW_b)\) uniformly over these coefficients.

\subsection{3.1. Separate and simultaneous estimates}\label{separate-and-simultaneous-estimates}

Expose \(m\ge144\) bits. Write \(p_j=2^{-m}\binom mj\) and use \(P_j,L_j\) from (8)--(9), taking zero outside the possible counts. The row of count \(j\) is the contribution to \(W_b\) from the event \(r_m=j\). It is a nonnegative subdensity of mass \(p_j\), even when the \(b\)-th one has already occurred. A projection difference has half first norm at most this mass. Writing \(q_i=\int_0^1\mathbf1_{q_i>t}\,dt\), the sum over each nonempty superlevel interval telescopes to one projection difference. Thus \(p_j\) is always an admissible charge for the row.

For \(1\le j\le a\) the row is \(D_j'P_j\), where \(D_j'\) means convolution with the law of \(3^j2^{-m}C_{b-j}\). This uses the independent continuation after bit \(m\), including when that bit is zero. On each class modulo \(3^j\) the multiplier at conductor \(3^i\), \(i>a\), has modulus \(|\chi_{i-j}(2^{-m}\xi)|\) for some unit \(\xi\). All smaller conductors \(i\le a\) are killed by \(Q\). Parseval on that class, where \(H_j\) is constant, gives a weighted second moment at most \(L_j u(a+1-j)^2\) after summing over classes. These rows vanish on multiples of 3. Cauchy--Schwarz and (7) therefore give the alternative bound \[
                      \sqrt{0.3385 L_j}\,u(a+1-j).                \tag{10}
\]

\textbf{Lemma 6 (common frequency).} Let \(1\le d<b,\ a=b-d,\ m\ge144\). Take \(Q=\sum_{i=a+1}^b q_i\Delta_i\) with \(0\le q_i\le1\) and each positive superlevel set an interval or empty. Use \(P_j,D_j'\) and \(L_j\) as above. A set \(S\) of counts in \([1,a-11]\), contained in an interval of 256 integers, can instead be charged in one term \[
       v\left(Q\sum_{j\in S}D_j'P_j\right)
       \le\left(0.3385\cdot4.201\sum_{j\in S}
                               L_j E_{a+1-j}^2\right)^{1/2}.       \tag{11}
\]

\emph{Proof.} Set \(h_j=E_{a+1-j}\) and \(A_j=(D_j')^*Q^*\), with adjoints for uniform probability. For a dual test \(g\), two applications of Cauchy--Schwarz give \[
 \left|\sum_{j\in S}\langle P_j\overline{A_jg}\rangle\right|^2
 \le\left(\sum_{j\in S} L_j h_j^2\right)
       \sum_{j\in S}h_j^{-2}\langle H_j|A_jg|^2\rangle.
\] Expand \(H_j\) into nonnegative increments \(H_l-H_{l-1}\) for \(1\le l\le j\), setting \(H_0=0\) in this expansion. Fix \(l\) and a residue modulo \(3^l\). All \(A_j\) with \(j\ge l\) act on this class. On its character of order \(3^{i-l}\) with unit frequency \(\xi\), \(i>a\), their multipliers have moduli \[
                      |q_i|\,|\chi_{i-j}(2^{-m}\xi)|.
\] The frequency is common because removing the low \(l\) digits changes the translation to \(3^{j-l}2^{-m}C_{b-j}\). Since \(E_{i-j}\le h_j\), the sum of squared moduli divided by \(h_j^2\) is at most \(4.201\) by (5). Parseval and multiplication by the constant \(H_l-H_{l-1}\) on this class bound the second factor by \(4.201\langle H_a|g|^2\rangle\) after summation. Taking \(|g|\le\mathbf1_{3\nmid y}\) proves (11). \(\square\)

We write \(\mathcal V(b,d,m)\) for any sum of the preceding bounds over a partition of the rows. Each choice of partition and of a bound for each part gives a valid \(v(QW_b)\le\mathcal V\). Using the same estimates for all coefficients allows us to change the number of averaged depths.

\subsection{3.2. Uniform remainder}\label{uniform-remainder}

For \(b\ge4096,\ d\le b/10\) choose \(m=\lceil\lambda b\rceil+3\). Retain \(|x|\le(m+1)/20\) where \(x=j-m/2\). These counts lie in \([1,a]\). Their complement has probability at most \(2\exp(-0.0079 b)\) by the fair binomial tail bound. Throughout, the one-sided tail at distance \(z\) in \(h\) bits is at most \(\exp(-2z^2/h)\). This follows from \(\cosh(t/2)\le\exp(t^2/8)\) and exponential Markov, also for the maximum displacement in the specified direction up to \(h\) by stopping the exponential supermartingale.

\textbf{Lemma 7.} Let \(b,d\) be integers with \(b\ge4096\) and \(1\le d\le b/10\). Put \(m=\lceil\lambda b\rceil+3\) and \(D=0.2075b-d-1\). The sum of (10) over \(|j-m/2|\le(m+1)/20\) is at most \[
       C_* b^{1/4}\,0.000074751(350/D)^{5/2},\qquad
       C_*=\begin{cases}2.16& d\le b/17,\\
                          2.31& b/17<d\le b/10.\end{cases}        \tag{12}
\] Also \(\sum_{i>b} v(W_i-W_{i-1})\ll_A b^{-A}\) for each \(A>0\).

\emph{Proof.} A central binomial atom at length \(s\) is at most \((1.5s)^{-1/2}\) for \(s>0\). This follows by induction from \(\binom{2i}i4^{-i}\le(3i+1)^{-1/2}\) and the central ratio \((2i+1)/(2i+2)\) for the next odd length. At distance \(z\) from \(s/2\) multiply the bound by \(\exp((1/2-2z^2)/(s+1))\), by summing the logarithms of successive ratios on the decreasing half and reflecting.

Set \(s=m-L,\ v=x/\sqrt{m+1},\ t=4x/(s+1)\) and \[
 \mathcal L(t)=\exp(-Lt/2)
 \left(U^*(\exp t)/8+V^*(\exp t)
       +\frac{2.79\exp t}{1-0.768\exp t}T^*(\exp t)\right).
\] In (9) apply the atom bound at deviation \(x-(c-L/2)\) for coefficient \(c\), dropping the negative square in \(c-L/2\). Since \(A\le1/8\), this gives \[
 L_j\le(1.5s)^{-1/2}\exp(1/(2(s+1))-2v^2)\mathcal L(t).
\] Using \(1.58 b<m\le1.585 b+4\) gives \[
 \begin{gathered}
 |t|\le\min(0.205,0.051|v|),\quad a+1-j\ge D-x\ge78,\qquad
 x/D\le\min(\alpha v_+,\beta),\\
 b^{-1/4}\sqrt{m+1}(1.5s)^{-1/4}\exp(1/(4(s+1)))<1.025,
 \end{gathered}
\] with \((\alpha,\beta)=(0.134,0.54)\) and \((0.185,0.741)\) respectively. These inequalities follow by substituting the bounds on \(m\) and \(s\), with the worst ratios at \(4096\).

Assign each \(v\) an interval of length \(1/\sqrt{m+1}\) centered there. Its half-length is less than \(1/160\) since \(m>1.58b\). For the integral on \([-5,5]\) take cells of length \(1/128\) and enlarge each at both ends by \(1/160\), giving endpoints \(l,r\) which cover every possible center. Use the upper integrand \[
 \exp(-\max(0,l,-r)^2)(1-\min(\alpha r_+,\beta))^{-5/2}
       \sqrt{0.3385\max\{\mathcal L(t_-),\mathcal L(t_+)\}} .
\] Round \(\max(-0.205,0.051\min(l,0))\) down and \(\min(0.205,0.051\max(r,0))\) up, both to the mesh \(1/200\), to get \(t_-,t_+\). Convexity holds by the series of nonnegative multiples of real exponentials. The factor other than the Gaussian is below 400 even with global extrema. Each Gaussian tail integral is below \(10^{-10}/9\) by integration from \(5-1/160\). Including the factor \(1.025\) the two upper sums round up to \(2.146070,\ 2.288355\), respectively. The Gaussian denominator uses a degree 17 Taylor lower bound. For \(e^u\), \(u=\pm t\), use degree 15 plus \(u^{16}/(16!(1-u))\) for \(u\ge0\), or invert the degree 15 polynomial at \(-u\) for \(u<0\). Round the resulting exponential factors and their products up, keeping the Taylor denominators exact.

For the final assertion, take \(d=1\) and replace \(u\) in (10) by (6) with \(a=0\) there. On retained rows \(b-j\gg b\) and \(\sum_j L_j=O(1)\) by evaluation of (9) at 1. Cauchy--Schwarz loses only \(O(\sqrt b)\). Choose the power in (6) two more than the required exponent and sum over \(b\). The same argument gives \(v(QW_b)\ll_A b^{-A}\) for all the indicated widths. \(\square\)

\section{4. Natural means and a signed sum}\label{natural-means-and-a-signed-sum}

\subsection{4.1. Comparing progressions at a common endpoint}\label{comparing-progressions-at-a-common-endpoint}

We first prove existence in Theorem 2(a). The argument gives the progression estimate needed to identify a limiting integral. Let \(s\) have mean zero modulo \(3^a\), with \(a\ge1\) fixed, and put \[
 C_s(t,\ell)=\frac1{\log2}\sum_{2^t\le x<2^{t+\ell}}\frac{f(x)s(x)}x .
\] For bounded \(\ell\ge0\), as \(t\to\infty\), \[
                   C_s(t,\ell)=O_{f,s,A}((1+t)^{-A})              \tag{13}
\] for every \(A>0\), uniformly for \(\ell\) in a fixed bounded range.

Take \(n=\lfloor t/4\rfloor\). Stop at the \(n\)-th odd input, including the starting integer if odd. Call the time of this input \(v-1\), and the input \(y\). Retain \(|v-2n|\le n/10\). The complement is exponentially small in \(t\). Indeed, for fair bits the two exceptions are binomial tails. The exceptional event is tested at precision \(\lfloor2.1n\rfloor\) and passes to actual reciprocal sums by summing over residue classes. On a class modulo \(q\) in \([H,H')\) the reciprocal sum is at most \(H^{-1}+q^{-1}\log(H'/H)\), by retaining the first term and integrating the rest. Every state up to the retained stop exceeds the invariance threshold for large \(t\).

Read the first \(v-1\) input parities in reverse order and append a one at position \(v\). With \(r=n-1\) the affine identity is \[
 y=3^r2^{1-v}x+C_r,\qquad C_n=C_r+3^r2^{-v}.                     \tag{14}
\] For a prescribed word, the inverse at odd \(y\) is integral exactly when \(y\equiv C_r\bmod3^r\). Undoing a zero doubles, and undoing a one gives \((2y-1)/3\) at the current state. The congruence ensures that every step is legal. The appended one records the parity of \(y\), the next input. The \(v-1\) preceding bits allow any number of initial zeros in forward time.

Set \(q=3^{r+a}\), and let \(D^{(a)}_{n,v}\) be the density defined as \(D_{n,v}\) but modulo \(q\). For each \(v\), let \(\sigma_v\) be the signed measure putting mass \[
             3^{-a}s(2^{v-1}(2^{-v}+h))
                     \quad\text{at }3^r h,\qquad h\bmod3^a .
\] The sum of the slopes \(3^r2^{1-v}s(x)\) over compatible words at \(y\) is precisely \(2D^{(a)}_{n,v}*\sigma_v(y)\). In fact \(h=(y-C_n)/3^r\bmod3^a\) gives the displayed argument of \(s\) by (14), and a word contributes \(2q2^{-v}3^{-a}=3^r2^{1-v}\). Only conductors with exponents \(n,\ldots,n+a-1\) can survive, since \(\sigma_v\) has zero mass and is supported on the subgroup of multiples of \(3^r\).

We detail the real approximation. Write \[
 d_n=1+\lambda(n-1)-2n,\qquad
 I_{n,v}(t,\ell)=[t+d_n-(v-2n),\ t+d_n-(v-2n)+\ell).
\] Replace \(1/x\) by \(3^r2^{1-v}/y\) and test \(\log_2 y\in I_{n,v}(t,\ell)\). Since \(0\le C_r\le(3/2)^r-1\), the relative error in the denominator on the original range is at most \(2^{v-1-t-r}\). Eligible odd \(y\)'s have spacing \(2\cdot3^r\). At most one term at each end changes per word, each at cost \(O_s(2^{-t})\), including the shifted lower endpoint. There are at most \(2^{\lfloor2.1n\rfloor}\) words by the prefix property. Consequently the total error decays exponentially. After the change, \(f(y)\) is common to all words. Split the real range at interval endpoints. On each resulting piece the selected totals \(v\) are fixed. The first-reciprocal error in upper bounding the absolute sum over odd \(y\) by the corresponding periodic mean is exponentially small, since \(\log_2 y\ge t-(2-\lambda)n-1-n/10\) exceeds \(\log_2 q\) by a positive multiple of \(t\), there are \(O(n)\) pieces and the first norms summed over \(v\) are bounded by \(2\max|s|\).

To bound that periodic mean expose \(m=\lceil\log_2 q\rceil+3\) fair bits and retain \(|j-m/2|\le0.04(m+1)\). The missed mass is exponentially small. For large \(n\) the retained counts satisfy \(1\le j\le0.9n\). Use (8) with period \(q=3^{r+a}\). On every class modulo \(3^j\) the transform of \(P_j\) is multiplied by the suffix transform. At conductor exponent \(n+i,\ 0\le i<a\), this is the transform for \(n-j\) ones with excess \(i\), frequency scaled by \(2^{-m}\), and clock translated by \(m\). Convolution by \(\sigma_v\) costs at most \(\max|s|\) at each frequency. By (6), the sum over any selected clocks of these multipliers is \(O_{s,A'}(n^{-A'})\) for every \(A'>0\). Parseval first on the class and then summation give the same factor times \(\|P_j\|_2\) for that row. Summing the spacing inequality in the proof of (8) before dividing by \(H_j\) gives \(\sum_j\|P_j\|_2^2\le 2\mathbb E C^{[m]}+q2^{-m}=m/2+q2^{-m}\) on retained rows. Indeed \(\mathbb E G_{s-1}=1\) and \(\mathbb E(\epsilon_s G_s)=3/4\), so \(\mathbb E C^{[m]}=m/4\). Thus the sum of the retained norms is \(O(n)\). The union of the real ranges has length \(O(n+\ell)\) in \(\log_2 y\). Taking \(A'>A+2\) proves (13).

\subsection{4.2. From increments to natural density}\label{from-increments-to-natural-density}

Write \(s_0(x)=3\mathbf1_{x\equiv2\bmod3}-1\), and define \[
 F(t)=\frac1{\log2}\sum_{x<2^t}\frac{f(x)}x,\qquad
 PF(t)=\tfrac12(F(t-1)+F(t+\lambda-1)),\qquad B=(1-P)F .
\] For all sufficiently large \(t\) and every \(\ell\ge0\), \[
 |B(t+\ell)-B(t)-\tfrac12 C_{s_0}(t+\lambda-1,\ell)|
                                                \le20\cdot2^{-t}. \tag{15}
\] The even terms give half the increment at \(t-1\). On odd inputs use \(y=(3x+1)/2\equiv2\bmod3\), with weight \(3/(2y-1)\). Moving the endpoints by \(1/2\) costs at most two terms. Replacing the denominator by \(2y\) costs at most \(\sum_{y\ge(3/2)2^t}3/y^2\) before division by \(\log2\). These bounds imply (15) whenever \(2^t\) exceeds the invariance threshold and \(t\ge2\).

By (13) on intervals of length at most one, \(B(t)\) has a limit \(B_\infty\), first along integer \(t\) and then on the full line. Every sequence \(t_i\to\infty\) has a subsequence on which \(F(t_i+s)-F(t_i)\) converges uniformly on compact \(s\)-intervals to a Lipschitz function \(G\). Indeed increments on compacts are bounded by the interval length plus \(O(2^{-t_i})\), so convergence on a countable dense set suffices. We have \((1-P)G=B_\infty\) and \(G(0)=0\). The remainder \(R(s)=G(s)-sB_\infty/\eta\) satisfies \(R=PR\). For each \(h\) the increment \(g(s)=R(s+h)-R(s)\) is bounded, continuous and satisfies \(g=Pg\). Comparing \(P^n g(s)\) with \(P^n g(s+\lambda)\) costs at most twice \(\|g\|_\infty\) times the largest binomial atom, which tends to zero. Thus \(g\) has period \(\lambda\), and \(g=Pg\) gives period 1. Since \(\lambda\) is irrational, \(g\) is constant. Hence \(R\) has constant increments and \(R(0)=0\), so \(R(s)=cs\). Now \(0=(1-P)R=c\eta\) gives \(c=0\). All subsequences give \(G(s)=sB_\infty/\eta\).

It follows that on every fixed \([cX,c'X)\), \(0<c<c'\), the reciprocal sum tends to \((B_\infty/\eta)\log(c'/c)\). Integrating the weight \(x/X\) against these sums, then letting \(c\downarrow0\) with \(c'=1\), gives the natural mean \(\bar f=B_\infty/\eta\). By (13) the same reciprocal sum in any fixed class modulo \(3^a\) has \(3^{-a}\) times the limit. Subtracting the even terms by invariance gives half that answer for odd inputs. This proves the existence assertion of Theorem 2(a).

\subsection{4.3. The limiting crossing sum}\label{the-limiting-crossing-sum}

In this subsection \(P\) denotes a periodic weight of ternary period. For \(X>0\) define \[
 \mathcal F(P,X)=\sum_{x\ {\rm odd}}\frac{f(x)P(x)}{x}
                     (\mathbf1_{x\ge X}-\mathbf1_{Ux\ge X}),\qquad
 P_{b,d}=\frac1d\sum_{i=b-d}^{b-1}W_i .
\] At fixed \(P\) the sum converges absolutely. Indeed the gap \(e=v_2(3x+1)\) specifies one class modulo \(2^{e+1}\). The crossing interval has logarithmic length \(O(e+1)\) and \(x\ge(2^e-1)/3\), giving \(O((e+1)2^{-e})\) in reciprocal mass.

Uniformly for \(X_b\ge512\cdot3^b\) and integers \(1\le d\le b\), as \(b-d\to\infty\), we claim \[
                  \mathcal F(P_{b,d},X_b)\longrightarrow\kappa\bar f .
                                                                    \tag{16}
\] At fixed gap \(e\), replace \(P_{b,d}\) by \(W_k\), \(k\) fixed and \(k\le b-d\). The error is \(O((1+e)\sum_{i>k}v(W_i-W_{i-1}))\). After taking absolute values we may drop the gap restriction within the crossing interval and cover each dyadic interval by periods. One may start at \(X_b/3\) and use intervals doubling from there. Their lengths exceed \(3^b\). For the fixed \(W_k\) change variables to \(y=Ux\), so \(x=(2^e y-1)/3\), where \(y\) is odd and \(2^e y\equiv1\bmod3\). Its \(3^k\) lifts modulo \(3^{k+1}\) give every \(x\bmod3^k\) once. We have \(f(x)=f(y)\) for large \(b\) on these crossings. Section 4.2 and \(1/x\sim3/(2^ey)\) give the signed limit \(2^{-e-1}\bar f\log(2^e/3)\), since \(\langle W_k\rangle=1\). Let \(k\to\infty\) using Lemma 7.

For summable domination take \(k=\lfloor e/4\rfloor\). Contributions of \(W_i\) for \(i\le k\) are bounded using \(W_i\le3^k\). For every larger \(i\) use \(W_k\) plus the sum of its subsequent differences as above. This gives a common majorant \[
 O\left((1+e)\left(3^{e/4}2^{-e}+
                        \sum_{i>e/4}v(W_i-W_{i-1})\right)\right).
\] It is summable, and \(\sum_{e\ge1}2^{-e-1}\log(2^e/3)=\kappa\). This proves (16).

\section{5. Comparing the limit with a finite sum}\label{comparing-the-limit-with-a-finite-sum}

\subsection{5.1. Move the height and the inverse depth together}\label{move-the-height-and-the-inverse-depth-together}

Let \(X\) be an integer multiple of \(512\cdot3^b\). Suppose invariance holds for \(x\ge2X/3\). At \(b+1\) replace \(X\) by \(3X\) and the width \(d\) by \(d'=d\) or \(d+1\). Set \[
 D_b=(W_b-W_{b-d})/d,\qquad B_b=P_{b+1,d'}-P_{b,d}.
\] Then \(\mathcal F(P_{b+1,d'},3X)-\mathcal F(P_{b,d},X)\) differs by at most \(4/X\) from \[
 \sum_{x\ {\rm odd}}\frac{f(x)}x\left[
      \mathbf1_{X\le x<3X}D_b(x)
     +(\mathbf1_{x\ge3X}-\mathbf1_{Ux\ge3X})B_b(x)\right].          \tag{17}
\] Indeed in the part with \(X\le Ux<3X\) of the height change, use (4) to move to the endpoint. The shift of the sequence of densities by one leaves \(D_b\). Every intermediate input is at least \(2X/3\), and the denominator change costs at most \(\sum_{x\ge2X/3} P_{b,d}(x)/(3x^2)\le4/X\) by doubling intervals and using the period mean.

For a mean-zero weight \(R\) modulo \(3^b\), on one class modulo \(2^l\) in \([H,H')\), \[
         \left|\sum\frac{f(x)R(x)}x\right|
       \le\left(2^{-l}\log(H'/H)+3^b/H\right)v(R).                 \tag{18}
\] Each pair of residues gives one class by the Chinese remainder theorem. Use the first term and integral bound separately on the two signs of \(R\), each of mean \(v(R)\), since \(0\le f\le1\).

When \(d'=d\), \(B_b=D_b\) and the bracket is \(D_b\mathbf1_{x\ge X,\ Ux<3X}\). On \([2^h X,2^{h+1}X)\), \(h\ge0\), the condition is \(2^{h+1}\mid 3x+1\). Thus (18) costs at most \((\log2+2/512)v(D_b)<0.698\,v(D_b)\) for nonzero \(D_b\). When \(d'=d+1\), \(B_b=(W_b-P_{b,d})/(d+1)\), and the nonzero possibilities in (17) are as follows, with \(e=v_2(3x+1)\).

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Range of \(x/X\) & Condition & Weight \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([1,2)\) & odd & \(D_b\) \\
\([2,3)\) & \(e=1\) & \(D_b-B_b\) \\
\([2,3)\) & \(e\ge2\) & \(D_b\) \\
\([3,4)\) & \(e\ge2\) & \(B_b\) \\
\([2^h,2^{h+1})\), \(h\ge2\) & \(e\ge h+1\) & \(B_b\) \\
\end{longtable}
}

The sum of coefficients in (18) is at most \(\tfrac12\log3+\tfrac14\log(8/3)+(2+1/3+1/2)/512<0.801\). With \(a=b-d\), the coefficients on \(\Delta_i W_b,\ a<i\le b\), in \(D_b,B_b\) on an increase are \(1/d,(i-a)/(d(d+1))\). These and their differences are monotone in \([0,1/d]\). Hence each of the variations is at most \(\mathcal V(b,d,m)/d\) for the same choice of row groups.

\subsection{5.2. Summing the errors}\label{summing-the-errors}

For a schedule \(d_j\) with successive differences 0 or 1 and \(d_j\le j/4\), define \[
 R_j=\sum_{l\ge j}
  \frac{0.698+0.103(d_{l+1}-d_l)}{d_l}\mathcal V(l,d_l,m_l).         \tag{19}
\] Use upper bounds for this sum wherever convenient. By (16)--(18), starting at \(X\) and tripling it at each step, \[
       |\kappa\bar f-\mathcal F(P_{j,d_j},X)|\le R_j+6/X            \tag{20}
\] for \textbf{every} positive integer multiple \(X\) of \(512\cdot3^j\) with the stated invariance. We specify two schedules.

For the first three rows of Theorem 1(b) use, for \(156\le b<4096\), \[
 d_b=\max\left(8,\min\left(240,\max\left(
 \left\lfloor\frac{b+66}{34}\right\rfloor,
 \left\lfloor\frac{b-410}8\right\rfloor,
 \left\lfloor\frac{b-510}6\right\rfloor\right)\right)\right).
\] For \(m_b\) add \(-1,1,2,3\) to \(\lceil\lambda b\rceil\) on successive ranges ending at \(475,563,740,4095\). From \(b=4096\) on use \(\lfloor b/17\rfloor\) and the exposure of Lemma 7, specifically (12). The widths join at 240. At \(k=4096\), put \(g=0.2075-1/17-1/k\). An upper bound for \(R_k\) is \[
 \begin{split}
 &\frac{17\cdot2.16\cdot E_{78}}{1-17/k}(350/g)^{5/2}k^{-9/4}
  \left[0.698(1/k+4/9)+0.103(1/k+4/(9\cdot17))\right]\\
 &\hspace{18mm}+\frac{0.801\cdot255.2}{\lfloor k/17\rfloor}
                           \exp(-0.0079k).                         \end{split}
 \tag{21}
\] Indeed the retained summand without the crossing coefficient is bounded by the first constant times \(b^{-13/4}\). On a progression of step \(r\) the sum is at most \(k^{-9/4}(1/k+4/(9r))\). Increases occur every 17 steps. The discarded mass uses \(2/(1-\exp(-0.0079))<255.2\).

For the two larger thresholds use a constant width \(d\le B/10\), \(B\ge4096\), starting at \(B\). Lemma 7, now with \(g=0.2075-d/B-1/B\), gives \[
 R_B\le \frac{0.698}{d}\left[
  2.31 E_{78}(350/g)^{5/2}(B^{-9/4}+\tfrac45 B^{-5/4})
       +255.2\exp(-0.0079B)\right].                               \tag{22}
\] Here the sum uses \(b^{-9/4}\) before integration. Both (21) and (22) include infinitely many levels.

For reproducibility, the finite part of (19) uses upper rounding in units \(2^{-70}\). Start the binomial vector and the three polynomial vectors in (9) at \(L\), advancing by averaging each vector with its shift. Apply the geometric series to the last vector after these averages. Begin each row with the lesser of its mass and (10) when available. Counts of upper mass less than 32 units just use their mass. Subdivide the other eligible counts by \(\lfloor(j-\lfloor m_b/2\rfloor+128)/256\rfloor\). For each such count let \(c\) be its current cost in grid units and \(s\) its individual squared contribution in (11) in squared grid units. Within each group sort in increasing lexicographic order of \((\lfloor s/c\rfloor,c,s)\). Try each prefix including the empty one in (11), retaining the best saving. Every choice gives a bound. The order need not be optimal.

\subsection{5.3. Several depths at exactly the same height}\label{several-depths-at-exactly-the-same-height}

Fix \(B\le C,\ 1\le D<B,\ D\le M=C-B+1\). For \(B\le b\le C\) put \(X_b=512\cdot3^b\). Our aim is to use (20) for \(P_{b,D}\). Partition the \(D\) indices from the right. Starting at \(j=b\), take \(d=\min(d_j,j-b+D)\) indices ending at \(j-1\), then replace \(j\) by \(j-d\) until \(j=b-D\). For the first schedule \(B-D\ge156\). For the second schedule use \(D=d_j\) so there is just one part.

For a shorter last part the coefficients in \(P_{j,d}-P_{j,d_j}\) on \(\Delta_{j-r} W_j,\ 1\le r<d_j\), are \(\min(1,r/d)-r/d_j\). Their superlevel sets are intervals, with peak \(1-d/d_j\). For a mean-zero weight \(R\) of period \(3^j\) the crossing at \(X_b\) costs at most \[
                   (\tfrac12\log2+4\cdot3^j/X_b)v(R)
                       \le0.355\,v(R)
\] in absolute value. To see this, use (18) on \([2X_b/3,X_b)\) with \(e=1\), on \([X_b,4X_b/3)\) with \(e\ge2\), and on each doubling interval from \(4X_b/3\) with \(e\ge3,4,\ldots\) respectively. The endpoints are exact since \(X_b\) is divisible by 3. Thus the upper error, apart from \(6/X_b\), averaged over \(b\), is \[
 \mathcal R=
 \frac1{DM}\sum_{b=B}^C\sum_{(j,d)\ {\rm parts\ at}\ b}
 d\left[R_j+0.355(1-d/d_j)\mathcal V(j,d_j,m_j)\right].            \tag{23}
\] For the constant schedule we simply take \(\mathcal R=R_B\). The use of \(X_b\) for every part is essential for the next sum.

Take \(f=f_J\), or any \(0\le f\le1\) invariant for \(x\ge2^{J+1}\), with \(B\ge J\). Expand \(W_i(x)/x\) over its \(i\)-gap preimages \(z\), \(b-D\le i<b\). Each term \(3^i2^{-t_i}/x\) may be replaced by \(1/z\). Indeed \(x\ge2X_b/3\) at a crossing, and \(0\le x-3^i2^{-t_i}z\le(3/2)^i-1\). The relative increase is at most \(3(3/2)^b/X_b\), and the unsigned crossing weight at fixed \(i\) is below one by the preceding interval calculation, using the mean one of \(W_i\) in place of \(v(R)\). Every earlier odd site is at least \((2/3)^b(2X_b/3+1)-1\ge2^{J+1}\) since \(U(x)+1\le3(x+1)/2\). Intermediate even sites are no smaller than the next odd one. Hence \(f(x)=f(z)\). The signed sum over \(i\) now telescopes to \[
 \frac1{DM}\sum_{b=B}^C\sum_{z\ {\rm odd}}\frac{f(z)}z
       \big(\mathbf1_{U^{b-D}z\ge X_b}-\mathbf1_{U^b z\ge X_b}\big).
                                                                    \tag{24}
\] Absolute convergence follows from the crossing estimates before telescoping. Expressions (23) and (24) differ in role. The first bounds the error in comparing (24) with \(\kappa\bar f\), up to \(6/X_B+3(3/2)^B/X_B<2^{-200}\) for \(B\ge200\), as in §§8--9.

\subsection{5.4. Two counts on the same word}\label{two-counts-on-the-same-word}

Let \(z\in I_N\) be odd. Put \(n=N-9,\ q=\lfloor\lambda D\rfloor\), and let \(s_i\) count the odd states at times \textbf{1 through \(i\)}. Let \(t_0(z)=0\). For \(a>0\), let \(t_a(z)\) be the time of the \(a\)-th odd state strictly after time zero, counting repeated visits. Thus \(T^{t_a(z)}z=U^a z\) and \(t_a(z)\le i\) exactly when \(s_i\ge a\). We have the exact comparison \[
           U^a z\ge X_b\quad\Longleftrightarrow\quad
                   z\ge 2^{t_a(z)}X_b/3^a,\qquad a\le b .         \tag{25}
\] In fact subtracting the right-hand threshold from \(z\) preserves the first \(t_a(z)\) parities, as the threshold is a multiple of \(2^{t_a(z)}\). It subtracts \(X_b\) from the final value. On the integers \(T\) preserves both the negative and the nonnegative half-lines. This proves (25), including equality.

For \(n<q\) there is no positive term in (24), since \(z<512\cdot3^D\). For \(n\ge q\), a positive term requires \(s_n<b\) and \(s_{n-q}\ge b-D\), since \(\lfloor\log_2(z/(512\cdot3^D))\rfloor\le n-q\). Discard negative terms and bound the number of positive occurrences by \[
             L(z)=[\min(C,s_{n-q}+D)-\max(B-1,s_n)]_+ .           \tag{26}
\] Use zero for \(n<q\). For \(1\le i\le D,\ n\ge q\), the probability of \(L(z)\ge i\) under uniform odd sampling is \[
 P_{N,i}=\sum_{j=0}^{D-i}2^{-q}\binom qj
   \Pr\{B-1+i-D\le {\rm Bin}(n-q,1/2)\le C-i-j\}.                  \tag{27}
\] Here \(j=s_n-s_{n-q}\) counts the ones in the last \(q\) bits. Formula (27) uses the complete binary code with the starting bit fixed. The corresponding reciprocal mass is at most \(0.349P_{N,i}\), by first terms and integration on classes modulo \(2^{n+1}\), since \(2^{-9}+\tfrac12\log2<0.349\).

Let \(S_{N,i}\) be any upper bound for the odd reciprocal mass of \(f_J=1,\ L\ge i\) on \(I_N\). For \(N_0=1872\) and \(n_0=N_0+1-9\), the estimate for the first three rows becomes \[\begin{gathered}
 \bar f_J\le\frac1\kappa
 \left[\mathcal R+2^{-200}+
 \frac{\sum_{N=9+q}^{N_0}\sum_{i=1}^D
               \min(0.349P_{N,i},S_{N,i})+\mathcal T}{DM}\right],
 \\
 \mathcal T=0.349D\cdot2C\,\Pr({\rm Bin}(n_0,1/2)<C).              \end{gathered}\tag{28}
\] Indeed for \(L>0\) one needs \(s_n<C\). Conditional on fewer than \(C\) successes at \(n_0\), the expected number of indices from \(n_0\) until success \(C\), excluding that success, is at most \(2C\) under fair bits. This sums the separate binomial bounds over \(N>N_0\). No coupling of different starting intervals is required.

\section{6. Orbits that never enter the lower interval}\label{orbits-that-never-enter-the-lower-interval}

We first prove the seven tabulated bounds of Theorem 1(a). Write \(V=2^J\) for a threshold in that table and \[
 f(z)=\mathbf1_{\{T^a z\ge V\ \text{for every }a\ge0\}} .
\] Thus \(\bar f=1-p(V)\). We have \(f(z)\le f(Tz)\), with equality for \(z\ge V\). Below \(V\) a change of label is possible. We first remove its contribution exactly.

We fix the width of the depth average and use the same four shifts at every height. At each inverse depth we can then choose where to cut the paths and how to bound the mass removed at each cut. The binary count in §6.7 supplies an upper bound on the mean of the test in each class modulo \(3^7\). In §6.9 we use this bound to choose among the estimates available at that depth.

\subsection{6.1. A crossing sum for individual steps}\label{a-crossing-sum-for-individual-steps}

Read the bits of an inverse path starting next to the observation, as in §2.1. Put \(A_i=3^i2^{-t_i}\) and \(C_0=0\). Define \(R_i\) by restricting the density \(W_i\) to histories with \(A_j<1\) for every \(1\le j\le i\), without renormalizing. These inequalities say that the slope of each nonempty final segment in forward time is below one. Between successive ones in reverse time the slope only decreases.

We also need exact weights on positive integers \(y\), both even and odd. For \(i\ge1\), let \(\mathcal H_i(y)\) be the sum of \(3/(3x+1)\) over paths from an odd \(x\) to \(y\) with exactly \(i\) odd inputs. Count paths at all lengths and allow a stop part way through a string of halvings. Then \[
 \mathcal H_i(y)=
 \sum_{\substack{e_1,\ldots,e_i\ge1\\C_i\equiv y\bmod3^i}}
                 \frac{A_i}{y-C_{i-1}} .                         \tag{P1}
\] Indeed \(x=(y-C_i)/A_i\), and \(C_i-C_{i-1}=A_i/3\). The successive inverse steps in §2.1 work also for even \(y\). The sum is finite in value. For one inverse step the eligible reciprocals sum to at most \(3/y\), since \(2^e y-1\) is then a positive multiple of 3 and \((1-1/(2^e y))^{-1}\le4/3\). More explicitly, for \(y=1\) only even \(e\) occur, and for \(y\ge2\) the eligible exponents are empty or have one parity, with \(\sum 2^{-e}\le2/3\). Iteration bounds the sum of initial reciprocals by \(3^i/y\).

Let \(\mathcal S_i\) be (P1) restricted as for \(R_i\). Put \(R_0=W_0=1\) and \(\mathcal S_0(y)=\mathcal H_0(y)=3/(3y+1)\). The latter convention supplies the initial odd site in a path of length zero. Negative indices denote zero. With the odd term included only when \(y\equiv2\bmod3\), separating the last step gives, for \(i\ge1\), \[
 \mathcal H_i(y)=\mathcal H_i(2y)+
  \mathbf1_{y\equiv2\bmod3}\mathcal H_{i-1}((2y-1)/3).
\]

In §§6.1--6.9 fix \[
 m=22,\quad d=20,\quad N=680,\quad X_k=m3^k,\quad
 K=\min\{k\ge0:2X_k>V\}.
\] In particular \(2m3^{80}<V\) and \(80<K<N\). For \(e\in\{0,20,40,60\}\), at \(k\ge K-1\) put \[
 P_k^{(e)}=\frac1d\sum_{i=k-e-d}^{k-e-1}\mathcal H_i,\qquad
 F_k^{(e)}=\sum_x f(x)P_k^{(e)}(x)
       (\mathbf1_{x\ge X_k}-\mathbf1_{Tx\ge X_k}).
\] The sum uses only \(2X_k/3\le x<2X_k\), so \(F_{K-1}^{(e)}=0\). Suppress the superscript. We claim \[
 \begin{split}
 d(F_{k+1}-F_k)
 &=\sum_{X_k\le y<2X_k} f(y)(\mathcal H_{k-e}-\mathcal H_{k-e-d})(y)\\
 &\quad-d\!\!\sum_{\substack{u<V\le Tu,\ f(Tu)=1\\
                                  X_k\le Tu<3X_k}} P_k(u).
 \end{split}                                                       \tag{P2}
\] First change the weight to \(P_{k+1}\) at \(X_k\). Then move the height to \(3X_k\). In the latter change the contribution at \(X_k\le y<3X_k\) is the incoming sum minus \(f(y)P_{k+1}(y)\). By the recurrence the even sources cancel, since an even source has the same label as its image. At an odd source \(u\) it leaves \[
 f(u)(P_{k+1}-P_k)(u)-(f(Tu)-f(u))P_k(u).
\] The second term accounts for the minus sign in (P2). On adding the first weight change, the odd coefficient of \(P_{k+1}-P_k\) is \(f(u)(\mathbf1_{u\ge X_k}-\mathbf1_{Tu\ge3X_k})\). It selects the odd sites of \([X_k,2X_k)\), while the even coefficient already selects the even ones there. This proves (P2).

\subsection{6.2. Cancellation at the last exit}\label{cancellation-at-the-last-exit}

Sum (P2) for \(K-1\le k<N\). On each path in its first sum mark the point \(z\) where the slope \(3^r2^{-t}\) from the start of the path is smallest, including the initial slope one. The slopes are distinct, by unique factorization. The path up to \(z\) contributes to \(\mathcal S\), and every nonempty prefix after \(z\) has slope above one. For \(z\ge V\) the latter part of the path stays at least \(z\), so \(f(y)=f(z)\).

Here is a useful exact endpoint rule. For integers \(a\ge0\) and \(h\ge0\), let \(s\) count the odd inputs in the first \(h\) steps from \(u\). Then \[
 T^h u\in[X_{a+s},2X_{a+s})
 \quad\Longleftrightarrow\quad
              X_a2^h\le u<2X_a2^h .                            \tag{P3}
\] Subtracting either input boundary preserves the word and translates the output by the corresponding boundary. Extend \(T\) to the integers for this comparison. It preserves both the nonnegative and the strictly negative half-lines, including \(T(-1)=-1\). Thus both endpoint conventions in (P3) are exact.

Every contribution with \(z<V,\ f(y)=1\) passes through exactly one transition \(u<V\le Tu,\ f(Tu)=1\) after the marked point, allowing \(u=z\). It is an odd step. Fix such a \(u\), a path to \(u\) with \(r\) odd inputs, and \(\ell=\lfloor\log_3(Tu/m)\rfloor\). The case \(r=0\) starts at \(u\). For either \(\sigma=e,e+d\) the remaining length \(h\) from \(u\) must be positive. Its \(s\) odd inputs give index \(k=r+\sigma+s\). By (P3) there is exactly one such \(h\) if \(r+\sigma<\ell\), and none otherwise. Indeed \(u\ge2m3^{r+\sigma}\) is equivalent to \(Tu\ge m3^{r+\sigma+1}\) for odd \(u\). In the contributing case \[
 K\le k\le r+\sigma+h\le\log_2(u/m)<J<N ,
\] since the endpoint is at least \(V\).

We verify the converse, which is important for cancellation. No such extension from \(u\) makes a new minimum. If its slope first fell below one after \(a\le h\) steps with \(j\) odd inputs, the additive part of \(T^a u\) would be at most \(j/3\). Indeed just after each odd step the prefix slope is at least \(3/2\), so its added \(1/2\) is multiplied by at most \(2/3\) in the remaining steps. The finite integer inequality \[
       3(2^a-3^j)>j
       \quad(1\le a\le512,\ 0\le j\le a,\ 3^j<2^a)
\] is checked by direct comparison. As \(u\ge2^h\), it would give \(T^a u<u\), contradicting \(f(Tu)=1\). The minimum on the path to \(u\) has a value at most \(u\), by the slope condition from that point on. Thus every counted extension has its mark below \(V\). The two signs leave exactly \(\sum_{r=\ell-e-d}^{\ell-e-1}\mathcal H_r(u)=dP_\ell(u)\). Since \(V\le Tu<3V/2\), \(K-1\le\ell<N\). This cancels the entire subtracted sum in (P2). All rearrangements here use finitely many heights and convergent sums of each sign by (P1).

\subsection{6.3. Four differences tested on the same sites}\label{four-differences-tested-on-the-same-sites}

Let \(r_h(z)\) be the number of odd inputs to \(T\) in the first \(h\) steps from \(z\), and write \(\mathcal U_h\) for the set of binary words with \(3^{r_t}>2^t\) for \(1\le t\le h\). Include the empty word. For \(z\ge V\), (P3) determines exactly the terms left after §6.2. Put \(i=k-r_h(z)\). For each \(0\le i<N\) we need \[
 m3^i2^h\le z<2m3^i2^h,\qquad
 \text{the word from }z\text{ lies in }\mathcal U_h,\qquad
 i+r_h(z)<N.                                                       \tag{P4}
\] Indeed \(h\) is unique when it exists. The corresponding \(k\) is at least \(K\), since \(T^h z\ge z\ge V\). The weight at this mark for shift \(e\) is \(f(z)(\mathcal S_{i-e}(z)-\mathcal S_{i-e-d}(z))\). At index zero an empty remainder would give \(k\le e+d<K\). The first step of the nonempty remainder has slope above one, so its starting site \(z\) is odd. Hence the zero convention in (P1) introduces no even starting site. The allowed \(i\) in (P4) need not be consecutive. For each \(i\) the last test in (P4) depends on the word alone and is common to all four shifts.

Write \(w=(100,40,12,3),\ w_*=\sum_{j=0}^3 w_j=155,\ e_j=20j\), indexing \(w\) from zero. Put \[
 \Xi_i=\sum_{j=0}^3 w_j(R_{i-e_j}-R_{i-e_j-d}),\qquad
 \mathcal F_*=\frac1{w_*}\sum_{j=0}^3 w_j F_N^{(e_j)}.
\] We may replace each \(\mathcal S_u(z)\) by \(R_u(z)/z\) at an absolute cost at most \((u+1)R_u(z)/z^2\), including \(u=0\). At zero the exact error is \(1/[z(3z+1)]\). For \(u\ge1\), we have \(C_{u-1}\le(u-1)/3\) on these paths and \(z\ge\max(V,3^u)\). Starting at \(H=\max(V,3^u)\), a sum of \(R_u(z)/z^2\) costs at most \(3^u/H^2+1/H\le2/H\), by complete periods. Each sign uses each \(u\) at most once per \(z\) and shift. Thus the error in \(\mathcal F_*\) is at most \(4\sum_{u\ge0}(u+1)/\max(V,3^u)<2^{-53}\). For the last inequality one may use \(V\ge2^{71}\) and bound the part with \(u\ge150\) by \(1000/3^{150}\).

To write the remaining sum, fix \(i,h\) and a word \(\epsilon\in\mathcal U_h\), with \(r\) ones. Put \(L=3^i2^h\). For each \(m\le a<2m\) and each \(u\bmod3^i\) there is exactly one \(z_{a,u}\in[aL,(a+1)L)\) with this word and this ternary residue, by parity coding and coprimality. Use the blocks \((a+1)L>V\), starting at \(a_0\), and skip an empty group. Put \[
 c_a=\frac L{\max(V,aL)},\quad C=\sum_{a=a_0}^{2m-1}c_a,\qquad
 Q_\epsilon(u)=\frac1C\sum_{a=a_0}^{2m-1}
                     f(z_{a,u})\frac L{z_{a,u}} .
\] Thus \(0\le Q_\epsilon\le1\), also on the block containing \(V\). The exact reciprocals occur on both signs of \(\Xi_i\). We have \[
 \left|\mathcal F_*-
 \frac1{dw_*}\sum_{i<N}\sum_{h\ge0}
  \sum_{\substack{\epsilon\in\mathcal U_h\\i+r<N}}
       2^{-h}C\langle \Xi_i Q_\epsilon\rangle\right|<2^{-53}.
                                                                    \tag{P5}
\] The indices \(i\) start at zero. There are only finitely many terms, since \(h<\lambda r\) for a nonempty word in \(\mathcal U_h\). Later we extend upper bounds to all words in these sets \textbf{after} making the bounds nonnegative.

\subsection{6.4. The cost of deleting inverse histories}\label{the-cost-of-deleting-inverse-histories}

We next decompose \(\Xi_i\) into differences on disjoint sets of ternary digits and a remainder estimated from above. On the inverse binary space let \(\mathcal J(t)\) be \(3^{r_v}<2^v\) for every \(1\le v\le t\), and set \(h(b)=\lfloor\lambda b\rfloor\). The restriction defining \(R_b\) is exactly \(\mathcal J(h(b))\). Indeed the first \(b\) ones must occur at \(t_j>\lambda j\). A word satisfying the restriction cannot have a further one by \(h(b)\), and a violation at any of these \(b\) ones is seen by then.

Fix a shift and put \(n=i-e_j,\ a=n-d\). For \(n>d\) choose \(a=b_0<b_1<\cdots<b_c=n\) and cuts \(h(a)\le t'_1\le\cdots\le t'_c=h(n)\). Start with the subdensity \(L_0\) of \(W_n\) restricted by \(\mathcal J(h(a))\). At cut \(p\), keep all earlier restrictions, impose \(\mathcal J(t'_p)\), then delete certain counts of ones. Use \(L_p\) for the retained subdensity and \(B_p\) for just the extra deletions at that cut. In each case the continuation after the cut is free. Thus \[
 R_n\le L_c+\sum_p B_p,\qquad \Pi_a L_0=R_a,\qquad
 L_{p-1}\ge L_p+B_p .
\] Subtract the initial projection and telescope to get the pointwise inequality \[
 R_n-R_a\le
 \sum_{p=1}^c(\Pi_{b_p}-\Pi_{b_{p-1}})L_p+
 \sum_{p=1}^c(1-\Pi_{b_{p-1}})B_p .                              \tag{P6}
\] The negative projection of each deletion is essential.

Write \(\delta_{k,l}=v(W_k-W_{k-l})\), \(1\le l\le k\). For a deleted prefix with \(j'\) ones at cut \(p\), the mean of the positive part of its term in the last sum is at most the probability of the prefix times \[
 \begin{cases}
 \delta_{n-j',\,n-b_{p-1}},&j'\le b_{p-1},\\
 1,&j'>b_{p-1}.
 \end{cases}                                                       \tag{P7}
\] In the first case it fixes a residue modulo \(3^{j'}\) and places an affine copy of \(W_{n-j'}\) on the remaining digits, with unit scale \(2^{-t'_p}\). Projection to \(b_{p-1}\) digits projects that same copy to \(b_{p-1}-j'\) digits. The resulting difference has mean zero. In the second case use the full mass. Appendix C gives bounds for (P7) using \(k\) through 43 and monotonicity in \(k\) for fixed \(l\).

At the first cut delete all counts below \(s=7\), using the full mass on those counts. At each cut with digit interval \((a',b']\) retain at most \(a'\) ones. We use only partitions with \(a\ge s\). An alternative at \textbf{every} \(n\ge0\) is to pay \(\langle R_n\rangle\) and keep no differences. Another, for \(n>d\), is to use \(R_n\le L_0\) and apply (P7) to all of \(L_0\) at the initial cut with \(b_{p-1}=a\). At negative \(n\) both contributions are zero.

\subsection{6.5. A common weight on the first seven ternary digits}\label{a-common-weight-on-the-first-seven-ternary-digits}

Choose a positive function \(H\) modulo \(q=3^s\), and let \(D\) be its mean on the units divided pointwise by \(H\). Then \(\langle\mathbf1_{3\nmid y}/D\rangle=2/3\). Consider the first sum of (P6). Its terms are supported on the units, since at least \(s\) ones have been seen. They have mean zero, and are orthogonal for the inner product with weight \(D\). In fact \(D\) is measurable before any of the digit intervals. The same holds across the four shifts since the intervals \((i-e_j-d,i-e_j]\) are disjoint.

Let \(Z\) be the sum of these retained terms with the factors \(w_j\), and \(B\) the sum of all deletion bounds with those same factors. For \(0\le Q'\le1\) suppose \(\Pi_s Q'\le U\) on all unit classes. Use this condition only for \(i\ge s\), and otherwise take \(U=1\) and \(Z=0\). The probability with density \(\tfrac32\mathbf1_{3\nmid y}/D\) has \(Q'\)-mean \(\mu\le U\). Its variance is at most \(\mu(1-\mu)\le v_0(1-v_0)\), \(v_0=\min(U,1/2)\). Subtract \(\mu\) against \(Z\) and apply Cauchy--Schwarz. We obtain \[
 \langle \Xi_i Q'\rangle\le B+
             2\sqrt{v_0(1-v_0)}\sqrt{\langle D Z^2\rangle/6}.       \tag{P8}
\] Here we take \(0\le U\le1\). With no continuation test the factor in front of the last square root is one. Equation (P8) bounds an average against the actual test in (P5), even if its values depend on every ternary digit.

To estimate the square take an interval \((a',b']\), cut length \(t\), and retained count \(j\) with \(s\le j\le a'\). Let \(P_j\) be the prefix subdensity on \(3^{b'}\), and \(L_j^+\ge\langle D P_j^2\rangle\). Convolution with the suffix is by a measure on multiples of \(3^j\). It and the two projections commute with multiplication by \(\sqrt D\). As in §3.1 a single row contributes to the norm divided by \(\sqrt6\) at most \[
 \sqrt{L_j^+/6}\ u(a'+1-j).
\] For a set of counts in a common interval of 256 integers with \(a'+1-j\ge12\), the corresponding joint bound is \[
          \left(\frac{4.201}{6}
                    \sum_j L_j^+ E_{a'+1-j}^2\right)^{1/2}.        \tag{P9}
\] Indeed apply Parseval to the weighted prefixes. At each surviving frequency of conductor \(3^k,\ a'<k\le b'\), the multipliers are \(\chi_{k-j}(2^{-t}\xi)\) at reductions of the \textbf{same} unit. Use (5) and Cauchy--Schwarz with \(E_{k-j}\le E_{a'+1-j}\). Add the bounds in norm within an interval and square. Add these squares across intervals with squared shift weights, by the orthogonality just proved. This gives an upper bound on \(\langle DZ^2\rangle/6\).

\subsection{6.6. A lattice bound for the weighted square}\label{a-lattice-bound-for-the-weighted-square}

Here are details giving \(L_j^+\) and specifying the finite choice of \(D\). At length \(t\) write the real prefix carry as \(C^{[t]}\) as in §2.2, and put \(A=3^{b'}2^{-t}\). Within the row the integers \(2^t C^{[t]}\) are distinct, by the last differing bit. Within one residue the carries are separated by at least \(A\). If there are \(k\) of them, the sum there of \(1+2\lfloor C^{[t]}/A\rfloor\) is at least \(k^2\). Thus, writing \(C=C^{[t]}\) locally, \[
 \langle DP_j^2\rangle\le
        \mathbb E\left[D(C)\bigl(2C+A(1-2\{C/A\})\bigr)\right].   \tag{P10}
\] The expectation includes the retained row indicator, and the braces \(\{C/A\}\) denote fractional part. Indeed each count contributes \(3^{b'}2^{-t}\) to the density in its class. Since the expression multiplying \(D(C)\) is nonnegative, first enlarge \(D\) to \(d_0/Q_0\) with \(Q_0=2^{78}\) and \(d_0(y)=\lceil Q_0D(y)\rceil\).

Use the initial length \(l=14\). For each count \(r\) let \(B_r\) list \(c=2^l C^{[l]}\) on \(\mathcal J(l)\) with \(r\) ones. Increasing \(H\) on a class lowers its relative weight in the second moment in (P8). We choose \(H\) from the initial carries. Any positive choice on the first \(s\) digits normalized as in §6.5 works. The bits remain fair. Put \(m_r=3^{\min(r,s)}\) and \[
 \begin{split}
 z_y&=\sum_r 27^r23^{l-r}m_r
  \sum_{\substack{c\in B_r\\c2^{-l}\equiv y\bmod m_r}}
                   (10c+2^l+6\cdot3^r),\\
 H(y)&=\max\!\left(128,\left\lfloor
          \sqrt{\frac{2^{20}z_y}{10\cdot100^l}}\right\rfloor\right).
 \end{split}
\] Normalize as in §6.5. In partitions using (P10), all deletion cuts come at lengths at least \(l\). Fix the remaining bits after \(l\) and the initial count \(r\). The tests on partial counts then give the same outcome for all \(c\in B_r\), since each such word already satisfies \(\mathcal J(l)\). The address of the weight is \(c2^{-l}+a\bmod q\) for \textbf{one} translation \(a\equiv0\bmod m_r\). This translation can be nonzero when \(r<s\). For \(c\in B_r\) set \[
 U_r=\max_a\sum_{c\in B_r}d_0(c2^{-l}+a),\qquad
 V_r=\max_a\sum_{c\in B_r}c\,d_0(c2^{-l}+a),\qquad
 u_c=\min_a d_0(c2^{-l}+a)
\] over these translations. Empty rows can be omitted.

Transport the ordinary mass for deletions. Separately transport a majorant \(M_j\) for the weighted mass and \(V_j^+\) for the weighted expectation of \(2C\), initialized by \(U_r/(Q_0 2^l)\) and \(V_r/(Q_0 2^{2l-1})\), respectively. Both masses advance by averaging with their one-place shift. At time \(t\), with right-hand quantities from time \(t-1\), use \[
 (V_j^+)_{\rm new}
   =\tfrac12(V_j^++V_{j-1}^+)+3^{j-1}2^{-t}M_{j-1},
\] with absent entries zero. For any fixed suffix the added carry is nonnegative and common in the initial row. Thus \(V_r\) covers the initial part and \(U_r\) covers the added part even if the maximizing translations are different. Erase all three quantities at counts failing the tests. This also bounds the sum of the majorants obtained by considering each initial count separately.

For the subtracted term in (P10), sort the numbers \(x_c=\{2^{t-l}c/3^{b'}\}\) in \(B_r\). The remaining bits act on these fractional parts by a common translation modulo one. The minimum translated sum with weights \(u_c\) is \[
     D_r'=\sum_c u_c x_c+
         \min_{c\in B_r}
             \left(\sum_{x_v<x_c}u_v-x_c\sum_v u_v\right).
\] The sum increases between jumps and at a jump all ties wrap together. Using the first index of a tie gives this formula. For each accepted suffix the coefficient of \(A\) in (P10) is thus bounded by \((U_r-2D_r')/Q_0\) before multiplying by the word probability. The factor \(\gamma_r=1-2D_r'/U_r\) lies in \([0,1]\) by averaging over translations and using \(\sum u_c\le U_r\).

Consequently the coefficient of \(A\) is at most the maximum of \(\sum_r\gamma_r y_r\) over \[
  0\le y_r\le\frac{U_r}{Q_0 2^t}\binom{t-l}{j-r},\qquad
                         \sum_r y_r\le M_j .
\] Indeed take \(y_r\) equal to \(U_r/(Q_0 2^t)\) times the number of accepted suffixes, ignoring all restrictions for the separate capacities. Fill the capacities in decreasing order of \(\gamma_r\). If they are exhausted, any remaining allowance in \(M_j\) is unused. The result times \(A\), added to \(V_j^+\), gives \(L_j^+\). One can always use \(V_j^++A M_j\) instead.

\subsection{6.7. A binary continuation inside each ternary class}\label{a-binary-continuation-inside-each-ternary-class}

For a word in (P5) we now bound \(\Pi_s Q_\epsilon\) as needed in (P8). Use \(s\le i\le204,\ h\le320\). After fixing the lowest \(s\) ternary digits, the sites in any consecutive run of the blocks of §6.3 form a progression of step \(2^h3^s\). Each block has \(q'=3^{i-s}\) sites. Their images after \(h\) steps form a progression of odd step \(3^{r+s}\), so any \(2^t\) consecutive images realize every length \(t\) word exactly once.

Consider the blocks \(a_0\le a<b\) and let \(b^*=\min(2m,6\lceil b/6\rceil)\). If \(f(z)=1\), then at every length \(t\) tested after the first \(h\) steps, including zero, the subsequent count \(j_t\) must satisfy \[
     2^t\le c\,3^{j_t},\qquad
               c=\frac{b^*3^{i+r}}{V}(1+2^{-58}).                 \tag{P11}
\] Indeed \(z<b3^i2^h\) and all odd inputs are at least \(V\). The multiplicative correction to the linear iterate is at most \((1+1/(3V))^{2048}\le1+2^{-58}\), by the geometric majorant. Here \(h+t\le320+\lfloor\log_2(m3^{204})\rfloor<2048\).

To bound the count on \(n'=(b-a_0)q'\) consecutive sites, use zero if \(c<1\). Otherwise count words satisfying (P11) through each length \(t\le\lfloor\log_2 n'\rfloor\) by Pascal addition, deleting counts that violate (P11) after each step. Denote the counts by \(P_t\), including \(P_0=1\). An interval of length \(2^t\) has at most \(P_t\) possible successes of the test. For general \(n'\), read its binary digits from low to high, starting with zero. At digit \(t\), add \(P_t\) if the digit is one and cap the result by \(P_{t+1}\) if there is another digit. This is an upper bound \(H_b\). A new digit adds a whole block, and the current interval of length below \(2^{t+1}\) can be extended to that length for the cap. This uses only the parity test on the extended progression. The cap applies to the remainder before adding the next full block. For example at length three the bound is \(\min(P_0,P_1)+P_1\).

With \(c_{2m}=0\), summation by parts now gives \[
       \Pi_s Q_\epsilon\le U=
       \frac1{q'C}\sum_{b=a_0+1}^{2m}
                              (c_{b-1}-c_b)H_b .                 \tag{P12}
\] In fact \(f(z)L/z\le c_a f(z)\) on each block and the partial counts are bounded by \(H_b\) on \textbf{each} low-digit class. We use the trivial bound one elsewhere. The common denominator \(C\) in (P5) and (P12) permits a saving in (P8) without changing the reciprocal weights of the signed sum.

\subsection{6.8. The comparison beyond the finite sum}\label{the-comparison-beyond-the-finite-sum}

We give the change from \(\mathcal F_*\) to \(\kappa\bar f\) separately, since the heights here are smaller multiples of ternary periods than in (20). In §§6.8--6.9 the symbols \(b_0,b_1\) denote the following coefficients. The cut depths of §6.4 will no longer be used. Put \[
 A_0=\sum_{a=m}^{2m-1}1/a,\qquad b_0=0.55+5/(2m),\qquad
 b_1=0.55+5/(6m).
\] For shift \(e\) take \(k_0=N-e\), and for \(k\ge k_0\) use height \(X=m3^{k+e}\). Let \(d_k,m_k\) be the first schedule in §5.2, \(\mathcal V_k=\mathcal V(k,d_k,m_k)\). Then \(d_k\ge d\). We claim \[
 \begin{split}
  |\kappa\bar f-F_N^{(e)}|&\le T_e+2^{-53},\\
 T_e&= b_0(d_{k_0}-d)\frac{\mathcal V_{k_0}}{d_{k_0}}+
       \sum_{k\ge k_0}
        \frac{A_0+b_1(d_{k+1}-d_k)}{d_k}\mathcal V_k .
 \end{split}                                                       \tag{P13}
\]

Start at \(F_N^{(e)}=F_{k_0+e}^{(e)}\) and change \(d\) to \(d_{k_0}\). At each advance apply (P2) at index \(k+e\) with width \(d_k\) on both sides. The boundary term vanishes since \(X>3V/2\). Then change the width at \(3X\) if prescribed. In the advance, replacing \(\mathcal H_j\) by \(W_j(x)/x\) gives the mean-zero difference \((W_k-W_{k-d_k})/d_k\) on \([X,2X)\). Group this interval into the \(m\) blocks of length \(X/m\), each a whole number of ternary periods. Bounding the two signs separately costs \(A_0\mathcal V_k/d_k\).

For a change of width at height \(Y\), crossings use the evens in \([Y,2Y)\) and the odds in \([2Y/3,Y)\) with opposite signs. For a mean-zero ternary function of period \(q=3^k\) this costs at most \((\tfrac12\log3+5q/(2Y))\) times its half first norm. Apply (18) to the two parities, or bound the first reciprocal and integrate at step \(2q\) on each residue. The coefficient is at most \(b_0\) at \(Y=X\) and \(b_1\) at \(Y=3X\). To check the half first norm, the coefficient of \(\Delta_iW_k\) in a width \(w\) ending at \(k-1\) is \(\min(1,(k-i)/w)\) for \(i\le k\). Changing \(d\) to \(d_{k_0}\) gives differences of one sign with interval superlevel sets of their magnitudes and maximum \(1-d/d_{k_0}\). At the new height the averages end at \(k\). Changing \(d_k\) to \(d_k+1\) gives magnitudes at most \(1/d_k\) on the same \(d_k\) available digits, again with interval superlevel sets. Section 3.1 applies to both changes after normalization.

To bound the replacement error, \(0\le C_{j-1}<(3/2)^j\) for \(1\le j\le k\). On \(x\ge2X/3\) this gives \(C_{j-1}/(x-C_{j-1})\le2^{-k}\). Each average of \(W_j\) has mean one and period dividing \(X\), including when \(e=0\). On \([2X/3,X)\) its mass is at most the mass \(X\) of a full period of length \(X\), so the reciprocal sum is at most \(3/2\). On \([X,6X)\) the mass is \(5X\), giving a reciprocal sum at most 5. Counting both averages at each of the three operations therefore costs at most \(6(3/2+5)2^{-k}<50\cdot2^{-k}\). Here \(k_0=680-e\ge620\). Even starting at \(k=600\), the sum is at most \(100\cdot2^{-600}<2^{-593}<2^{-53}\).

Finally the limit of the crossing sums is \(\kappa\bar f\). After the same replacement, reduce the \(W_j\) to one fixed \(W_l\) for \(l\le k-d_k\). As in (16) complete periods bound the error by a constant times \(\sum_{i>l}v(W_i-W_{i-1})\), which tends to zero by Lemma 7. For fixed \(l\), §4.2 gives the same mean of \(f\) on each class modulo \(3^l\) with either parity. The two intervals give \((\bar f/2)(\log2-\log(3/2))=\kappa\bar f\). This proves (P13).

\subsection{6.9. The finite calculation}\label{the-finite-calculation}

Here we specify how the estimates combine. The supplement gives the complete finite lists and arithmetic. An upper bound \(B_i(v)\) on (P8) at \(v_0=v\) is obtained by trying choices in (P6)--(P9). Each choice for a shift supplies two nonnegative numbers \(x_j,y_j\), namely its deletion cost and its upper square divided by six, before weighting by \(w_j\). Thus one may use any value \[
       \sum_j w_jx_j+
       \sqrt{4v(1-v)\sum_j w_j^2y_j} .                            \tag{P14}
\] For a plain bound use \(v=1/2\), before any binary test. No choice needs to be optimal.

For clarity, the following rules specify the finite search.

\begin{itemize}
\tightlist
\item
  For each \(n=i-e_j\) use the alternatives after (P7). For \(n\ge50\) also try equal digit widths \(g\mid20\), with cuts \(t=\min(h(n),h(b')+o)\) at successive upper indices \(b'\), deleting counts above \(b'-g-k\). The triples \((g,o,k)\) are given by \texttt{configs} in \hyperref[resource1]{lowtrits.py} and \texttt{splits} in \hyperref[resource2]{descent.py}. In these partitions every cut has length at least 14. At the first cut remove counts below seven as in §6.4. The alternative applying (P7) directly at \(h(a)\) needs no such length restriction. Use units \(Q_0^{-1}\) for probabilities, weighted masses, \(V_j^+\), norm bounds and costs, and \(Q_0^{-2}\) for squared costs, rounding bounds upwards. When the largest possible surviving count is \(j_0\) with \(3^{j_0}<2^t\), one unit covers \(3^{j-1}2^{-t}M_{j-1}\) at \(j\le j_0-50\) if the previous mass numerator is below \(3^{50}\). Use the fractional correction for \(b'\le370\) and \(M_j\ge2^{-23}\). Round the capacities and the factors \(\gamma_r=1-2D_r'/U_r\) upwards and the saving subtracted from the uncorrected bound downwards. In (P9) use the grouping rule at the end of §5.2 with exposure \(t\).
\item
  Use the shifts \(j\) with \(i-e_j\ge0\) and call their weights active. Discard dominated pairs. After multiplying each \(y_j\) by \(4v(1-v)\) and rounding up, denote the result by \(y'_j\). Given \(z>0\), choose the pair minimizing \(2zx_j+w_jy'_j\) at each shift, then take the upper square root of \(\sum_j w_j^2 y'_j\) as the next \(z\), using at least one grid unit. Start at the sum of active weights and at \(1/512\), and use seven iterations each. Evaluate the actual upper bound (P14) at the chosen pairs, retaining the best value or the sum of active weights. The latter also follows by using full mass at each shift.
\item
  Write \(p_h=2^{-h}|\mathcal U_h|\). Before division by \(dw_*\) the plain bound in (P5) is \(\sum_{i<N} B_i(1/2)\allowbreak\sum_{h\ge0}p_h C\), with \(C=0\) on empty groups. Compute \(p_h\) through 1100 by Pascal addition with the strict prefix test. The remaining sum of \(p_h\) is at most \(0.966^{1101}/(1-0.966)\), since \(\mathbb E\sqrt{3^{r_h}/2^h}=((1+\sqrt3)/\sqrt8)^h\). For fixed \(i\) at most the first contributing \(h\) has incomplete blocks. On all full groups \(C=A_0\).
\item
  At \(s\le i\le204,\ h\le320\), take only savings verified by (P12) for the very same \(C\). Round \(U\) up on a grid of step \(2^{-14}\) and cap at \(1/2\) to obtain \(v\). Subtract \(2^{-h}C\max(0,B_i(1/2)-B_i(v))\) per word. Here \(B_i(1/2)\) is exactly the upper bound used in the plain sum. The subtraction replaces it by the smaller of two valid upper bounds. Compute this saving exactly or round it down. For fixed \(i\) group the full blocks by count \(r\). The barrier in (P11) then uses \(i+r\), and the length of the progression in (P12) uses \(3^{i-s}\). It is safe to stop taking savings at any \(r\). In particular all priced terms are nonnegative, so including words with \(i+r\ge N\) still gives an upper bound.
\end{itemize}

The resulting upper bounds \(L_J\), \textbf{after} division by \(dw_*\) and before the error in (P5), are as follows.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rr@{}}
\toprule\noalign{}
\(J\) & \(10^{12} L_J\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
220 & 65906514236 \\
221 & 64894819416 \\
224 & 61932854568 \\
236 & 51629670115 \\
244 & 45919307619 \\
256 & 38744840524 \\
287 & 26458196800 \\
\end{longtable}
}

For example, at \(J=220\) the plain bound is at most \(0.090141538912\) and the certified saving is at least \(0.024235024676\). For (P13) take the finite summands in (19) times \((A_0+b_1 h)/(0.698+0.103h)\) for \(h=d_{k+1}-d_k\). From 4096 on multiply (21) by the larger of the two possible ratios. The initial width changes use the same \(\mathcal V\). This gives \[
       \frac1{w_*}\sum_j w_j T_{e_j}\le0.005514535285444 .
\] Finally \(\kappa=\operatorname{arctanh}(1/7)\). Equations (P5) and (P13) give \[
 1-p(2^J)\le
 \frac{L_J+0.005514535285444+2^{-52}}
      {\displaystyle\sum_{k=0}^9\frac{7^{-(2k+1)}}{2k+1}} .
\] Direct rational comparison gives the seven strict inequalities in the table of Theorem 1(a). To see the effect of the binary continuation, use \(0.090141538912\) for \(L_{220}\) in this last display. The resulting lower bound for \(p(2^{220})\) is \(0.334987589\). Subtracting the certified saving \(0.024235024676\) raises it to \(0.503472365\), with the same tail estimate. \(\square\)

\subsection{6.10. The two bounds in (1)}\label{the-two-bounds-in-1}

We give the final comparison for \(V_*=29\cdot2^{91}\) and \(V_0=2^{71}\). \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{Appendices F--H} are part of the proof of (1). They supply the estimates used below.

We retain the permanent miss indicator \(f\), the inverse weights in (P1) and the final index \(N=680\). In place of a single height \(22\cdot3^k\) we average heights at scale \(3^k\) as in F.1. The advances start at \(K-1\), where \(K=\min\{k\ge0:2\cdot3^k>V\}\). For \(V_*\) this gives \(60\), where the formula in §6.1 would give \(58\). The width \(d\), the shifts \(e=jd\) and their weights \(w_j\) follow the schedule in F.2. The initial shifts satisfy \(e+d\le K-1\). The cancellation in F.2 and the error estimates in F.3 use \(k\ge44\) and \(V\ge2^{71}\), with the restricted weight estimate of §6.3. The conditions \(2m3^{80}<V\) and \(80<K<N\) of §6.1 do not apply here.

For \(L=3^i2^h\), the interval \([mL,2mL)\) in (P4) contains \(m\) sites of each translate of \(L\mathbb Z\). The sum of their reciprocals depends on the translation. To equalize the weights we average the crossing height using the distribution function \[
 F(x)=\min\left(1,\sum_{j\ge1}\frac{x^2}{j(j+x)}\right)
 \qquad (x\ge0).
\] For the unclipped average put \(w(x)=(F(x)-F(x/2))/x\) and \(w(0)=0\). For every \(0\le\theta<1\), \[
                    w(\theta)+w(1+\theta)=\log 2 .
\] In fact \(w(x)\) on \([0,1]\) is the sum over odd \(j\) of \(x/(j(j+x))\), and the identity follows by telescoping as in Appendix F. Thus we need just two sites in each joint binary and ternary class, of equal total weight across classes before clipping. For the calculation we omit heights at most \(\delta=2^{-14}\) times the scale. Thus F.1 uses \(\chi(x)=(F(x)-F(\delta))_+\) and the difference \(g(x)=\chi(x)-\chi(x/2)\). The weight at a positive site \(z\) is \(g(z/L)/z\le w(z/L)/L\). The remaining mass in the limiting comparison is \(c_*=1-F(\delta)\ge1-2^{-27}\).

For a fixed inverse depth \(i\), different times since the minimum in §6.2 give the same signed difference of restricted densities, provided the depth weights have not changed. We add their tests of \(f\) before applying the square bound. For example, if the tests at two times have incompatible binary continuations, taking the maximum separately at each time can overestimate the variance of their sum. Appendix G counts continuations for the two sites with a common offset and, at selected depths, for several times with the same initial binary digits. On the other side of the pairing, Appendix H bounds the signed difference using the same frequency in both factors of a square.

For clarity the final comparison is given here. Use the index \(k\) for the advance from scale \(3^k\) to \(3^{k+1}\). Keep \(\chi\) fixed throughout. The first change of depth weights takes effect on the advance at \(k=S\), where \[
               (K,S)=(60,140)\quad\text{or}\quad(45,113)
\] in the order of the columns below. Appendices F--H bound \(10^{12}c_*\kappa(1-p(V))\) above by the sum of the following integers. The rows for advances exclude changes of the weights. A change at 180 is included with the first changes. The \hyperref[resource3]{two numerical records} list the contributions in table order. In the \hyperref[resource4]{calculation of the sums}, the first two rows are the outputs of \texttt{nested.test} and \texttt{rates.intermediate}. F.3 gives their partial sums by inverse depth and the rounding rule. The rows for advances use (F10) and (H3), those for changes use (F11) and (H8), and the comparison from 680 uses (F12) with H.6.5. The last two allowances come from (F9) and the replacement estimate in F.4.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Contribution
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_0\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Advances \(K-1\le k<S\) & 53,853,703,563 & 103,326,247,450 \\
Advances \(S\le k<180\) & 6,447,016,129 & 15,263,623,645 \\
Changes at \(S\) and \(180\) & 676,346,300 & 1,209,730,984 \\
Advances \(180\le k<680\) & 9,492,813,840 & 9,492,813,840 \\
Changes strictly between \(180\) and \(680\) & 321,203,293 & 321,203,293 \\
Comparison from \(680\) to the limit & 1,094,153,120 & 1,094,153,120 \\
Errors in advances and in the limiting comparison & 953,675 & 953,675 \\
Allowance for the changes & 2 & 3 \\
\textbf{Total \(C\)} & \textbf{71,886,189,922} & \textbf{130,708,726,010} \\
\end{longtable}
}

Since \(\kappa=\operatorname{arctanh}(1/7)\), put \[
 D=10^{12}(1-2^{-27})
                  \sum_{j=0}^6\frac1{(2j+1)7^{2j+1}} .
\] Then \(D<10^{12}c_*\kappa\), so \[
 p(V)>1-C/D,\qquad
 \left\lfloor 10^{12}(1-C/D)\right\rfloor
 =\begin{cases}
 500238649944 & (V=V_*),\\
 91297376510 & (V=V_0).
 \end{cases}
\] These inequalities give (1) upon applying the estimates proved in Appendices F--H and the finite checks described in Appendix E.

\section{7. What a failed passage costs}\label{what-a-failed-passage-costs}

Fix an odd source \(z\in I_N\) and work with the unnormalized measure \(\sum 1/z\) on such sources. A passage \(k\to k-g\) starts at \(Y_k\) and succeeds if \(Y_{k-g}\) is reached within \(k\) further steps. An arrival at \(k\) is called active if every one-level passage from \(N\) down to \(k\) has succeeded. The arrival at \(N\) is active. A successful passage from an active arrival makes every intermediate arrival active. Indeed it takes at least \(k-l\) steps to reach \(I_l\), leaving at most \(l\) of those \(k\) steps. Thus a sequence of successful passages to \(J-1\) proves \(f_J=0\), even if it passes over \(J\) in a single group of levels.

\subsection{7.1. One odd count and all arrival times}\label{one-odd-count-and-all-arrival-times}

Write \(r_k^*\) for the number of odd inputs before \(\tau_k\), and set \[
 H_k^*=2^k\log\frac{2^{\tau_k}Y_k}{3^{r_k^*}z}.
\] A bound per incoming count at an active arrival holds for each fixed value of \(r_k^*\), summed over all possible arrival times. The star distinguishes this actual accumulated correction from the weight \(H_j\) on residues. The logarithm is the sum of \(\log(1+1/(3x))\) at preceding odd sites \(x\). On an active arrival the part at level \(l>k\) has at most \(l\) steps with sites at least \(2^l\). Consequently \[
  0\le H_k^*\le(k+2)/3,\qquad
  \sum_{\substack{z\ {\rm odd}\in I_N\\Y_k=y,\ r_k^*=r\\H_k^*\in I}}
                   1/z\le 2^{-k}|I|/2+2^{1-N}.                    \tag{29}
\] The second assertion is for an interval \(I\) of possible corrections and all arrival times, with \(y,r\) fixed. On the \(\log z\) axis the intervals repeat with period \(\log 2\), so their union in one octave has length at most \(2^{-k}|I|\) and at most two pieces. Keep the first reciprocal in each piece and integrate with spacing two. In particular there is no factor for elapsed time.

We use the sharper bound \(H_k^*\le0.155k\) at \(k>670\). Consider a completed one-level passage at \(l>k\) with successive sites \(u_0,\ldots,u_e\), \(e\le l\), and put \(z_i=2^l/u_i\). On an even step \(z_{i+1}=2z_i\), and on an odd step \(z_{i+1}\le2z_i/3\). As \(z_0\le1<z_e\), \[
 2^l\sum_{i<e,\ u_i\ {\rm odd}}\frac1{3u_i}
   \le\tfrac14\left(\sum_{i<e}z_i+z_0-z_e\right)
   \le\tfrac14\sum_{i<e}z_i.
\] Writing \(\alpha=\log_3 2,\ \epsilon=l/(3\cdot2^l\log3)\) and \(v=\log_3(u_0/2^l)+\epsilon\), one has \(z_i\le3^\epsilon 3^{-\{v-i\alpha\}}\) before the drop. Indeed the actual nonnegative logarithm plus a number in \([0,\epsilon]\) is \(v-i\alpha\) modulo 1. The sum of the last fractional-part factors over a block of length \(h\le84\) is maximized at a jump \(v=t\alpha,\ 0\le t<h\), by monotonicity between jumps. At a jump the factors are \(2^{i-t}\) times the power of three putting them in \((1/3,1]\). Direct rational summation gives less than \(0.612 h\) for \(h=84\) and less than \(0.612h+1\) for shorter blocks. Since \(3^\epsilon<1.001\), full blocks and a remainder give \(\sum_{i<e}z_i\le0.613l+1.001\). Summing over \(l>k\) yields \(H_k^*\le(0.613(k+2)+1.001)/4<0.155k\).

\subsection{7.2. Binary tests for failures}\label{binary-tests-for-failures}

A miss of the level \(k-g\) through time \(t\le k\) means that all sites through that time from \(y=Y_k\) are at least \(2^{k-g+1}\). In the numerical tests of this section \(t\le2160\) and the actual target is at least \(2^{240}\). For a word write \(r_j\) for its count in the first \(j\) bits. A necessary condition is \[
 \frac{2^j}{3^{r_j}}\le 2^{g-1}(y/2^k+2^{-60})
              \quad(0\le j\le t).                                \tag{30}
\] Indeed the accumulated logarithm is at most \(2160/(3\cdot2^{240})\), and \(2(\exp(2160/(3\cdot2^{240}))-1)
<2^{-60}\). One may always enlarge \(g\) on the right of this necessary condition.

Let \(P(c,t)\) be the fair probability that \(2^j/3^{r_j}\le c\) through \(t\), including time zero. To compute it, split at the unique maximum of this ratio. The reversed part up to the maximum stays strictly above 1 and ends at most \(c\). The remaining part stays strictly below 1 relative to the maximum. Multiply the corresponding Pascal counts and sum over split times, including empty parts, with factor \(2^{-t}\). The exact comparison uses only integer powers.

At \(k=N\), a first jump of length \(g\) therefore fails with reciprocal mass at most \(P(2^g(1+2^{-60}),N)\) for \(N\le2160\). We count the entire binary period, using \(1/z\le2^{-N}\). At \(670<k<N\) the bound \textbf{per incoming count at an active arrival}, apart from the endpoint term of (29), is \[
                0.155k\,P(2^g(1+2^{-60}),t)/2 .                  \tag{31}
\] This uses complete periods at the site \(y\), then (29) to return to the sources. No assumption on the distribution of \(Y_k\) among these sites is used.

\subsection{7.3. A smaller interval for the real correction}\label{a-smaller-interval-for-the-real-correction}

For \(J\le k\le670\) we use the preceding 20 levels. In applications \(k+20<N\). Write \(Q_l\) for \(2^l\) times the logarithmic correction on the one-level passage from \(Y_l\). On our paths these earlier passages all succeeded, and \[
              2H_{l-1}^*=H_l^*+Q_l,\qquad H_{k+20}^*\le256 .
\] Choose integers \(h_1,\ldots,h_{20}\ge0\), and set \(b_{20}=256\), \(b_{i-1}=(b_i+h_i/3)/2\). Use (29) at \(Y_k\) with width \(b_0\) when \(H_k^*\le b_0\). Otherwise, for some \(l=k+i\), \(1\le i\le20\), we have \(H_l^*\le b_i\) and \(H_{l-1}^*>b_{i-1}\). Thus \(b_i+h_i/3-Q_l<H_l^*\le b_i\), an interval of width at most \((3Q_l-h_i)_+/3\). A positive width requires \(Y_l\) odd, since an even \(Y_l\) drops immediately. At a given earlier site the path down to \(Y_k\) is determined if it exists. Fixing \(r_k^*\) therefore fixes exactly which count to use in (29) at that earlier site, even if some sites have no eligible count.

Every charged site at \(l=k+i,\ 0\le i\le20\), is prime to 3. The first odd source has already been processed and both branches thereafter preserve nondivisibility by 3. Moreover, for a miss through time \(t\) at \(k\), the first \(t+i\) steps at that site stay at least \(2^{k-g+1}\). It takes at least \(i\) steps to reach \(I_k\). Call a site eligible if it is prime to 3 and satisfies this lower bound for the indicated steps at its level. For \(i>0\) also require the one-level passage at \(k+i\) to succeed, as it does on every path being charged. Let \(F\) bound the fraction of eligible sites in \(I_k\). Let \(V_i(h)\) bound the sum of \((3Q_{k+i}-h)_+\) over eligible sites in \(I_{k+i}\), divided by \(2^{k+i}\). Substituting the widths into (29) gives the following bound per fixed \(r_k^*\), still apart from endpoint terms, \[
             \frac{256F}{2^{21}}+
           \frac16\sum_{i=1}^{20}\min_{h}
                          \{2^{-i}hF+V_i(h)\}.                    \tag{32}
\] Each minimum chooses a common threshold for all sites at that level. No dependence on the unknown value of \(H_k^*\) is allowed.

\subsection{7.4. The last binary digits at the base site}\label{the-last-binary-digits-at-the-base-site}

First divide \([1,2)\) into intervals \([a/32,b/32)\) with \(a=32,35,\ldots,62,\ b=\min(64,a+3)\). At level \(l\) a fixed word of length \(l-5\) has \(b-a\) possible lifts into this interval of scaled heights. At most \(v_{ab}=b-a-\lfloor(b-a)/3\rfloor\) are prime to 3. Write \(u_b=b/32+2^{-60}\). Use a full test with \(t=k\) and \(t'=k-5\), or a shorter test with \(123\le t'\le\min(t,k-5)\). In either case we can use \[
                    F=\sum_{a,b}(v_{ab}/32)P(2^{g-1}u_b,t').     \tag{33}
\]

For a full test there is a second bound. Put \(R=9,\ m=2^R,\ z'=k-R\). For a prefix of length \(z'\) its binary residue \(u\in[0,2^{z'})\) is fixed. Let \(j=r_{z'}\) and \(p=\max_{0\le i\le z'}2^i/3^{r_i}\). All its lifts have the form \[
 y=2^k+2^{z'}v+u,\quad 0\le v<m,\qquad
 T^{z'}y\equiv d+3^jv\bmod m
\] with one common \(d\) and one common forbidden class \(v=h\bmod3\). Let \(P_R(c)\) be the largest ratio \(2^i/3^{r_i}\) through \(R\) bits from residue \(c\bmod m\), including time zero. Define \[
 l(A)=\min(m,\max(0,\lfloor m(A-2^{-60})\rfloor-m)).
\] The condition \(A\le y/2^k+2^{-60}\) requires \(v\ge l(A)\) since \(y/2^k<1+(v+1)/m\). With \(q=k-g+1\), (30) bounds the number of eligible lifts of this prefix by \[
 \max_{\substack{d\bmod m\\h\bmod3}}
 \sum_{l(2^{1-g}p)\le v<m}
 \mathbf1_{v\not\equiv h\bmod3}\,
 \mathbf1_{v\ge l(2^{q-R}3^{-j}P_R(d+3^jv))}.                    \tag{34}
\] The maximum is outside the sum. Add (34) over the prefixes and divide by \(2^k\). Use the lesser of this and (33) in (32).

To evaluate (34), aggregate by the time and count at the prefix maximum, as for \(P(c,t)\), keeping also the total count \(j\). For \(l(2^{1-g}p)=0\) one Pascal walk with \(2^i/3^{r_i}<2^{g-1}(1+1/m+2^{-60})\) suffices. If \(3^j(2+2^{-60})<2^{q-R}\) the prefix endpoint fails. If \(3^j\ge2^q\) every terminal word passes the last test since \(P_R\le2^R\). For the other counts scan \(v\) downwards, keeping one count per pair \((d,h)\) and the largest count so far. At each \(v\) this largest count can increase by at most one.

\subsection{7.5. The preceding levels}\label{the-preceding-levels}

For \(i>0,\ l=k+i\) use the same intervals of scaled heights, each with factor \(v_{ab}/32\). Start with an odd bit, counted at probability \(1/2\). Put \(n=l-5,\ u=t'+i\le n\). The test on the first \(u\) bits is \[
               2^j\le 2^{i+g-1}u_b3^{r_j},\qquad j\le u.         \tag{35}
\] On the length \(n\) word let \(j_0\) be the first time that \(2^j>u_b3^{r_j}\). If there is no violation, use \(j_0=n\) in the following sum. Accumulate \[
 Z=\sum_{\substack{0\le j<j_0\\\epsilon_{j+1}=1}}
                   \min\{1,32\cdot2^j/(a3^{r_j})\}.
\] The last step tested is step \(j_0\), including the step of violation when there is one. A violation implies the actual one-level drop has already occurred by that time, by (30) at level \(l\) with \(g=1\). Before the actual drop every odd contribution to \(3Q_l\) is bounded by the corresponding summand, using both \(x\ge2^l\) and the multiplicative lower bound on the current state.

For a word without a violation the true drop might still be ahead. It occurs by time \(n+5=l\) on these paths. If it has yet to occur, a further \(r\) odd inputs through the drop require \[
                     (a/32)3^{r_n+r}<2^{n+5}.                    \tag{36}
\] Since \(u_b3^{r_n}\ge2^n\) and \(32u_b/a<1.1\), \(3^r<35.2\), so \(r\le3\). Add to \(Z\) the largest such \(r\), or zero if none exists. In the latter case discard the word only if \(2^j\le(a/32)3^{r_j}\) at \textbf{all} times through \(n\). Then the multiplicative lower bound rules out an earlier drop as well. Every retained actual path has \(3Q_l\le Z\) with this adjustment.

At first violation time \(j\), put \(c=u_b3^{r_j}/2^j\). We have \(1/2\le c<1\), and here \(c>1/2\) because \(u_b\) includes \(2^{-60}\) and \(j\ge1\). Round up to \(c'\in\{7,8,\ldots,12\}/12\). Let \(Y_{h,c'}(j)\) be the integral of \((Z-h)_+\) for first violations in this cell at time \(j\). Sum over the height intervals with factors \(v_{ab}/32\) using fair word probabilities, including \(1/2\) for the first odd bit. Let \(S_h(v)\) be the corresponding integral for words with no violation at length \(v\), with the five remaining steps treated as in (36) at that length. Use the following upper bound for \(V_i(h)\) in (32), writing \(d=i+g-1\), \[
 \begin{split}
 &\sum_{j\le u}\sum_{c'}Y_{h,c'}(j)P(2^d c',u-j)\\
 &\hspace{8mm}+
 \begin{cases}
 S_h(u),& t=k,\ t'=k-5,\\
 \displaystyle\max_{u\le v\le685}
 \left(S_h(v)+\sum_{u<j\le v}\sum_{c'}Y_{h,c'}(j)\right),
                                       &\text{short test}.
 \end{cases}                                                       \end{split}
 \tag{37}
\] For \(j\le u\), dividing (35) by the ratio at the first violation forces the remaining word to obey the barrier \(2^d c\). The remaining bits in this count are free fair bits before that test. For later violations the second line bounds the cost by including \(v=n\). The upper limit is \(670+20-5=685\). Short tests may discard restrictions on the last few bits.

Here are details of the upper sums in (37). Round increments of \(Z\) upwards to multiples of \(2^{-16}\). Replace each rounded increment \(z\in[0,1]\) by an independent zero or one of mean \(z\) for that word. Jensen's inequality gives an upper bound for each positive part. Keep the mass and integrals of \((Z-h)_+\) for integer \(0\le h\le82\), by time and count, up to first violation. A zero bit leaves these fields unchanged before the fair factor \(1/2\). On a one update each field of index \(h\) by the convex combination of fields \(h,h-1\) with weights \(1-z,z\), using the field at 0 plus the mass for index \(-1\). This is exactly the expectation in the substituted law. Final integer additions use the same shift rule. Round nonnegative fields up to units \(2^{-92}\). For the subtraction of impossible words repeat the calculation with the lower barrier \(a/32\), the \textbf{same} rounded increments, and all field updates rounded down. The substitution is common to both calculations on every subcollection of words, so this subtracts at most their contribution to the majorant.

For \(h_i\) in (32) use the six candidates formed by adding \(-13,-8,-5,-2,2,7\) to \(2i+\lfloor\sqrt{4i}\rfloor+4+\lfloor10/\lfloor\sqrt g\rfloor\rfloor\) and clipping to \([1,82]\). For a horizon \(t\ge128\) take the least of the short bounds for \(t'=123,\ldots,t-5\) and, when \(t=k\), the full bound. For \(k>670\) use (31). Denote the resulting cost \textbf{per incoming count at an active arrival} by \(D_{k,g}(t)\), before endpoint terms. The budget for endpoints is given in §8.3. All these estimates bound the actual missed paths even when the earlier site used to charge them changes from one path to another.

\section{8. Two restrictions on the incoming odd count}\label{two-restrictions-on-the-incoming-odd-count}

\subsection{8.1. Excluding arrivals with too few odd steps}\label{excluding-arrivals-with-too-few-odd-steps}

Suppose \(N\le1872\). A passage down \(g\) levels with \(s\) odd inputs needs strictly more than \(g-1+\lambda s\) steps, since its starting value is at least \(2^k\) and its endpoint is strictly below \(2^{k-g+1}\). Thus at most \(s\) ones occur among the first \(h_g(s)=g+\lfloor\lambda s\rfloor\) inputs. When \(h_g(s)\le k\) the fraction of sites satisfying this test is \[
                    p_g(s)=2^{-h_g(s)}\sum_{j=0}^s\binom{h_g(s)}j .
\] Conversely a passage completed within \(k\) steps uses at most \[
                    H(k,g)=\lfloor10000(k-g+1)/15849\rfloor      \tag{38}
\] odd inputs, since \(1.5849<\lambda<1.585\).

Let \(\epsilon=2^{-21}\). For each gap \(g\) choose the largest nonnegative cutoffs \(a_g,b_g\) satisfying respectively \[
 \sum_{s<a_g} p_g(s)\le\epsilon,\qquad
 361\sum_{s<b_g}(b_g-s)p_g(s)\le\epsilon .                         \tag{39}
\] Only include terms with \(h_g(s)\le1872\), stopping the cutoff before any inadmissible term. Round each \(p_g(s)\) up in units \(2^{-92}\) before making the choice. For a destination \(l\) let \(d_l^*=\#\{s\ge0:\lfloor\lambda s\rfloor\le l\}\). Capping either cutoff by \(d_l^*\) makes the test fit the actual starting octave.

Put \(N'=16\lfloor N/16\rfloor\). Set \(L_l=0\) above \(N'-68\). Here and in §8 only, \(L_l\) is a lower count, unrelated to (9). In decreasing order from \(N'-68\) to \(J\), use \[
 L_l=\max\left(\min(a_{N'-l},d_l^*),
      \max_{l<k\le N'-68}\{L_k+\min(b_{k-l},d_l^*)\}\right).        \tag{40}
\] Omit an empty inner maximum and fix a maximizing choice at each level, independently of the trajectory.

\textbf{Lemma 8.} Suppose \(N\le1872\), take \(\epsilon=2^{-21}\) and define \(L_l\) by (40). Except on a set of odd reciprocal mass at most \(N\epsilon+2^{-41}\), every active arrival at the levels in (40) has \(r_l^*\ge L_l\).

\emph{Proof.} Take the first violation in descending order. For a comparison with the source, the true gap \(N-l\) is at least \(N'-l\). The fair lower tail at fixed \(s\) decreases with this gap. Counting the complete period at \(N\) with each site costing at most \(2^{-N}\), the first inequality of (39) applies. For a comparison with \(k\), its arrival is active and \(r_k^*\ge L_k\). Write \(c=\min(b_{k-l},d_l^*)\). A violation with \(s\) further odd steps requires \(s<c\) and \(L_k\le r_k^*<L_k+c-s\). There are at most \(c-s\) incoming counts at each eligible site. Apply (29) with width \((k+2)/3\) and \((k+2)/6\le361\). The second inequality of (39) bounds this cost apart from endpoints. For each site at \(k\), the count until its first arrival at \(l\), if any, is unique. Thus there are fewer than 2160 endpoint charges per site for that comparison. There is just one chosen comparison per destination, with \(k\le N-68\). All such terms together cost at most \(2160^2 2^{1-68}<2^{-41}\). Summation proves the lemma. \(\square\)

\subsection{8.2. Several possible later arrivals}\label{several-possible-later-arrivals}

Fix a decreasing list of levels ending at \(J-1\). At each nonterminal level \(k\) prescribe a nonnegative integer cap \(R_k\), nondecreasing along the list. From an active arrival with \(r_k^*\le R_k\) permit a jump to \textbf{any} later listed level \(l\) if it is reached in at most \(k\) more steps and \(r_l^*\le R_l\). Omit the count condition at \(J-1\). For example, proceed to the first available choice in list order. Success at the terminal level gives \(f_J=0\). Hence a failing path entering the list must at some visited \(k\) have no available choice.

At such a \(k\) put \(u=R_k-r_k^*\). For each later \(l\), put \(g=k-l\), and, for nonterminal \(l\), \(c=R_l-R_k\). The target \(2^{l+1}\) is missed through time \[
 t_l(u)=
 \begin{cases}
 k,&l=J-1\ \text{or }u+c\ge H(k,g),\\
 \min(k,g-1+\lfloor1.5849(u+c+1)\rfloor),&\text{otherwise}.
 \end{cases}                                                       \tag{41}
\] In the first line any timely passage would be admissible by (38). In the second it would have to use at least \(u+c+1\) odd inputs to be rejected, hence end strictly after the indicated time. For fixed \(u\) take the least of the available bounds \(D_{k,g}(t_l(u))\). This minimum is valid because the same set of paths with that incoming count misses every offered deadline. A test may be omitted, shortened or evaluated at a larger gap in (30). We omit horizons below 128. The trivial bound 10000 per count is also available by (29) at \(k\le1872\).

Here is a finite recursion for the sum of these costs. Write \(h\) for the next level on the list, \(g_0=k-h\), and \(p=D_{k,g_0}(k)\). Put \(a=R_h-R_k\) when \(h\) is nonterminal. At each later nonterminal level write \(a_l=R_l-R_h\). Then \(u+c=u+a+a_l\), so the minimum depends only on \(d=u+a\) and the continuation list. Call any such upper price \(b_k(d)\), always allowing the next full test for \(d\ge H(k,g_0)\). Define \[
          e_k(d)=(b_k(d)-p)_+,\qquad e_k(d)=0
                            \quad\text{for } d\ge H(k,g_0).
\] If \(h\) is terminal take \(a=0,\ e_k=0\). The sum over counts is at most \(p(R_k+1)+\sum_{d\ge a}e_k(d)\). If the continuation has bound \(A R_h+B'\), the resulting affine bound is \[
              (p+A)R_k+B'+p+A a+\sum_{d\ge a}e_k(d).              \tag{42}
\] Start with the zero line at \(J-1\), and choose \(a\) as the first index with \(e_k(a)\le A\). Any such choice up to \(H(k,g_0)\) is valid. At a fixed entry cap into the list, propagate the caps using these chosen increments. Outside the exception in Lemma 8, reduce the affine bound by \[
                 \sum_{k\ {\rm nonterminal}}p_k\min(R_k+1,L_k),  \tag{43}
\] where \(p_k\) is the base cost \(p\) at that level. Indeed at most \((R_k+1-L_k)_+\) base charges can occur there. In (43) use exactly the rounded \(p_k\) included in the slope in (42), multiplied by the integer number of charges removed. We leave the entire excess sum in place. Visited and skipped levels are both included in the nonnegative upper sum. The exceptional set of Lemma 8 is added only once.

\subsection{8.3. The finite calculation at 287, 300 and 350}\label{the-finite-calculation-at-287-300-and-350}

For clarity the following lists specify all the choices used in (28). The grid of gaps for \(k\le670\) is \[
       \mathcal G=(1,2,3,4,5,6,8,10,12,15,19,24,30,37,46,56).
\] Above 670 append \(68,80,94,110,129,150,175,204,237,270,320,360\). For the next listed \(h\) try each grid gap no greater than \(5+\lfloor(k-J)/4\rfloor\) with \(h\ge J-1\). For an additional offer compute \(t_l(u)\) in (41), including \(H(k,g)\), at the actual gap. Only when evaluating the cost \(D_{k,g}(t_l(u))\) of §7.5 do we round the gap in (30) upwards to the grid. Omit the offer if no such grid point exists. At each level retain a minimizing line in (42) for each argument \(0,400,1200,2500,5000,10000,20000,50000\), with its chosen list. This is only a way to choose witnesses. The estimate uses the actual cost of each retained list.

For a source \(N\) begin with a jump \(g\ge68\) from the extended grid, to \(k=N-g\ge J\). Pay the first-jump cost of §7.2 and start the list with \(R_k=H(N,g)\). In the \(i\)-th term of (28) the first jump is guaranteed if \[
                      C-i\le\lfloor200(k-11)/317\rfloor-1.        \tag{44}
\] Indeed (26) gives \(s_n\le C-i\). Through time \(n\) there are at most \(s_n+1\) odd inputs before the endpoint. Without arrival the sites stay at least \(2^{k+1}\), so \(\log_2 T^n z<10+\lambda(s_n+1)+2^{-60}<k+1\) by (44), a contradiction. In that case omit the first-jump cost.

For each list add \(2^{46-g}\) for the endpoints in (29). Indeed at each tested level there are fewer than \(2^{22}\) possible counts, by (38), \(N\le1872\), and summing over distinct levels. For each count select one bound, which uses at most the base sites and 20 preceding levels. The sum of \(2^{1-N}\) over \(2^{k'+l}\) sites, \(k'\le N-g,\ 0\le l\le20\), times \(2^{22}\), is below \(2^{46-g}\). All the earlier sites are strictly below the source octave. Choose the best first jump and list in each \((N,i)\) term, use (43) and add the error of Lemma 8. This defines \(S_{N,i}\). Use 1 when no jump is available.

The following are upper roundings to millionths after division by \(\kappa\). The finite column includes \(\mathcal T\). The total also includes (23) and the real error.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(J\) & \((B,C,D)\) & Finite & Total \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
287 & \((340,530,125)\) & 402786 & 492162 \\
300 & \((340,530,125)\) & 271893 & 361269 \\
350 & \((455,750,142)\) & 71157 & 110742 \\
\end{longtable}
}

All probability and cost recursions here use units \(2^{-92}\) with upper rounding, subject to the lower calculation in §7.5 and exact removal of included charges in (43). Use \(\kappa>1/7+1/(3\cdot7^3)+1/(5\cdot7^5)\) by the positive series of \(\operatorname{arctanh}(1/7)\). The first three bounds of Theorem 1(b) follow with one unit of the displayed precision to spare.

\section{9. The two higher thresholds}\label{the-two-higher-thresholds}

We use the same terminal calculation at \(512\) and \(562\). The additional estimate needed is for the range of odd counts on arrival from a much larger source. We give explicit parameters so these two rows can be checked independently of the choice of a lower count in (40).

\subsection{9.1. Restricting the sources}\label{restricting-the-sources}

Use the constant schedule in (22) and choose \[
 K=32768,\quad d=D=\lfloor K/10\rfloor=3276,\quad
 B=K+d,\quad M=K/2,\quad C=B+M-1,\quad q=\lfloor\lambda d\rfloor .
\] Let \(w=\lceil\sqrt{100C}\rceil=2290\), \(n_-=2K-w,\ n_+=2C+w\) and \(A=n_+-n_-+1\). Write \(S_N=\sum_{z\in I_N,\ z\ {\rm odd}}
f_J(z)/z\). Then \[
 \bar f_J\le E+\alpha\max_{n_-+9\le N\le n_++9}S_N,\qquad
 E<0.000216,\quad \alpha<5.607.                                  \tag{45}
\] Here \(E\) is the total additive error in (45). The subscripted \(E_i\) in \(R_B\) are the Fourier bounds of (5). In fact \(L>0\) requires \(s_{n-q}\ge K,\ s_n<C\). On the retained range \(n_-\le n\le n_+\), except when the last \(q\) bits have fewer than \(q/2-\sqrt{18q}\) ones, the multiplicity in (26) is at most \(d-q/2+\lceil\sqrt{18q}\rceil\). Use \(d\) on the exception, of probability at most \(\exp(-36)\). For \(n<n_-\) bound \(\Pr(s_n\ge K)\) by \(\exp(-w^2/(4K))\). For \(n>n_+\) use the waiting time argument of (28) starting at \(n_+\). Thus it suffices to use \[
 \begin{split}
 \alpha&=\frac{A(d-q/2+\lceil\sqrt{18q}\rceil)}{\kappa M d},\\
 E&=\frac1\kappa\left[R_B+2^{-200}+\frac{0.349}{M}
   \left((2K+1)\exp(-w^2/(4K))+2C\exp(-w^2/(2n_+))
                                   +A\exp(-36)\right)\right].
 \end{split}
\] Here \(R_B\) denotes the upper sum in (22). These estimates only use the nested counts and are independent of the failure test.

\subsection{9.2. Two estimates for the time of arrival}\label{two-estimates-for-the-time-of-arrival}

Fix \(63255\le N\le107153\). Construct two lists down from \(N\) to \(U_0=1200\). At a current level \(l>U_0\) take \(v=7\) initially, \(v=18\) subsequently and set \[
 p(l,v)=\lceil1.585(\lfloor\sqrt{lv}\rfloor+1)\rceil+2,\qquad
 g_\pm=\lfloor0.2075l\rfloor\pm p(l,v).
\] In each list descend by its indicated \(g_\pm\), truncated to \(l-U_0\). Both decrements are positive since \((0.2075l-6)^2>1.585^2\cdot18 l\) on this range. On the minus list exclude a positive excursion of the odd count minus half the time above \(\sqrt{lv}\) within \(l\) steps at \(Y_l\). On the plus list exclude the corresponding negative excursion. Either test discards at most \(\exp(-2v)\) of all sites in \(I_l\). Indeed the \(l\) bits on this interval are uniform. For their partial counts \(r_s\) the process \(\exp(\theta(r_s-s/2)-s\theta^2/8)\) is a nonnegative supermartingale since \(\cosh(\theta/2)\le\exp(\theta^2/8)\). Stop at the first violation or at \(l\), using \(\theta=4\sqrt{v/l}\) or its negative, respectively. At a violation the process is at least \(\exp(2v)\). We still need the arrival weights of the excluded sites.

At a passing test of the minus list, all levels of distance \(i\le g_-\) down to \(U_0\) are reached in time \(t\le l\) with \(\eta t-i\le p(l,v)\). Indeed until the drop the log height in bits at step \(s\le l\) is at most \[
                 l+1-\eta s+\lambda\sqrt{lv}
                       +l/(3\cdot2^{U_0}\log 2).
\] At \(s=l\) this forces the drop, and at \(t-1\) it gives the inequality for \(t\). The bound on the small correction here can use \(l\le107153\). At a passing plus test, an arrival at distance \(i\le g_+\) in time \(t\le l\) has \(i-\eta t\le p(l,v)\) by the lower multiplicative bound. For \(t>l\) this follows directly from \(i\le g_+\).

Consider tests in order of decreasing level down to the first exclusion, or to \(U_0\) if none. All arrivals in this range are active by the previous minus tests, even when the first exclusion lies inside a minus jump. The two time bounds apply also to partial jumps ending at that first exclusion. Summing along the two lists, \(\eta\tau_l-(N-l)\) lies in an interval of length at most the sum of \(p\) on both lists.

For uniform upper sums, start at \(107153\) in each list, and stop on reaching or crossing \(1200\) without truncating the last decrement. Use the minus decrement as written. For the plus list use the smaller decrement \[
                 \lfloor0.2075l\rfloor+
                 \lfloor1.585\sqrt{\lfloor lv\rfloor}\rfloor .
\] The next minus level before truncation is nondecreasing in \(l\). The actual next plus level is at most \(0.7925l-1.585\sqrt{lv}\), an increasing function above \(1200\), and the replacement rounds this upper bound upwards. Thus all terms are dominated, including the \(p\)'s. The sums are

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
List & Sum of \(p\) & Sum of tested levels except the first \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
minus & 27560 & 536419 \\
plus & 14084 & 337840 \\
\end{longtable}
}

Write \(S=27560+14084\) for the sum of the middle column and \(R=536419+337840\) for the sum of the last column. Since \[
 \lambda r_l^*=\tau_l+\log_2(Y_l/z)-2^{-l}H_l^*/\log2 ,
\] the number of possible counts at any such level is at most \[
              W=\left\lceil S/(0.2075\cdot1.584)\right\rceil+5
                =126706 .                                       \tag{46}
\] Indeed the log ratio varies by at most two and the last term by less than one, by (29). The possible counts lie in a fixed integer interval of at most \(W\) entries for each \(l,N\), regardless of the sites. At the initial octave use \(2^{-N}\) per site. Subsequently (29) and the rotation estimate in §7.1 give \(0.08l2^{-l}\) per count and site including endpoints, since \(0.155l/2+2<0.08l\) above \(1200\). The odd reciprocal mass of the first exclusions is therefore at most \[
                    2\exp(-14)+0.08WR\exp(-36)<0.00000373 .        \tag{47}
\]

\subsection{9.3. Reusing the terminal lists}\label{reusing-the-terminal-lists}

The source now has \(N\ge63255\). For the terminal list we use only the active arrival bounds of §7 at \(J\le k\le1200\) and the cap recursion of §8.2. Here \(k+20<N\), so the preceding levels used in §7.3 are available. The bound \(10000\) per count in §8.2 uses \(k\le1872\). We use neither the first jump estimate at \(k=N\) nor the exclusion of Lemma 8. The initial count interval comes from (46).

Subtract the lower endpoint of the count interval at \(1200\) from every subsequent count and cap. These adjusted counts start between 0 and \(W\) and remain nonnegative. Every increment, every test in (41) and the fixed-count use of (29) are unchanged. Apply (42) starting at \(1200\) with argument \(W\), without (43). At \(1200\) take the lines selected at the eight arguments of §8.3. Evaluate each at \(W=126706\) and take the least value. Each retained line bounds the cost for every incoming cap, regardless of the argument used to select it. The following are the integer slope and intercept in units \(2^{-92}\) of admissible lines. The final column bounds their values at \(W\).

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(J\) & Slope & Intercept & Upper bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
512 & 13770678478669322259 & 275715806173760466518655 & 0.000408046 \\
562 & 3128566083103879365 & 65010622389164816857064 & 0.000093183 \\
\end{longtable}
}

The number of adjusted counts per tested level is below \(2^{22}\) by (38) and (46). The endpoint sum is less than \(2^{-100}\) using \(k+i\le1220\) and \(N\ge63255\). Add (47) and this last error to the final column for \(S_N\) in (45). For either entry \(d\) of that column the resulting upper bound is \[
          0.000216+5.607\,(0.00000373+d+2^{-100}).
\] The two numbers are strictly below \(0.002525\) and \(0.000760\), respectively. This completes Theorem 1(b). \(\square\)

\section{10. Large thresholds}\label{large-thresholds}

We give the proof of Theorem 3 separately to indicate which part of the rate comes from the binary test. Fix \(0<\epsilon<\gamma\). For large \(J\) take \(K=\lceil2^{\epsilon J/2}\rceil\), \(d=D=\lfloor K/10\rfloor,\ B=K+d,\ M=\lfloor K/2\rfloor\) and \(C=B+M-1\). Use this constant width starting at \(B\). In (17)--(18) keep the actual variations before inserting the numerical bounds of (19). Their total cost is at most \[
  \frac{0.698}{d}\sum_{b\ge B}v(W_b-W_{b-d})
      \le 0.698\sum_{i>K}v(W_i-W_{i-1})\ll_A K^{-A}
\] for every \(A>0\) by Lemma 7. Each individual increment occurs at most \(d\) times before division. The real error in (24) is \(O(2^{-B})\) with these parameters. The multiplicity \(L\) is at most \(d\). It vanishes for \(n<K\), and for \(n>4K\) its contribution is exponentially small in \(K\), by \(s_n<C\) and the binomial tail. Thus \[
           \bar f_J\ll \max_{K+9\le N\le4K+9} S_N+O_A(K^{-A}).
\]

From \(N\) first descend in groups to \(U_0=J^4\). At a level \(l>U_0\) choose \(g=\min(l-U_0,\lfloor\eta l-2l^{2/3}\rfloor)\). Suppose the \(l\)-bit count is at most \(l/2+l^{2/3}\). If the passage failed, the height in bits at time \(l\) would be less than \(l+1-\eta l+\lambda l^{2/3}+l/(3\cdot2^{U_0}\log2)
<l-g+1\), a contradiction. The exceptional fraction of sites is at most \(\exp(-2l^{1/3})\). Until the last truncation the levels decrease by a fixed fraction, so the total number of steps on successful groups is \(O(K)\). At the first failed group there are at most \(O(K)\) incoming counts. Multiplying the exceptional fraction by \(O(K(l+2))\) covers (29), including endpoints. The sum of these errors is \(O_A(K^{-A})\) for each \(A\), since \(l>J^4\). These arguments use only deterministic levels and the full binary code at a tested site.

Thereafter test every level \(k=U_0,U_0-1,\ldots,J\) in order. There are \(O(K+J^8)=O_\epsilon(K)\) possible incoming counts. A failure through \(k\) steps forces at least \((k-2)/\lambda\) odd inputs by the multiplicative formula, since \(k/(3\cdot2^k)<\log2\). The fraction of sites is \(O(2^{-\gamma k})\) by the binomial entropy bound, or by exponential Markov with the tilt for \(1/\lambda\), absorbing the constant displacement. Charge (29) at the first failure. This gives \[
                 \bar f_J\ll_\epsilon K(J+2)2^{-\gamma J}
                                      +O_A(K^{-A}).
\] Choose \(A>2\gamma/\epsilon\), absorb the polynomial in the remaining exponential allowance and sum over \(J\). All cutoffs in this calculation can be chosen by the indicated inequalities. This proves (3). \(\square\)

\section{Appendix A. Verification of the Fourier bounds}\label{appendix-a.-verification-of-the-fourier-bounds}

We prove Lemma 4. All stated numerical bounds are upper bounds. The two largest finite searches exploit the recurrence in the first bit, while the estimates at unbounded depth use a common binary phase. The two estimates for \(\chi_n\) and the estimate which retains the total time use different finite computations.

\subsection{A.1. Individual coefficients through depth 78}\label{a.1.-individual-coefficients-through-depth-78}

Conditioning on the first bit gives \[
          \chi_n(2u)=\tfrac12\big(\chi_n(u)+e_{3^n}(u)\chi_{n-1}(u)\big),
          \qquad \chi_0=1 .                                      \tag{48}
\] Here is the table \(10^9 E_i\) in increasing order, with the initial index at the left of each group of six.

\begingroup\footnotesize\begin{verbatim}
 1  577350271 377923633 252236839 176998878 129273573  96106393
 7   75870040  60890741  48026155  38278319  31944191  26458171
13   22052428  19127992  16284486  14409495  12510688  11187268
19    9815711   8884594   7872134   7161171   6426483   5830817
25    5287608   4779555   4373018   3936401   3630047   3288112
31    3021647   2758465   2520598   2317616   2106203   1949571
37    1774566   1641543   1504613   1383200   1276165   1166207
43    1082649    989323    918586    844909    779412    721365
49     661313    615679    564675    525271    484776    447960
55     415888    381871    356533    328160    305433    282816
61     261479    243501    223702    209451    193448    180001
67     167209    154559    144363    133000    124504    115374
73     107267     99955     92327     86489     79955     74751
\end{verbatim}
\endgroup

Since \(v_3(4^{3^a}-1)=a+1\) by cubing, powers of 2 cover the units modulo \(3^n\). Half a period suffices up to sign, which conjugates the coefficients. Compute the full periods through \(n=12\) by (48) in order of increasing exponent, using the previous row periodically. Initialize each current row to zero at exponent \(-72\) and use entries from exponent zero on. The omitted initial value costs at most \(2^{-72}\) per row apart from rounding.

Partition the half-period at 12 into 729 groups of 243 consecutive exponents. For each group starting at exponent \(i\), take starting residue \(u=2^{i-B}\bmod3^{12}\), where \(B\) is a left padding. Columns \(0\le t<B+243\) correspond to \(2^t u\). Each residue at level \(n\) has three children \(u+j3^n,\ j=0,1,2\). At any column these are exactly the three lifts, since \(2^t\) is invertible. The final 243 columns at each level therefore exhaust the required units up to sign if all children are visited. Each lifted row starts at zero in column 0 and uses (48) with the row of its parent.

Set \(t_*(0)=0\) and let \(t_*(h)\) for \(1\le h\le66\) be the least integer with \(2^{-t_*(h)}\sum_{i<h}\binom{t_*(h)}i<2^{-34}\). We use \(B=\max_{0\le h\le66}(t_*(h)+t_*(66-h))=280\). The error from the left boundaries above level 12 at column \(t\) in level \(n\) is at most \(\Pr({\rm Bin}(t,1/2)<n-12)\). Indeed following (48) backwards a column is consumed at every step, and a one moves down a level. Only paths failing to reach level 12 can use a missing boundary value.

At level \(n\) take the largest computed modulus over \(B-t_*(78-n)\le t<B+243\). Here \(t\ge t_*(n-12)\). Discard all children if the largest modulus is at most \(70500\cdot10^{-9}\). For a descendant \(h\le78-n\) levels higher, expose \(h\) complete gaps by (48). Except for probability at most \(2^{-34}\) they consume at most \(t_*(78-n)\) columns, so every final column of that descendant reduces to one of the tested columns. The exceptional values have modulus at most one. This justifies discarding the entire family. The search visits 24264240 lifted rows through level 78. Bounds on the retained final columns, with an additional \(10^{-9}\) for all errors, give the displayed table. The bound \(70501\cdot10^{-9}\) on discarded columns is smaller than every entry.

\textbf{Arithmetic for (48).} Use real and imaginary parts in units \(2^{-55}\), with signed 128-bit products. For \(e(r/q)\), \(0\le r<q=3^n\), shift both integers by the same number of binary places to give \(s,m\) with \(2^{61}\le m<2^{62}\), rounding down when shifting right. The error in \(s/m\) is at most \(2^{-61}\). Approximate the angle in turns by \[
       2^{-44}\left\lfloor s\lfloor2^{124}/m\rfloor/2^{80}\right\rfloor
            \bmod1 .
\] The error on the circle is at most \(2^{-44}+2^{-60}\). These products fit in unsigned 128 bits since \(s\le m\) and \(3^{78}<2^{124}\). Split the 44 bits into four groups of 11, using tables of 2048 powers of \(e(2^{-11j})\) for \(j=1,2,3,4\). Machin's formula \(\pi=16\arctan(1/5)-4\arctan(1/239)\) with 32 terms of each alternating series, then six terms each for cosine and sine with the first omitted term as error, put each generator coordinate within one grid unit of its stored value. A rounded complex product costs less than two units. With norms at most \(1.001\) this gives at most five units per step in a table by induction. The four factors and three final products together cost less than 50000 units. The phase error is therefore at most \[
           50000\cdot2^{-55}+(44/7)(2^{-44}+2^{-60})<2\cdot10^{-12}.
\] With zero starts the corresponding exact calculation is bounded by one. One update of (48) adds at most \(1.5\cdot10^{-12}\) to the average propagated error, which also verifies the claimed norm bound inductively. Geometric summation along a row gives at most \(3\cdot10^{-12}\) per level. The allowance \(78\cdot3\cdot10^{-12}+12\cdot2^{-72}+2\cdot2^{-34}<10^{-9}\) covers rounding, initialization and discards.

\subsection{A.2. One unit at multiple conductors}\label{a.2.-one-unit-at-multiple-conductors}

For \(r\ge1\), removing \(r\) full gaps and using convexity gives \[
 |\chi_{n+r}(\xi)|^2\le
       \sum_{t\ge r}2^{-t}\binom{t-1}{r-1}
                             |\chi_n(2^{-t}\xi)|^2 .              \tag{49}
\] If \(\min I>78\), use \(r=\min I-78\) in every summand of (5). The denominators are constant there and the same \(t\) occurs in the inner sum. Thus it suffices to bound the sum on the whole interval \(12,\ldots,333\).

At \(12\le n\le78\) choose the least \(s=s(n)\) satisfying \(2^{-s}\sum_{l<333-n}\binom sl<2^{-56}\). At each \(t\ge1\) the sum of the clock probabilities in (49) over all \(r\ge1\) is \(1/2\). Thus the sum through 333 at every lift of a given unit modulo \(3^n\) is at most \[
 \sum_{i=12}^n\frac{|\chi_i(\xi)|^2}{E_i^2}
 +\frac{1}{2E_{78}^2}\sum_{t=1}^{s}|\chi_n(2^{-t}\xi)|^2
 +\frac{333\cdot2^{-56}}{E_{78}^2}.                               \tag{50}
\] The last term is less than \(10^{-6}\).

Use the same 729 groups, now with padding \(\max_n(t_*(n-12)+s(n))=964\). Accumulate the first sum in (50) in each final column, passing those values to each child. All columns of the sliding second sum have the necessary left padding. For a stored coefficient \((x,y)\) in grid units use \[
 p=(\lfloor|x|/2^{25}\rfloor+3)^2+
      (\lfloor|y|/2^{25}\rfloor+3)^2,\qquad
 f_i=\lceil2^{24}/E_i^2\rceil .
\] The three units on the \(2^{-30}\) grid cover truncation and \(10^{-9}\) error. Thus \(1+\lfloor p f_i/2^{64}\rfloor\) bounds the normalized square in units of \(2^{-20}\). Use \(i=78\) for the second sum. Since \(f_i<2^{54}\), the component bound \(2^{30}+5\) and fewer than \(1280+2\cdot78\) terms allow unsigned 64-bit sums, with 128 bits for \(p f_i\). Double the first sum and add the second without the factor \(1/2\). Stop a group when its largest result is at most \(\lfloor4.2\cdot2^{21}\rfloor\). Require this also at level 78 on every remaining group. The calculation visits 62219838 groups including the original 729. The largest stopping value is \(8808038/2^{21}\) after rescaling. Adding the tail in (50) gives the last inequality of (5).

\subsection{A.3. A binary window and its cyclic sums}\label{a.3.-a-binary-window-and-its-cyclic-sums}

Write \[
    \mathcal C_{n,a}(\xi)=\sum_v
     |\mathbb E[\mathbf1_{t_n=v}e_{3^{n+a}}(\xi C_n)]| .
\] Exposing \(l\) bits with \(j<n\) ones changes the problem to \(n-j\) remaining ones, the same \(a\), frequency \(2^{-l}\xi\) and a translation of the remaining clock by \(l\). Within a group of words with the same \(l,j\), the continuation is common, so the prefix phases can be added before taking absolute values. This is valid also for \(|\chi_n|\) with the clock summed before taking the absolute value. The exposure may end in an unfinished gap.

For a word \(w\) of length \(h\) and ones at \(d_i\), put \(b(w)=\sum_i3^{i-1}2^{h-d_i}\) and for integers \(l\ge0\) put \[
 F_l^{(h)}=2^{-h}\sum_{\nu=0}^h
           \left|\sum_{|w|_1=\nu}e(3^l b(w)/2^h)\right|.
\] For \(h\ge3\), the period divides \(2^{h-2}\) and every odd residue is a power of 3 up to sign. Indeed \(v_2(3^{2^k}-1)=k+2\) for \(k\ge1\) by squaring and the powers miss \(-1\bmod8\). For \(h\ge3\) we extend \(F_l^{(h)}\) to all integer indices by this periodicity. For every consecutive interval \(I\) of indices we use \(\sum_{l\in I}F_l^{(h)}\le B_h |I|+A_h\) with this table.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(h\) & \(10^4B_h\) & \(10^4A_h\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
8 & 1710 & 2270 \\
9 & 1224 & 3540 \\
10 & 871 & 4542 \\
12 & 440 & 6051 \\
16 & 110 & 7383 \\
18 & 49 & 7600 \\
22 & 12 & 7400 \\
\end{longtable}
}

To verify the table, start at length zero with coefficient 1 at count zero. At length \(h\) and phase \(a=3^l\bmod 2^h\) the complex coefficient at count \(\nu\) is half the sum of the previous coefficient at \(\nu\) and that at \(\nu-1\) times \(e(a3^{\nu-1}/2^h)\), using zero for missing entries. This appends the last bit. Use the reduced phase on the shorter row. The sum of the upper bounds for \(F_l^{(h)}-B_h\) over one period is negative. On two periods the running recursion \(v\gets\max(0,v+F_l^{(h)}-B_h)\) from zero has maximum at most \(A_h\) even with rounding. Removing whole periods can only increase the excess. Integrating over the components of the superlevel sets of any nonnegative array \(u_j\) of finite support proves \[
       \sum_j u_jF_{l+j}^{(h)}
       \le B_h\sum_j u_j+A_h\sum_j(u_j-u_{j-1})_+.                \tag{51}
\] In particular one may first increase the \(u_j\) to upper bounds on the left and then take the variation of that new array.

The other finite initial value needed is \(\sup_{3\nmid\xi}\mathcal C_{10,0}(\xi)<0.066\). Use (48) with the time on both right-hand terms one less than on the left, starting at \((n,v)=(0,0)\) with 1 and all other boundary entries zero. Sum the absolute values through \(v=68\) for every unit modulo \(3^{10}\) and add \(2^{-68}\sum_{j<10}\binom{68}j\). The result rounds up to \(0.065846\).

\textbf{Arithmetic for these two recursions.} Use mesh \(1/Q\), \(Q=2^{64}\) for windows through 18, \(Q=2^{68}\) for the 22-bit window and the time calculation. Form root tables of orders \(m=2^{18}\) at the first precision and \(m=2^{22},3^{10}\) at the second. Obtain roots of each required divisor order \(r\) by using every \((m/r)\)-th entry. At the two precisions use 22 or 24 terms in each Machin series and 17 or 18 in each trigonometric series at \(2\pi/m\). The first omitted errors for \(\pi\) and each Taylor series are below \(0.01/Q\), using \(2\pi/m<9/4\). Rounding down coordinates then gives a seed error below \(3/Q\). Iterating rounded multiplication costs at most \(8m/Q\) in modulus by induction, since \(8m/Q<1\). The exact sums of absolute values on a window row are at most one. In the recurrence the accumulated error in each entry increases by at most \((8m+3)/Q\) per step. Indeed the propagated errors are averaged with exact unit phases, and the phase error multiplies half a computed input of modulus at most two by induction. For moduli take the integer square root plus one. We have \(h(h+1)(8m+3)+h+1<Q/10^9\) at both largest windows and \(68^2(8\cdot3^{10}+3)+68<2^{68}/10^9\). Add \(\lceil Q/10^9\rceil\) units to each \(F_l^{(h)}\) before the cyclic sums, and once per frequency to the sum of moduli through time 68.

\subsection{A.4. The common phase and the finite induction}\label{a.4.-the-common-phase-and-the-finite-induction}

Put \(q=3^{n+a}\) and let \(r\) represent \(\xi/4\bmod q\) in \((-q/2,q/2)\). If \(|r|>q/5\), expose two bits. At count one, orders 01 and 10 give factor \(|\cos(\pi r/q)|<0.81\). Thus the total before continuing is at most \(0.905\). Otherwise \(r=2^s w\) with \(w\) odd, \(|w|/q\le1/(5\cdot2^s)\). Put \(m=s+2<\lambda(n+a)\). We use two rules.

\begin{itemize}
\tightlist
\item
  Expose \(m-1\) bits with \(j\) ones and then two more. At the new modulus the representative in the division-by-four convention is \(w/2\) modulo \(3^{n+a-j}\), since \(2^{-m+1}r=w/2\). Its quotient by this modulus differs from \(3^jw/(2q)\) by an odd half-integer. Thus the factor for the two orders of count one is at most \(b_j=\min(1,11\cdot3^j/(35\cdot2^s))\).
\item
  Expose \(m\) bits with \(j\) ones and then \(h\) more. As \(2^{-m}\xi\equiv w\bmod q\), the phase of a window word is \[
      e\left(\frac{b(w')}{2^h}
                \left(c3^j+\frac{3^jw}{q}\right)\right),
           \qquad c\equiv-w/q\bmod 2^h .
  \] Indeed \(cq+w\) is divisible by \(2^h\). The same odd \(c\) works for every \(j\), so dropping the real term leaves \(F_{l+j}^{(h)}\) at one translate \(l\). The error averaged over the window is at most \(11h3^j/(35\cdot2^s)\), since \(\mathbb E[b(w')/2^h]=h/4\). Each position \(i\) contributes \(2^{-i}2^{i-1}/2=1/4\) in expectation. The estimate uses \(\pi<22/7\).
\end{itemize}

First set \(a=0\). Both the summed and clocked bounds are nonincreasing in \(n\) after taking suprema over \(3\nmid\xi\), by stripping one full gap. The bases at 78 and 10 therefore suffice up to 350 and 265, respectively. The two induction targets thereafter are \(U(n)=U_0(C/(n+S))^p\) with data

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lrrrrr@{}}
\toprule\noalign{}
Quantity & Base depth \(n_*\) & \(U_0\) & \(p\) & \(S\) & \(C\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\sup\lvert\chi_n\rvert\) & 78 & 0.000074751 & \(5/2\) & 0 & 350 \\
\(\sup\mathcal C_{n,0}\) & 10 & 0.066 & 3 & 130 & 395 \\
\end{longtable}
}

Use the constant \(U_0\) below the change point \(C-S\) down to \(n_*\). At size \(n\) allow a common factor equal to the larger of one and the actual supremum divided by \(U(n)\). Allow this factor on all branches including those consuming no ones. If the factor exceeded one, a strict upper ratio below one at a maximizing unit would be a contradiction.

On \(z\le n\le H\) in the induction range, the ratio for consuming at most \(k\) ones, with at least \(n_*\) remaining, is bounded by \[
 R(k)=\min\left\{\left(1+\frac{k}{\max(C,z+S-k)}\right)^p,
                         ((H+S)/C)^p\right\}.                    \tag{52}
\] Omit the second term for \(H=\infty\). This follows by separating the two sides of \(n=C-S+k\). During a plain bit exposure stop at the \(n-n_*\)-th one. With a hypothetical full binomial count \(j\ge n-n_*\), \(R(j)\) bounds \(U_0/U(n)\), so one may charge the stopped event by those binomial weights. Only its probability is used. No further bits are prescribed on a terminal transform. A subsequent two-bit or window saving is used only where enough ones remain. The large-phase case costs at most \(0.905(1+2/C)^p<1\) in either induction.

For the summed estimate and \(2\le m<3200\), start at \(z_0=\max(351,\lceil0.6309m\rceil)\). This is valid since \(0.6309\lambda<1\). For \(490\le m\le900\) split the integers from \(z_0\) on into intervals starting at offsets \(0,5,15,33,65,129\), otherwise use the entire range. On each resulting interval use either of the following bounds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(m\le460\), average over \(j\sim{\rm Bin}(m-1,1/2)\) the quantity \((R(j)+2b_jR(j+1)+R(j+2))/4\) if \(j+2\le z-78\), and \(R(j)\) otherwise.
\item
  For a window \(h\) in the first six rows of the cyclic table let \(p_j=\Pr({\rm Bin}(m,1/2)=j)\). Select rows with \(j+h\le z-78\) and \(h b_j R(j+h)<R(j)\), using the latter comparison on rounded costs. Set \(u_j=p_jR(j+h)\) there and zero elsewhere. The bound is \[
    B_h\sum u_j+A_h\sum(u_j-u_{j-1})_+
      +\sum_{\rm selected}h b_j u_j+
                         \sum_{\rm others}p_j R(j).              \tag{53}
  \] A selected row necessarily has \(b_j<1\). This follows from comparing with the cost at \(j\), as \(R(j+h)\ge R(j)\).
\end{enumerate}

Round the binomial probabilities, \(b_j\) and (52) upwards in units \(2^{-60}\) before taking the positive variation in (53). For every one of the 5253 intervals at least one rule gives an upper bound below \(0.989394\). At \(m=567\), for instance, the choice \(h=12\), \(z=358\) gives a bound below \(0.989393\).

For the clocked estimate and \(m\le65\) average \((1+b_j)(1+(j+2)/395)^3/2\) on the shorter exposure. For \(66\le m<1500\) put \(z=\max(266,\lceil0.6309m\rceil)\), \(H=\infty\) and \(h=22\). Use (51) on \(u_j=p_j R(j+h)\) for all \(j\), adding \[
          \sum_{j+h\le z-10}u_j\min(1,7\cdot3^j2^{-s})
                     +16\sum_{j+h>z-10}u_j .
\] The first minimum permits the trivial row bound when the phase error exceeds one. On a row in the second sum with \(j+h\le n-10\) the continuation ratio is at most \(R(j+h)\) without a window saving. If \(j+h>n-10\), the second sum allows even the trivial probability, since \(16>1/0.066\) and then \(R(j+h)\ge0.066/U(n)\). For a path already stopped in the prefix the charge applies to the aggregate event as explained after (52). The two upper ratios round up to \(0.830454\) and \(0.835002\) using units \(2^{-80}\) for the window weights and errors.

\subsection{A.5. All larger exposure lengths}\label{a.5.-all-larger-exposure-lengths}

Use the following parameters for the remaining infinite ranges. Take \(h\) from this table and \(p,S,C\) from the corresponding row in §A.4.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}llrrrr@{}}
\toprule\noalign{}
Quantity & Range & \(h\) & \(a_0\) & \(b_0\) & \(l_0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
summed & \(m\ge3200\) & 18 & 0.48 & 14 & 11 \\
clocked & \(m\ge1500\) & 22 & 0.46 & 20 & 12 \\
\end{longtable}
}

Put \(X=0.6309m+S,\ D=X-h-m/2\). Retain \(j\le0.56m\). This leaves at least \(n_*\) ones after the window. The upper tail and the real phase perturbation together cost at most \[
 T_m=(1+(m+h)/C)^3
          \left(c_1\exp(-0.0072m)+c_2 2^{-0.112m}\right)
\] with \((c_1,c_2)=(1,24)\) and \((16,28)\), respectively, by the fair binomial bound and \(0.56\lambda<0.888\). For the remaining part use \(v_j=p_j(X/(X-h-j))^p\) on the retained range and zero elsewhere. This majorizes the weights in (51). With \(a=(j-m/2)/D\le a_0\) one has \((1-a)^{-p}\le1+pa+b_0a^2\). The integral Taylor remainder divided by \(a^2\) is increasing and the inequality holds at \(a_0\). The quadratic is nonnegative on the real line. Hence \(\sum v_j\le(X/D)^p(1+b_0m/(4D^2))\).

The logarithm of the consecutive ratio on the positive range is \[
     \log\frac{m-j}{j+1}+p\log\left(1+\frac1{X-h-j-1}\right).
\] Its derivative is at most \(-4/(m+1)+p/(0.0709m+S-h)^2<0\) when both entries are retained. At \(j=m/2+l_0-1\) the ratio logarithm is at most \(-(4l_0-2)/(m+1)+p/(D-l_0)<0\). Thus the positive variation is the maximum and the maximizing index is at most \(m/2+l_0\). The central binomial estimate gives the total upper ratio \[
   T_m+B_h(X/D)^p(1+b_0m/(4D^2))
          +\frac{A_h}{\sqrt{1.5m}}(X/(D-l_0))^p .                \tag{54}
\] In the first case all terms of (54) decrease. At \(m=3200\) use \(\lfloor\sqrt{4800}\rfloor=69\) in the denominator, \(2.718^{-23}\) and \(2^{-358}\) for the exponential bounds, and round the resulting upper estimate up to \(0.970398\). In the second case, bound \(T_m\) by its value at 1500, rounded up by taking 2.718 as the exponential base and rounding the positive exponents down. Both fractions involving \(X\) increase. Starting at \(t=1500\) use successive upper endpoints \(v=\lfloor1.01t\rfloor\) until reaching \(10^6\), taking \(v\) in these fractions and in the numerator of \(m/D^2\), and \(t\) in the remaining denominators. On these 657 intervals replace \(\sqrt{1.5t}\) in the denominator by \(10^{-6}\lfloor10^6\sqrt{1.5t}\rfloor\). From the last endpoint \(t=1002747\) onwards use \(0.6309/0.1309\) for both fractions involving \(X\), \(1/(0.1309^2 t)\) for the ratio involving \(m/D^2\), and \(\lfloor\sqrt{1.5t}\rfloor\) for the remaining denominator. The largest upper bound rounds up to \(0.957375\). Both upper ratios are below one, completing (5).

\subsection{A.6. Any fixed excess}\label{a.6.-any-fixed-excess}

For (6) we need only an effective estimate at unspecified large depth. We give the details because (5) alone treats excess zero. For fixed count, the integers \(b(w)\bmod2^h\) are distinct by the last differing bit. By Parseval on the binary group and Cauchy--Schwarz in the counts, the mean of \(F_l^{(h)}\) over a period is at most \(\sqrt{2(h+1)2^{-h}}\). Indeed the mean square of each normalized count sum over all frequencies is \(2^{-2h}\binom h\nu\), and restriction to odd frequencies costs at most a factor two. Since \(F_l^{(h)}\le1\), (51) holds with that mean bound for \(B_h\) and \(A_h=2^{h-2}\).

Fix \(a,A\) in (6). Use the same induction with proposed bound \(C_A(n+1)^{-A}\), allowing \(C_A\) to depend on \(a\). For all sufficiently large \(n\) the large-phase two-bit rule has strict ratio below one. Otherwise \(m<\lambda(n+a)\). Choose \(h\) fixed so \(10^A B_h<1/8\). For all sufficiently large \(n\), \(j\le0.55m\) implies \(n-j-h\ge n/10\). Apply the window on those rows, bounding every continuation ratio by \(10^A\) before (51). The array of binomial probabilities cut off on the right has positive variation at most \(1/\sqrt{1.5m}\). The resulting ratio is at most \[
 10^A\left(B_h+\frac{A_h}{\sqrt{1.5m}}+
                    \frac{44h} {35}2^{-(1-0.55\lambda)m}\right)
          +(m+1)^A\exp(-0.005m).
\] The last term uses \((n+1)/(n-j+1)\le m+1\) if \(j<n\). If \(j\ge n\), charge its full probability, since \(n+1\le m+1\) and \(C_A\ge1\). This is a strict bound below one for all \(m\) above an effective constant. For the finitely many smaller \(m\), expose \(m-1\) bits and the following pair as in §A.4. The event of no ones in the first \(m-1\) bits has probability \(2^{1-m}\) and on it \(b_0\le11/35\) in that rule. The remaining continuation ratios tend uniformly to 1 on this finite set. Thus the strict saving persists at large \(n\). Choose \(C_A\) to cover the finite initial range. The common factor argument of §A.4 proves (6) and concludes Lemma 4. \(\square\)

\section{Appendix B. Comparison on a single interval}\label{appendix-b.-comparison-on-a-single-interval}

Sections B.1--B.3 prove (2) and §§B.4--B.7 prove Theorem 2(b). First bound the difference in (15), using \(s=s_0\) in (13). Set \(S=1,2,4,\ldots\) and \(M_0=261000S\). For \(t\ge M_0\) we will prove \[
 \begin{aligned}
 |C_{s_0}(t,M_0)|&<0.001141 S^{-7/4},\\
 |C_{s_0}(t,\ell)|&<0.00001368 &&(S=1,\ 0\le\ell\le\lambda),\\
 |C_{s_0}(t,\ell)|&<0.000206 &&(S=1,\ 0\le\ell\le350).
 \end{aligned}                                                       \tag{55}
\]

\subsection{B.1. Simultaneous endpoint sums}\label{b.1.-simultaneous-endpoint-sums}

Average (14) over the integers \(a\le n<b\), where \(a=108000S,\ b=126000S,\ K=b-a,\ L=4096S\). Use \(|v-2n|\le L\). The endpoint sum has a simple sign here, since \(x\equiv2\bmod3\) if and only if \(y\equiv C_r+3^r2^{2-v}\equiv C_n\bmod3^n\) among eligible words. Thus the signed density at time \(v\) is \(2\Delta_nD_{n,v}\), including contributions of even starts.

Center \(f\) by \(1/2\). With \(u=\log_2 y\), the main term is \[
 \frac1{K\log2}\sum_{y\ {\rm odd}}\frac{f(y)-1/2}{y}
                        \sum_{n=a}^{b-1} G_n(u,y),\quad
 G_n(u,y)=2\Delta_n\sum_{\substack{|v-2n|\le L\\
                           u\in I_{n,v}(t,\ell)}}D_{n,v}(y).
\] In each \(D_{n,v}\) keep only the rows \(|j-m/2|\le0.04(m+1)\) of the first \(m=\lceil\lambda n\rceil+3\) fair bits. For \(\ell=M_0\), on the interior \(t+d_n+L\le u<t+d_n+M_0-L\), include all times on those rows. The original retained clocks all qualified there. Write \(G_n\) also for the resulting functions. We have \[
 |C_{s_0}(t,\ell)|\le
    \frac1{4K}\int\left\langle\left|\sum_nG_n(u,\cdot)\right|
                  \right\rangle du+100(\ell+1)\exp(-32S).          \tag{56}
\] We detail the errors, since (56) compares integer starting values with a periodic mean.

\begin{itemize}
\tightlist
\item
  Centering costs at most \(4\cdot2^{-t}\) by bounded partial sums of \(s_0\). The omitted clocks have fair probability at most \(2\exp(-L^2/(4b+2L))<2\exp(-32S)\). The event is tested on at most \(2b+L\) input bits. The first reciprocal and integral estimate costs at most \(4(\ell+1)\exp(-32S)+8\cdot2^{2b+L-t}\). Every retained path stays above \(2^{t-2b-L}\ge2^{512}\) until the stop.
\item
  The relative error and endpoint count after (14) cost at most \(10(\ell+1)2^{2b+L-t}\), using at most \(2^{2b+L}\) words at each \(n\). The omitted prefix counts have probability at most \(2\exp(-0.0032m)<2\exp(-500S)\). For any nonnegative subdensity \(D\), \(\langle|2\Delta_nD|\rangle\le4\langle D\rangle\). This bounds the integral error for the prefix counts and restoration of clocks in the interior by \(16(\ell+1)(\exp(-32S)+\exp(-500S))\).
\item
  Split at all endpoints in \(u\). There are fewer than \(10^{10}S^2\) pieces since each \(n\) uses at most \(2L+1\) test intervals and one interior. The least \(u\) is at least \(t-(2-\lambda)b-1-L>\lambda b+4000S\). On each piece the selected sums are periodic in \(y\) modulo \(3^b\) and have mean absolute value at most four per \(n\). Applying the first reciprocal and integral estimate on odd classes of period \(2\cdot3^b\) costs less than \(10^{13}S^2 2^{-4000S}\) in first terms, including all the changes above. The integral has factor \(1/4\) from odd sites and centering.
\end{itemize}

\subsection{B.2. Orthogonality on a common ternary period}\label{b.2.-orthogonality-on-a-common-ternary-period}

All retained counts satisfy \(1\le j\le0.54m+0.04<a\). Use \(\|g\|_{[l]}^2=\langle|g|^2/H_l\rangle\). At each \(u\), the \(G_n\) are supported on units and pairwise orthogonal in \(\|\cdot\|_{[a-1]}\), since each lies in the range of \(\Delta_n\) and \(1/H_{a-1}\) is constant on each class modulo \(3^{n-1}\). If the union of the supports in \(u\) has total length at most \(D\) (the support length in this subsection), (7) and Cauchy--Schwarz bound the first term of (56) by \[
            \frac14\sqrt{\frac{1.354D}{K}
                 \frac1K\sum_n\int\|G_n(u,\cdot)\|_{[a-1]}^2du}.
                                                                    \tag{57}
\] One may first separate the interiors and the two ends, using each row's own endpoints, then add the three bounds.

For \(j\) kept at depth \(n\), use \(P_j\) from (8) at \(b=n\). Define \[
 C_n^*=\sum_{j\ {\rm kept}}\|P_j\|_{[j]}c(n-j),\qquad
 U_n^*=\sum_{j\ {\rm kept}}\|P_j\|_{[j]}u(n-j),
\] where \(u(\cdot)\) here is the coefficient bound of Lemma 4. As in §3 use Parseval on each class modulo \(3^j\) before increasing \(H_j\) to \(H_{a-1}\). At a primitive frequency the same prefix transform multiplies all suffix times, shifted by \(m\). For short intervals the \(L^2(du)\) norm of the sum of the suffix multipliers with their interval indicators is at most \(\sqrt\ell\) times the sum of their moduli. Apply this estimate before summing squared prefix transforms and add the \(j\) rows in norm. On the long interior all times occur. On each end, twice the indicator of any selection of times is one plus a sign. Thus one term uses the summed multiplier, the other the sum of the moduli. The resulting inputs for (57) are

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Upper bound on \(\int\lVert G_n\rVert_{[a-1]}^2du\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Upper bound on \(D\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
short & \(4\ell(C_n^*)^2\) & \(0.416K+2L+\ell\) \\
long interior & \(4M_0(U_n^*)^2\) & \(0.416K+M_0\) \\
each long end & \(2L(C_n^*+U_n^*)^2\) & \(0.416K+2L\) \\
\end{longtable}
}

The range of \(d_n\) is at most \(0.416K\). The required root mean squares over \(n\) are bounded by \[
    0.000020\,S^{-11/4}\quad\text{for }C_n^*,\qquad
    0.000000131\,S^{-9/4}\quad\text{for }U_n^*.                    \tag{58}
\] Indeed the integration in Lemma 7 bounds the two sums by \(2.16n^{1/4}/\sqrt{0.3385}\) times \(0.066(395/(0.2075n-2))^3\) and \(E_{78}(350/(0.2075n-2))^{5/2}\), respectively. For the cubic power put \(x=j-m/2,\ v=x/\sqrt{m+1}\). Then \(x_+/(0.2075n-2)\le\min(0.02v_+,0.32)=r\). Bernoulli's inequality gives \((1-r)^{6/5}\ge1-1.2r\ge1-\min(0.134v_+,0.54)\), so the same non-Gaussian factor suffices. Sum the squared bounds in groups of \(500S\) using left endpoints, factoring out the stated powers of \(S\). The two coefficients before rounding up in (58) are at most \(19989413\cdot10^{-12}\) and \(130320\cdot10^{-12}\). Substitution into (57), with (56), gives (55). In the long estimate the lengths in (57) cost \(S^{1/2}\) after division by \(K^{1/2}\), before applying (58).

\subsection{B.3. Recovering one interval from the averaged estimates}\label{b.3.-recovering-one-interval-from-the-averaged-estimates}

By §4.2, \(B(t)\to\eta\bar f\). Starting at any \(t\ge261000\) sum (15) over consecutive intervals of lengths \(261000\cdot2^i\), \(i\ge0\). Each left endpoint is at least its interval length. By (55), \[
           |B(t)/\eta-\bar f|
      \le\frac{0.001141}{0.415(1-2^{-7/4})}+10^{-10}<0.00392 .     \tag{59}
\] In this range \(B\) varies by at most \(0.00000685\) over distances at most \(\lambda\), and \(0.0001031\) over distances at most 350, by (15) and the two short estimates in (55).

Fix \(N\ge262144\). We use \(D\) here for the remainder after subtracting a linear function. Put \(c=B(N)/\eta,\ D(t)=F(t)-ct\) and \(g(t)=D(t+\lambda)-D(t)\). Thus \((1-P)D(t)=B(t)-B(N)\). For \(t_0=N\) or \(N-1\), taking a difference over length \(\lambda\) and summing 84 translates gives \[
                    |g(t_0)-P^{84}g(t_0)|\le84\cdot0.00000685 .
\] To estimate \(P^{84}g(t_0)\) we use \(\delta=84-53\lambda\), with \(|\delta|<0.00302\). Let \(Z\) translate by \(\lambda\) and put \[
 b(z)=2^{-84}z^{-53}(1+z)^{84},\qquad v(z)=(b(z)-1)/(z-1).
\] The trial polynomial \((1-z)\sum_{k=1}^{50}b^k\) gives \(b-b^{51}\) upon multiplication by \(v\). This suggests taking a truncated, rounded difference of coefficients. For \(-120\le j\le120\) set \(w_j=h_j-h_{j-1}\) with \[
 h_j=2^{-70}\sum_{k=1}^{50}
        \left\lfloor2^{70-84k}\binom{84k}{53k+j}\right\rfloor .
\] Use zero binomials out of range and include \(h_{-121}\) in the first difference. Set all other coefficients of \(w\) to zero. Direct multiplication with these rounded coefficients gives \[
                 \|w\|_1<0.134,\qquad \|b-wv\|_1<6\cdot10^{-9}   \tag{60}
\] in the sum of absolute coefficients.

The translation satisfies \(b(Z)D(s)=P^{84}D(s+\delta)\). Taking \(s=t_0-\delta+j\lambda\) for \(|j|\le120\), we obtain the estimate \[
 |v(Z)g(s)|=|P^{84}D(s+\delta)-D(s)|
                       \le84\cdot0.0001031+0.0032 .
\] All arguments of \(B\) in the telescoped equation for \(D\) are within 350 of \(N\) and above \(261000\). Over distance \(|\delta|\), \(F\) increases by between zero and \(|\delta|+10^{-10}\) by reciprocal integration. By (59), \(-0.00392<c<1.00392\), giving the \(0.0032\) allowance. Likewise \(|g|<2\) on the support needed for (60). Using \(P^{84}g(t_0)=b(Z)g(t_0-\delta)\) now gives \[
 |g(t_0)|\le84\cdot0.00000685+
     0.134(84\cdot0.0001031+0.0032)+12\cdot10^{-9}<0.002165 .
\] Finally \(D(t+1)-D(t)=B(t+1)-B(N)+g(t)/2\). Up to \(10^{-10}\) the normalized odd sum on \(I_N\) is \(2(F(N+1)-F(N))-(F(N)-F(N-1))\), by invariance on even inputs and the odd reciprocal mass \((\log2)/2+O(2^{-N})\). Hence \[
 |A_N(f)-\bar f|<
    0.00392+2\cdot0.00000685+\tfrac32\cdot0.002165+10^{-10}<0.0072.
\] This proves Theorem 2(a). \(\square\)

\subsection{B.4. Two scales for the endpoint errors}\label{b.4.-two-scales-for-the-endpoint-errors}

We prove Theorem 2(b). First take an interval \([Y,2Y)\) without residue conditions, with \(Y=2^N\) for real \(N\ge262144S\), \(S\in\{1,2,4\}\). Use the notation \(F,P,B\) of §4.2 and put \[
  c=B(N)/\eta,\quad D(t)=F(t)-ct,\quad e_0(t)=B(t)-B(N),\qquad
  A(z)=(1+z)/2.
\] Thus \(D(t)=A(Z)D(t-1)+e_0(t)\), where \(Z\) translates by \(\lambda\) as in §B.3. Here \(N\) need not be an integer.

Keep the rates in (58) separate. Write \(C=0.000020\), \(U=0.000000131\) and \[
 x=\tfrac12\sqrt{1.354\cdot8192(0.416+8192/18000)},\quad
 y=\tfrac12\sqrt{1.354\cdot261000(0.416+261000/18000)} .
\] At scale \(s=S2^j\), (57) gives at most \(x(Cs^{-9/4}+Us^{-7/4})\) for the two ends together and \(yUs^{-7/4}\) for the interior. The lengths cost a factor \(\sqrt s\) in each case. Sum (15) from \(N\) over consecutive intervals of lengths \(261000s\), \(j=0,1,\ldots\). Each left endpoint is at least the corresponding length. Since \(2\eta>0.415\) and \(B(t)\to\eta\bar f\), this gives \[
 |c-\bar f| <
 D_S=\frac1{0.415}
 \left(\frac{xC S^{-9/4}}{1-2^{-9/4}}+
       \frac{(x+y)U S^{-7/4}}{1-2^{-7/4}}+10^{-6}\right).         \tag{B1}
\] The allowance covers the sums of \(100(261000s+1)e^{-32s}\) and \(40\cdot2^{-261000s}\), whose successive ratios are at most \(2(2.718)^{-32}\). The subscript in \(D_S\) denotes the scale of the error bound in (B1). For the three scales we obtain \[
 D_1\le 0.003539255040,\quad D_2\le 0.000792766518,\quad
 D_4\le 0.000182483374 .
\] For example, round the square roots defining \(x,y\) and the fourth roots of reciprocal powers in (B1) upwards to multiples of \(2^{-96}\) before evaluating the rational expression.

For \(|t-N|\le h\le600\), set \[
 \omega(h)=\frac C4\sqrt{1.354h(0.416+(8192+h)/18000)} .
\] The short row of (57) and the factor \(1/2\) of (15) give \[
             |e_0(t)|\le S^{-11/4}\omega(h)+10^{-9}.              \tag{B2}
\] Indeed the interval-indicator estimate applies for all these lengths. The union term has \(h/(18000S)\le h/18000\), both endpoints exceed \(261000S\), and the error from (56) is at most \(100(h+1)e^{-32S}\) before the factor \(1/2\).

\subsection{B.5. From reciprocal weights to ordinary counts}\label{b.5.-from-reciprocal-weights-to-ordinary-counts}

Use the 87 rational points \(u_k=3^k2^{-a_k}\) where \(a_k=\lfloor k\lambda\rfloor,\ -40\le k\le46\), in increasing order. They are distinct, since \(\lambda\) is irrational. Append \(2\) with index pair \((a,k)=(-1,0)\). For adjacent nodes \(u<v\), put \[
 m=\sum_{Yu\le j<Yv} f(j)/j,\qquad p=Y^{-1}\sum_{Yu\le j<Yv}f(j).
\] For fixed \(p\), \(m\) is largest when the earliest sites are filled first, allowing a fractional last site. Retaining the first reciprocal and integrating the rest over preceding intervals gives \(m\le\log(1+p/u)+2/Y\). The tangent to \(u(\exp(z)-1)\) at \(z=\log(w/u)\) therefore gives, for \(w>0\), \[
 \begin{split}
 p\ge &\ w\left[c\log(v/u)+(\log2)
   \{D(N+\log_2 v)-D(N+\log_2 u)\}-2/Y\right]\\
      & + w-u-w\log(w/u).
 \end{split}                                                       \tag{B3}
\] For \(1\le z\le2\), let \(l(z)\) be the first 21 terms of \(2\operatorname{arctanh}((z-1)/(z+1))\), with \(0\le\log z-l(z)<4/3^{43}\). Choose \[
 w=10^{-14}\left\lfloor
   \frac{10^{14}(v-u)}{l(v/u)+4/3^{43}}\right\rfloor .
\] On summing (B3) over the cells, direct rational comparisons give \(u<w<v\) in each cell, a total coefficient of \(c\) between \(1-10^{-10}\) and 1, and a sum of constant terms at least \(-0.001344487884\). The upper bound one follows also from \(w\log(v/u)\le v-u\). The losses from \(2/Y\) sum to at most \(348/Y\).

The slope at the right of one cell and the slope at the left of the next act on the same value of \(D\). Assign each node its incoming slope minus its outgoing slope, with absent slopes zero. Call these numbers \(\alpha_{a,k}\). Their total is zero. The endpoint term before multiplication by \(\log2\) is \[
                     J=\sum_{a,k}\alpha_{a,k}Z^k D(N-a).
\] We combine its translated errors \textbf{before} taking absolute values.

With \(H=\max a_k=72\) and minimum index \(-64\), start with \(E_{-65}=0\) and form the Laurent polynomials \[
 E_h=A E_{h-1}+\sum_k\alpha_{h,k}z^k,\qquad -64\le h\le H .
\] Then \(J=\sum_{h=-64}^{H-1}E_h(Z)e_0(N-h)+E_H(Z)D(N-H)\). Since \(A(1)=1\), we have \(E_H(1)=0\). Write \(R=E_H/(z-1)\). Use the polynomials \(b,v,w\) of (60), here with \(w\) denoting the polynomial, and set \[
 W=Rw,\qquad V=R(b-wv),\qquad C_h=E_h\ (h<H),\qquad
 C_{H+j}=(E_H-W)A^j\quad(0\le j<84).
\] For \(t=N-H,\ g=(Z-1)D,\ \delta=84-53\lambda\), we obtain \[
 J=\sum_{h=-64}^{H+83} C_h(Z)e_0(N-h)
       + W(Z)[D(t)-D(t-\delta)] + V(Z)g(t-\delta).                \tag{B4}
\] Indeed iteration gives \(D(t)=\sum_{j<84,\ j\ge0} A(Z)^j e_0(t-j)+b(Z)D(t-\delta)\). In the last term of \(J\), this leaves \(E_H(Z)b(Z)D(t-\delta)=R(Z)b(Z)g(t-\delta)\) after the sum of the \(e_0\) terms. Use \(b=wv+(b-wv)\) and \(v(Z)g=(b(Z)-1)D\) at \(t-\delta\). Substituting the iteration once more gives the minus sign on \(W\) in the later \(C_h\). The calculation also verifies (B4) by replacing \(e_0\) by \((1-P)D\) and comparing every coefficient of \(D(N-h+j\lambda)\).

Use \(d_{h,j}\) equal to the larger of \(|1.5849j-h|\) and \(|1.585j-h|\), rounded up to a tenth. These bound \(|j\lambda-h|\) and are at most 600 on the nonzero coefficients \(C_{h,j}\). The other translates lie within 800 of \(N\). With the sum of absolute coefficients as norm we get the following upper roundings.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Quantity & Bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\sum_h\lVert C_h\rVert_1\) & 81.085929314483 \\
\(\sum_{h,j}\lvert C_{h,j}\rvert\omega(d_{h,j})\) & 0.001197126762 \\
\(\lVert W\rVert_1\) & 0.163260169022 \\
\(\lvert W(1)\rvert\) & 0.005855850034 \\
\(\lVert V\rVert_1\) & 0.000000008902 \\
\end{longtable}
}

Reciprocal integration bounds \(\lvert F(z)-F(z-\delta)-\delta/2\rvert\) by \(|\delta|/2+10^{-10}\) here. Consequently \[
 |W(Z)[D(t)-D(t-\delta)]|
 \le (|\delta|/2+10^{-10})\|W\|_1+
                 |\delta|\,|1/2-c|\,|W(1)|<0.000255434529 .
\] Use \(|\delta|<0.00302\) and \(|1/2-c|<0.50392\) from (B1). Similarly \(|g|<2\) on the required translates.

Let \(B_*,T_*\) be upper bounds for the negative of the summed constant terms and for the last translation error. The choices \(B_*=0.001344487884\) and \(T_*=0.000255434529\) suffice together with the upper roundings in the table. For \(D_S\) use (B1) directly or retain all twelve decimal places above. Rounding it up to nine places here can lose the last digit of the final bound. The functions \texttt{mesh}, \texttt{expand} and \texttt{main} in \hyperref[resource5]{classes.py} carry out the calculation with the underlying rational bounds. By (B1)--(B4), \[
 \begin{split}
 Y^{-1}\sum_{Y\le j<2Y} f(j)&\ge \bar f-\mathcal E_S,\\
 \mathcal E_S&=D_S+B_*+3\cdot10^{-10}\\
 &\quad +0.693148\left(
 S^{-11/4}\sum_{h,j}|C_{h,j}|\omega(d_{h,j})
 +10^{-9}\sum_h\|C_h\|_1+T_*+2\|V\|_1\right).
 \end{split}                                                       \tag{B5}
\] The \(3\cdot10^{-10}\) includes the loss in the coefficient of \(c\), since \(|c|<1.00392\), and \(348/Y\).

\subsection{B.6. One more ternary digit}\label{b.6.-one-more-ternary-digit}

For the passage to a class we need the following version of the clock estimate in §A.3. For \((L_0,C_0)=(25,395)\) or \((80,690)\), \(n\ge1,\ 0\le a<L_0,\ 3\nmid\xi\), one has \[
 \mathcal C_{n,a}(\xi)\le
       \min\{1,(C_0/(n+a+130))^3\}.                              \tag{B6}
\] For \(a=0,\ n\ge10\) keep the sharper factor \(0.066\) in (5).

Induct on the output depth \(k=n+a\) with \(a\) fixed, using one through \(k=C_0-130\). In a plain exposure stop on consuming \(k-L_0\) ones, so at least one actual gap remains. Bound the remaining transform by one. The full binomial count past a stop only bounds its probability, as in §A.4. The large-phase case and the rule for \(m\le65\) apply since \(k\ge C_0-129\) leaves \(L_0\) or more digits after 66 ones, and increasing \(C_0\) only reduces the bounds in those rules.

For \(66\le m<1500\) put \(z=\max(C_0-129,\lceil0.6309m\rceil)\), \[
 R(j)=\left(1+\frac{j}{\max(C_0,z+130-j)}\right)^3,\qquad
 u_j=2^{-m}\binom mj R(j+22) .
\] This is (52) with \(H=\infty\). Apply (51) with \(h=22\) to the \(u_j\) rounded up to units \(2^{-80}\), and add \[
   \sum_{j+22\le z-L_0}u_j\min(1,7\cdot3^j2^{2-m})
                   +\sum_{j+22>z-L_0}u_j .
\] In the second sum use no saving from the window. The ratio for a plain exposure is at most \(R(j)\) if it can continue. When the continuation reaches the trivial range, \(R(j+22)\) covers the ratio to one. The maxima of these bounds including the cost from (51) round up to \(0.944154594\) and \(0.883712110\) at \(m=423,889\), respectively. For \(m\ge1500\) the counts \(j\le0.56m\) leave \(k-j-22\ge0.0709m-22\ge80\) digits. The clocked bound (54) still applies. Its main terms depend on the lower bound \(0.6309m\) and the shift 130, its tail only decreases with \(C_0\), and the terminal factor 16 suffices. All ratios are below one. As in §A.4 allow a common factor equal to the larger of one and the current maximal ratio to the target, to cover consuming zero ones. This proves (B6).

Fix \(1\le i\le80\) and a residue \(a\bmod3^i\), and use the mean-zero function \[
 s_i(x)=3^i\mathbf1_{x\equiv a\bmod3^i}-
                      3^{i-1}\mathbf1_{x\equiv a\bmod3^{i-1}} .
\] Its absolute first mean is \(4/3\) and its Fourier transform has modulus one at primitive frequencies and zero elsewhere. For \(t\ge261000S,\ 0\le h\le1\), we claim \[
 |C_{s_i}(t,h)|\le 2\omega(1) S^{-11/4} b_i+2\cdot10^{-11},
 \quad b_i=\begin{cases}
 1&i=1,\\
 1/0.066&2\le i\le25,\\
 (690/395)^3/0.066&26\le i\le80 .
 \end{cases}                                                      \tag{B7}
\] Here \(C_s\) is the reciprocal sum of (13).

For each output depth \(k\) in \([108000S,126000S)\) use \(n=k-i+1,\ r=n-1\) in (14). At clock \(v\) the source test at an eligible odd endpoint \(y\) is \[
 s_i(2^{v-1}(2^{-v}+z)),\qquad z=(y-C_n)/3^r\bmod3^i .
\] Thus the new endpoint function is twice the density of \(C_n\) at time \(v\) on \(3^k\) convolved with the measure assigning \(3^{-i}s_i(1/2+2^{v-1}z)\) to \(3^r z\). The measure has Fourier modulus one at conductor \(3^k\) and zero at all smaller conductors. Its phase includes the translation by \(1/2\), even when \(a\) is a nonunit.

Use \(|v-2n|\le4096S\). With \(m=\lceil k\lambda\rceil+3\), the counts retained as in §B.2 satisfy \(1\le j\le0.54m+0.04<108000S-80\). The convolving measure acts within each class modulo \(3^j\). The remaining \(n-j\) ones have excess \(i-1\) and total depth \(k-j\). Consequently the short-interval argument for (58) applies with the cubic coefficient multiplied by \(b_i\), using (B6) or (5). Its absolute sum over times allows the phase to depend on \(v\). The output components at different \(k\) remain orthogonal with common weight \(1/H_{108000S-1}\). The range of the real shifts is unchanged since \(n-k=1-i\) is fixed. The union length divided by the number of depths is at most \(0.416+(8192S+1)/(18000S)\). The short row in (57) therefore gives the main term of (B7), without the factor \(1/2\) used in (B2).

We detail the uniform error allowances. On a full period of length \(3^i2^{2n+4096S}\) the absolute source score averages \(4/3\) for every binary word. Thus the omitted clock probability \(2\exp(-32S)\) costs at most \(8\exp(-32S)\) plus the first reciprocal error of a whole period. Centering by \(1/2\) and the changes at the real endpoints in §4.1, including that first term, cost at most \(100\cdot3^{80}2^{2n+4096S-t}\) per depth. Indeed the endpoint shift is less than a spacing per word, and the relative denominator error is at most \(2^{v-1-t-r}\). The exponent margin \(261000S-2(126000S)-4096S-80\lambda\) exceeds \(4000S\). All retained paths therefore stay above the invariance threshold until the stop. The omitted prefix probability is at most \(2\exp(-500S)\), with the first norm multiplied by at most \(8/3\) after convolution. On the output pieces the least logarithmic height exceeds \(\lambda k+4000S\), since \(t-(2-\lambda)n-1-4096S-\lambda k>4000S\). As in (56) there are fewer than \(10^{10}S^2\) pieces, with absolute mean at most \(8/3\) per depth. The first terms there cost at most \(10^{13}S^2 2^{-4000S}\). Thus \(1000\exp(-32S)<
2\cdot10^{-11}\) covers all errors for \(S\ge1\).

For ordinary counts normalized by \(Y/3^i\), the change from the parent is \(Y^{-1}\sum_{Y\le x<2Y}f(x)s_i(x)\). Integrate \(x/Y\) against the reciprocal sum, using (B7) on every terminal subinterval of \([Y,2Y)\). Since the weight is increasing to two, the cost is at most \[
       d_i(S)=2(0.693148)
              \left[2\omega(1)S^{-11/4}b_i+2\cdot10^{-11}\right].
\] The estimates sum along the ancestors of a \textbf{single} class, at a total cost of at most \(\sum_{i=1}^l d_i(S)\) through depth \(l\).

\subsection{B.7. The binary prefix and the sample size}\label{b.7.-the-binary-prefix-and-the-sample-size}

Return to a class \(\mathcal A\bmod 2^b3^d\) in Theorem 2(b). On this class with \(r\) odd inputs in the first \(b\) steps, \[
 T^b x=(3^r x+C_b')/2^b,\qquad
 C_b'=\sum_{\substack{0\le j<b\\T^j x\ {\rm odd}}}
       2^j3^{\#\{k:j<k<b,\ T^k x\ {\rm odd}\}}.
\] Here \(C_0'=0\), and \(0\le C_b'/2^b<3^r/2\), since for \(r>0\) the exponents are at most \(r-1\) and \(\sum_{j<b}2^{j-b}<1\). An increment of \(2^b3^d\) maps to \(q'=3^{r+d}\). The affine formula therefore maps the source class in \([X,2X)\) bijectively to one class modulo \(q'\) in \([Y+C_b'/2^b,2Y+C_b'/2^b)\) with \(Y=3^rX/2^b\). Every input before this image is at least \(X/2^b\), so its label is preserved. We have \(\log_2 Y\ge262144S\) for the scale \(S=M/262144\) of the row.

Moving the image interval back to \([Y,2Y)\) changes at most one term at either end, since the shift is less than \(q'\). The actual number of starts differs by at most one from \(K'=Y/q'=X/(2^b3^d)\), which exceeds one. For a lower bound allow one lost term and the larger denominator, at cost at most \(2/K'\), covered by \(10^{-10}>5\cdot3^{80}/2^{200}\). We use (B5) on the unrestricted interval and add the costs from §B.6 along the successive ternary classes. Applying the same lower estimate to \(1-f\) gives the other direction. In particular \[
       |P_{\mathcal A,X}(f)-\bar f|
         < \mathcal E_S+\sum_{i=1}^l d_i(S)+10^{-10}.
\] The upper roundings in billionths appear as \(E\) in the table of Theorem 2(b). For \(J\le512\) the indicator \(\mathbf1_{\{m(x)<2^J\}}\) satisfies the invariance assumption. Subtracting \(E\) from the bounds of Theorem 1(a) gives the stated applications. \(\square\)

\section{Appendix C. Short differences from pairs of inverse paths}\label{appendix-c.-short-differences-from-pairs-of-inverse-paths}

We supply the bounds in (P7). Put \(Z_i=W_i-W_{i-1}\) for \(i\ge1\) and \(\delta_{n,d}=v(\sum_{i=n-d+1}^n Z_i)\). The table used in §6 contains all \(1\le d\le n\le43\). For example, its upper bounds at \(n=43\) are strictly below the following numbers.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
1
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
2
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
3
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
5
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
10
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
15
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
20
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Upper bound & 0.038605 & 0.060177 & 0.077445 & 0.107705 & 0.176388 & 0.248102 & 0.323656 \\
\end{longtable}
}

The same entries apply on increasing \(n\) at fixed \(d\). Indeed \(W_{i+1}=\mathcal P W_i\), where \[
 (\mathcal P g)(y)=\sum_{e\ge1}3\cdot2^{-e}
 \mathbf1_{2^e y\equiv1\bmod3}g((2^e y-1)/3).
\] The operator preserves means and positivity, so contracts the first norm. We use no monotonicity in \(d\).

\subsection{C.1. A recursion stopping before the final digit}\label{c.1.-a-recursion-stopping-before-the-final-digit}

In residue order \(Z_1=(-1,0,1)\), by summing the first gap over its two parities. For \(i\ge2\), separation of the first bit gives \[
 Z_i(y)=\tfrac12 Z_i(2y)
  +\tfrac32\mathbf1_{y\equiv2\bmod3}Z_{i-1}((2y-1)/3).             \tag{C1}
\] Do not expand \(Z_1\) by this rule. Begin a history with \((j,c)=(0,0)\), and for a bit \(u\) replace it by \((j+u,2c+3^ju)\). At length \(t\) its summand is \[
   2^{-t}3^j\mathbf1_{2^ty\equiv c\bmod3^j}
                  Z_{i-j}((2^ty-c)/3^j).                         \tag{C2}
\] It has half first norm \(2^{-t}\delta_{i-j,1}\) and projects to zero at depth \(i-1\). The latter follows by affine change of variable on the indicated residue and \(\Pi_{i-j-1}Z_{i-j}=0\).

For \(1\le t\le64\) retain counts in \([l_t,h_t]\), where \[
 l_t=\min\{j\ge0:4\cdot3^j2^{17}\ge3\cdot2^t\},\qquad
 h_t=\max\{j\ge0:2\cdot3^j\le3\cdot2^t\}.
\] Start with \(l_0=h_0=0\). For each \(i\ge18\) use only cuts \(t\) with \(l_t\ge1,\ h_t\le i-1,\ h_{t-1}\le i-2,\ i-l_t\le13\). Thus every earlier expansion has at least two remaining digits, including on steps that exit the range. At a cut write \(G_{i,t,j}\) for the sum of (C2) on the still retained histories of count \(j\). The sum is supported on units since \(j\ge1\).

\subsection{C.2. One carry for a pair}\label{c.2.-one-carry-for-a-pair}

For two histories of equal length order their counts so that \(j\ge k\), and denote the numerators by \(c,c'\). A nonempty intersection requires \(b=(c-c')/3^k\) integral. On the finer residue the two remaining inputs have the form \(x,3^{j-k}x+b\), where \(x\) is uniform. Thus the mean of the product is \[
 3^k4^{-t}K_{i-j,i-k}(b),\qquad
 K_{r,s}(b)=\langle Z_r(x)Z_s(3^{s-r}x+b)\rangle,\quad r\le s .     \tag{C3}
\] If \(j>k\) and \(3\mid b\), the second input is divisible by three and the second index is at least two. Every allowed descendant there vanishes. A zero preserves divisibility by three and a one is impossible.

Adjoin bits \(u,v\). Before reordering, the new carry is \[
 \frac{2b+3^{j-k}u-v}{3^{\min(j+u,k+v)-k}} .
\] Discard a nonintegral result, since incompatible prefixes cannot be extended to intersecting histories. Negate the carry on exchanging the histories. At equal counts we can identify both signs, since exchange permutes all future choices and \(K_{r,r}\) is even. We count \textbf{ordered} pairs, including both choices \(01,10\) at equal counts. The multiplicities start with one empty pair. The largest numerator in each row follows by maximizing the update before (C2) over its permitted predecessors. The larger of the two row maxima divided by \(3^k\) bounds the absolute carry.

For \(1\le r\le s\), compute the kernels on residues modulo \(3^s\). The initial row is \[
 K_{1,s}(b)=(Z_s(b+2\cdot3^{s-1})-Z_s(b))/3 .
\] For \(r\ge2\), with \(a=3^{s-r}\), (C1) gives \[
 \begin{split}
 4K_{r,s}(b)&=K_{r,s}(2b)+K_{r-1,s}(2b+a)+J,\\
 J&=\begin{cases}
 K_{r-1,s}(1-2b)+3\mathbf1_{3\mid b}K_{r-1,s-1}(2b/3),
                                               &s=r,\\
 3\mathbf1_{b\equiv2\bmod3}\big[K_{r,s-1}((2b-1)/3)
                   +K_{r-1,s-1}((2b+a-1)/3)\big],&s>r .
 \end{cases}
 \end{split}                                                       \tag{C4}
\] For \(10\) use \(z=(2x-1)/3\) on the eligible third of the first input. The second input becomes \(3az+a+2b\). For \(01\) at equal indices change variables to \((2(x+b)-1)/3\) and exchange the histories. At unequal indices the second input can use a one exactly when \(b\equiv2\bmod3\), independently of \(x\). For \(11\) the conditions on the first and second inputs give the indicated factor three after averaging. The \(00\) term is just doubling the translation.

\subsection{C.3. Combining several terminal depths}\label{c.3.-combining-several-terminal-depths}

For \(a=n-d+1\ge18\) choose cuts \(t(i)\) nondecreasing in \(i\) for \(a\le i\le n\). Retain fractions \(0\le x_{i,j}\le1\) by row, with \(G_i'=\sum_j x_{i,j}G_{i,t(i),j}\). Then \[
 v\left(\sum_{i=a}^n G_i'\right)\le
 \left(\frac{1-9^{-d}}6
                  \sum_{i=a}^n\langle (G_i')^2\rangle\right)^{1/2}.
                                                                    \tag{C5}
\] The sum projects to zero at depth \(a-1\). On each such parent the positive-set indicator has variance at most \((1-9^{-d})/4\), since there are \(3^d\) equiprobable children at depth \(n\). Subtract its conditional mean, use Cauchy--Schwarz on the units of measure \(2/3\), and use the orthogonality in (C2).

Write \(D(n,d)\) for a table of upper bounds on \(\delta_{n,d}\), with \(D(n,0)=0\). Let \(p(t,j)\) be the probability of reaching the retained row \(j\) at time \(t\), and \(e(t,j)\) the probability of first exiting at that step with count \(j\), by Pascal addition. The cost of the fractions left out at the cuts is at most \[
          \sum_{i,j}(1-x_{i,j})p(t(i),j)D(i-j,1).
\] An exit at \(t\) affects precisely the final \(d(t)=\#\{i:t(i)\ge t\}\) indices. At each such history (C2) uses the same residue, input and multiplier for those indices. Its remaining differences telescope. The cost for exits with \(j>0\) is at most \[
 \begin{split}
 &\sum_{t,j>0}e(t,j)D(n-j,d(t))\\
 &\quad=\sum_{i=a}^n\sum_{j>0}\left(\sum_{t\le t(i)}e(t,j)\right)
           \left[D(n-j,n-i+1)-D(n-j,n-i)\right].                \end{split}
 \tag{C6}
\] Here \(t\) ranges through the last cut, omitting inactive terms. Use \textbf{the same previously fixed rows} in both terms of the difference, since its sign need not be positive. The right side is just a rearrangement of upper bounds for whole differences. For \(j=0\) the only exit is the eighteenth zero. Every selected cut includes it, so this term costs \(2^{-18}\delta_{n,d}\). Move it to the left. Thus the sum of (C5), the omitted fractions and (C6), divided by \(1-2^{-18}\), is a valid new upper bound.

\subsection{C.4. Making the table}\label{c.4.-making-the-table}

For \(n\le15\) sum the increments directly. For both signs of \(Z_i\) and for the kernels through \(s=13\) use upper bounds on a grid of step \(2^{-49}\). In (C1) and (C4) the unknown row appears only at the doubled argument, with coefficient \(1/2\) or \(1/4\). For an upper source \(B\), verify \(d'v(y)\ge B(y)+v(2y)\) at \textbf{every} residue for \(d'=2,4\) respectively. Iteration bounds the true row by \(v\), regardless of how the trial values were obtained. In the direct calculation sum the upper bounds for the two signs separately over the band, then take their maximum in each residue. In (C3) round the kernels up to units \(2^{-36}\) before summing against the pair counts. This remains an upper bound at negative entries because the row fractions and multiplicities are nonnegative.

For \(16\le n\le43\) use the bound one, the previous row at fixed \(d\) when defined, and the splits \(D(n,j)+D(n-j,d-j)\), \(0<j<d\). Try (C5)--(C6) wherever cuts are available. All entries used on the right have smaller \(n\), or smaller \(d\) at the same \(n\) for a split. Round table entries up to multiples of \(10^{-12}\). This proves the bounds by induction.

The finite search in \texttt{pairs.py} uses fractions of denominator 65536. At a given positive slope parameter it chooses fractions by eight successive coordinate sweeps. It then tries cut schedules by extending a terminal interval downwards one index at a time, keeping the new cut no later than the preceding one. The linear objective used to choose among compatible schedules is the sum of the two discard costs times twice the slope parameter, plus the squared norm bound. The actual estimate uses (C5) with its square root rounded up, including for the schedule selected by this procedure. Thus an imperfect minimization can only increase the cost.

\section{Appendix D. An estimate starting at 512 bits}\label{appendix-d.-an-estimate-starting-at-512-bits}

We prove the proposition of §1 independently of the density bounds. Let \(N=2^{511},\ Q=729\), and fix an odd \(q\le Q\) and \(a\bmod q\). Write \(j_t\) for the odd count in \(t\) steps. Choose an integer \(L\ge2\). At a time \(r\) maximizing \(R_t=D_t-t/L\), where \(D_t=t-\lambda j_t\) and \(0\le t\le H\), we have \[
 \lambda(j_r-j_{r-h})\le(1-1/L)h,\qquad
 \lambda(j_{r+h}-j_r)\ge(1-1/L)h                               \tag{D1}
\] for the available lengths on the two sides. The first restriction bounds how many starts can have the same value at \(r\). The second restricts the possible values themselves.

\subsection{D.1. The carry and the binary count}\label{d.1.-the-carry-and-the-binary-count}

Count the odd inputs of the first \(r\) steps from the right, at positions \(s_i\) starting with position one for the last step. By (D1) and irrationality, \(s_i\ge h_i=1+\lfloor Li\lambda/(L-1)\rfloor\). Thus \[
 T^r x=2^{-D_r}x+C_r,\qquad 0\le C_r=
 \sum_{i=1}^{j_r}3^{i-1}2^{-s_i}<C
\] if \(C\) bounds \(\sum_{i\ge1}3^{i-1}2^{-h_i}\) from above. Compute \(h_i\) from the bit length of \(3^{Li}\). Each summand is below \(2^{-i/(L-1)}/3\). After \(24(L-1)\) terms, grouping the remainder in sets of \(L-1\) gives the upper tail \(2(L-1)/(3\cdot2^{24})\).

Let \(A_s(w)\) count words with \(R_i\le w\) for every \(1\le i\le s\). Starting at one empty word use Pascal addition at counts \(j\), retaining only \[
                     2^{(L-1)i}\le 2^{Lw}3^{Lj}.
\] In a segment of at least \(2^h\) terms of a progression of odd step the fraction passing the test through \(h\) is at most \[
 U_h(w)=\max_{-1\le l<h}
 \frac{A_h(w)+\sum_{i=0}^l A_i(w)}{2^h+\sum_{i=0}^l2^i}.           \tag{D2}
\] Indeed partition into full blocks of \(2^h\) terms and decompose the remainder into blocks of distinct smaller powers of two. Each block of \(2^i\) terms realizes all words of length \(i\), so we may impose just the first \(i\) tests there. The fractions \(A_i(w)2^{-i}\) decrease weakly since each word has at most two extensions. Thus one full block gives the greatest possible upper ratio for fixed remainder. At a maximizing subset of smaller blocks every block with fraction above the ratio is included and every one below it is omitted. Allowing ties gives the initial segment in (D2).

\subsection{D.2. Counting starts at the maximizing time}\label{d.2.-counting-starts-at-the-maximizing-time}

Put \(B=2^b,\ D=512-b,\ H=L(D+1-w)+511\) with the \(L,w\) listed below. Suppose \(T^t x\ge B\) for \(0\le t\le H\). If \(R_r\le w\), use \(U_{501}(w)\) at the start, since the class has at least \(\lfloor N/Q\rfloor\ge2^{501}\) elements. Otherwise, with \(y=T^r x,\ d=D_r\), we have \[
        d>w+r/L,\qquad 2^d<2N/(B-C)<2^{D+1}.
\] Hence \(r<L(D+1-w)\). At least 511 further steps are available, so \(y\) passes the binary test with \(w=0\) through step 511.

For fixed \((r,j_r)\) we have \(y\in[N2^{-d},2N2^{-d}+C)\). The integer \(c=2^r C_r\) satisfies \[
 0\le c<C2^r,\qquad
        c\equiv2^r y-3^{j_r}a\pmod{q3^{j_r}} .                   \tag{D3}
\] The product in this modulus follows from \(x=a+qz\) and \(2^r y=3^{j_r}x+c\), also when \(3\mid q\). Distinct starts give distinct \(c\) for this pair and endpoint, so the multiplicity is at most \(1+C2^d/q\).

For \(m-1<d\le m,\ w<m\le D\), use the entire enclosing interval \([N2^{-d},2N2^{-d}+C)\), even for the part below \(B\). It contains at least \(2^{511-m}\) integers and at most \(N2^{-d}+C+1\). Apply (D2) on this interval at \(h=511-m\), multiply by the multiplicity bound, and divide by at least \((N-q)/q\) starting sites. The contribution per pair is at most \[
       \frac{N}{N-Q}(C+Q2^{1-m})
              (1+(C+1)2^{m-511})\,U_{511-m}(0).                 \tag{D4}
\] At each count \(j_r\) at most one integer \(r\) gives \(d\) in this half-open interval. Moreover \(r<L(m-w)\), so \(r\le L(m-w)-1\) and \(\lambda j_r<(L-1)m-Lw\). The number of pairs is at most \(K_m=\lceil10000\max(0,(L-1)m-Lw)/15849\rceil\).

The last range \(D<d<D+1\) puts \(B\le y<B+C\). There are at most 32 sites. By (D3) the contribution here is at most \[
           32(H+1)^2\frac{Q+32\cdot2^{D+1}}{N-Q}<2^{-200}
\] in every row. Round \(C\) up to millionths before using (D4). Add \(2^{-200}\), \(U_{501}(w)\) and the sum of \(K_m\) times (D4) over \(w<m\le D\). Round each column up, the total after addition.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1428}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(b\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(L\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(w\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(10^6 C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(10^9 U_{501}(w)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(10^9\) times the sum
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(10^9\) times total
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
390 & 72 & 45 & 15315617 & 1104526 & 12158477 & 13263002 \\
369 & 64 & 49 & 13679311 & 2766687 & 32225637 & 34992323 \\
349 & 60 & 52 & 12756830 & 4997456 & 77800482 & 82797938 \\
336 & 60 & 56 & 12756830 & 9670304 & 132818585 & 142488888 \\
305 & 55 & 65 & 11712945 & 37661167 & 455893335 & 493554501 \\
\end{longtable}
}

Subtracting the last column times \(10^{-9}\) from one proves the lower bounds. For the other direction at \(2^{71}\), \(T^t x<2^{71}\) implies \(3^{j_t}2^{440}<2^t\) by positivity. For \(t\ge441\) let \(k_t\) be the largest nonnegative integer with \(3^{k_t}2^{440}<2^t\). The fraction with \(j_t\le k\) is at most \[
       W(t,k)=\frac{N+Q2^t}{N-Q}\,2^{-t}\sum_{i=0}^k\binom ti
\] by counting one binary residue per word within the progression. For \(501\le t\le750\), a visit requires \(j_{500}\le k_{750}=195\). Direct integer summation gives \(\sum_{t=441}^{500} W(t,k_t)+W(500,195)<672\cdot10^{-9}\). This proves the proposition. \(\square\)

\section{Appendix E. Reproduction of the finite estimates}\label{appendix-e.-reproduction-of-the-finite-estimates}

There are two calculations. From the directory containing this paper run the \hyperref[resource6]{nine-part calculation} for the estimates in §§2--5, §§6.1--6.9, §§7--10 and Appendices A--D. For the two smaller thresholds in (1), also run the \hyperref[resource7]{calculation for Appendices F--H} with a fresh working directory outside the source tree. The \hyperref[resource8]{five comparisons in H.6.5} give the final bounds for the contribution from large depths.

\begingroup\footnotesize\begin{verbatim}
python3 -B -u certificate/certify.py
python3 -I -B -u harmonic-certificate/check.py /path/to/empty-directory
\end{verbatim}
\endgroup

The second calculation requires Python 3.11 with NumPy and a C++20 compiler with 128-bit integer arithmetic. Put both \texttt{clang++} and \texttt{c++} on the search path, enable assertions and use a working directory that permits loading temporary shared libraries. Allow several gigabytes each of disk space and memory, and several hours for the larger enumerations. The \hyperref[resource7]{replay instructions} give the tested versions.

The nine parts of the first calculation may also be run separately. They require the Python standard library and a C++20 compiler with 128-bit integer arithmetic. The driver invokes \texttt{clang++}. The calculations use no input from a table of verified integer trajectories.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inequalities checked
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{basic} & Logarithms, record counts in §2, integration in §3, rotation sum in §7, constants in §9 \\
\texttt{individual} & Table in A.1 and extension of the individual Fourier estimate \\
\texttt{joint} & Accumulated square estimate in A.2 \\
\texttt{clocked} & Ten-gap bound, binary window of length 22, and cubic induction in Appendix A \\
\texttt{landing} & Remainder (23), crossing sum (28), the three totals in §8 and two values at 1200 in §9 \\
\texttt{intervals} & The reciprocal averages in §§B.1--B.3 \\
\texttt{permanent} & The terminal kernels in Appendix C, the signed estimate (P5), (P8)--(P14) and the seven tabulated rows of Theorem 1(a) \\
\texttt{classes} & The shifted coefficients in (B4), the finite conductor induction and the errors in Theorem 2(b) \\
\texttt{finite} & The binary counts and carry estimates in Appendix D for the 512-bit interval \\
\end{longtable}
}

For the first three thresholds in Theorem 1(b) the run returns the upper roundings of §8.3. For the last two, substituting the upper entries of §9.3 in (45) gives upper roundings \(2525\) and \(760\) in millionths. The upper rounding for (2) is \(7180759\) in billionths. In obtaining this value we retain \(0.00392\) from (59) and use the bound on \(|g|\) before the final rounding in Appendix B, giving \[
 0.00392+2(0.00000685)+1.5(0.0021647056)+10^{-10}
 =0.0071807585 .
\]

\subsection{E.1. Integer arithmetic}\label{e.1.-integer-arithmetic}

All comparisons controlling the bounds use integers or rationals. Some outputs include approximations for ease of reading. A program using a square root for an upper bound may take the integer square root of the floored radicand and add one, even on exact squares. Direction is reversed for a denominator. For example, the lower bound on \(\kappa\) in §8.3 is used before the final rounding.

For the common lift in §7.4 put \(m=2^R\). Scan the lower limit on \(v\) downwards. Store one count for each shift and excluded class in a field of \(R+1\) bits. At each \(v\), rotate the suffix indicator by \(3^jv\bmod m\) and omit the excluded class. The maximum count increases by at most one. If the old maximum is \(z\), adding \(m-1-z\) to each new count tests this increase by bit \(R\). The sum in the field is below \(2m\), so no carry enters a neighboring field.

The recursion of §7.5 uses fields of 128 bits in a large integer. With \(U=2^{92}\) and at most 685 steps, each integral of \((Z-h)_+\) grows by at most one per step before the final adjustment. The rounding error in units \(1/U\), summed over counts, is less than \(2161^3\) through these steps. Indeed the total mass error increases by at most 2161 at a step. For these integrals take the maximum error over levels of the positive part within each count, then sum over counts. Interpolation followed by averaging increases this sum by at most the total mass error plus 2161. These bounds apply to either direction of rounding. Thus \(2100U\) suffices per field before summing buckets, including the final adjustment. The interpolation denominator is \(2^{16}\), with a further factor two for averaging. We have \(2^{17}\cdot2100U<2^{128}\) and \(32\cdot2100U<2^{110}\). The factor 32 covers the sum \(\sum_{a,b}v_{ab}=22\) of the interval weights in §7.4. The shift and mask retain the lower 110 bits of each field after division. The subtraction for the paths known to be impossible is performed on the extracted values.

For convolution of two nonnegative lists of length at most 2161, one factor has entries below \(2^{110}\) and the other below \(2U\). Thus each product coefficient is smaller than \(2161\cdot2^{110}\cdot2U<2^{224}\). Multiplication with spacing 224 bits gives ordinary convolution without carries. The alternative spacing of 69 decimal places used for the integrals of \((Z-h)_+\) is also sufficient. The decimal arithmetic context explicitly traps rounded and inexact results.

\subsection{E.2. Scope of the checks}\label{e.2.-scope-of-the-checks}

The estimates in §§6.1--6.9 and Appendix C use arbitrary-precision integer arithmetic in Python and fixed-width counts in the C++ pair recursion. The latter checks unsigned count additions and traps signed overflow. The direct kernels are bounded by tested inequalities at every residue, including the signs at negative entries. The fixed-point coordinate sweeps propose rational fractions. The final comparison uses the exact quadratic form at those fractions and all upper rounding costs.

The two Fourier searches verify different statements. The first bounds individual coefficients. The second follows the reductions of a common frequency and bounds a sum. Replacing the second calculation by a sum of individually maximized coefficients need not give the joint constant \(4.201\) in (5). The searches include the error allowances in Appendix A.

The minimizations over lists in §8 are finite ways to find admissible upper estimates. No optimality assumption enters the proof. The supplement also compares several recursions to direct word counts at short lengths, where individual words can be retained. Those comparisons check the implementation. The inequalities for unbounded levels use the inductions and tail bounds in the text.

\section{Appendices F--H. The two smaller thresholds}\label{appendices-fh.-the-two-smaller-thresholds}

The following appendices complete the proof of (1) in §6.10. They use the notation of §§2--6.

\begin{itemize}
\tightlist
\item
  \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{F. Crossing weights and changes of scale}
\item
  \hyperref[appendix-g.-arrival-times-and-binary-continuations]{G. Arrival times and binary continuations}
\item
  \hyperref[appendix-h.-bounds-for-the-inverse-paths]{H.1--H.3. Bounds for the inverse paths}
\item
  \hyperref[h.4.-projection-to-intervals-of-digits]{H.4. Projection to intervals of digits}
\item
  \hyperref[h.5.-the-second-moment-on-a-group-of-ternary-digits]{H.5.1--H.5.4. Common frequencies and squared bounds}
\item
  \hyperref[h.5.5h.5.7.-carry-moments-and-windows]{H.5.5--H.5.7. Carry moments and windows}
\item
  \hyperref[h.6.-long-suffixes-and-the-comparison-with-the-limit]{H.6. Long suffixes and the comparison with the limit}
\end{itemize}

The \hyperref[resource7]{reproduction instructions} specify the finite calculations and the comparisons between them.

\section{Appendix F. Crossing weights and changes of scale}\label{appendix-f.-crossing-weights-and-changes-of-scale}

This appendix proves the comparison in \hyperref[paper]{§6.10}. The finite estimates for the tests of the miss indicator are in \hyperref[appendix-g.-arrival-times-and-binary-continuations]{Appendix G} and those for the inverse paths are in \hyperref[appendix-h.-bounds-for-the-inverse-paths]{Appendix H}. All three appendices use the definitions and inequalities in the paper. In particular our averages on \(\mathbb Z/3^i\mathbb Z\) include the multiples of 3 unless we specify another measure.

\subsection{F.1. Why two sites suffice}\label{f.1.-why-two-sites-suffice}

For \(x\ge0\) put \[
 H(x)=\sum_{j\ge1}\frac{x}{j(j+x)},\qquad
 F(x)=\begin{cases}xH(x)&0\le x\le1,\\1&x\ge1.\end{cases}          \tag{F1}
\] Thus \(H(x+1)-H(x)=1/(1+x)\), \(H(0)=0,\ H(1)=1\). The function \(F\) is nondecreasing, \(F(x)\le\min(x,1)\) and it has Lipschitz constant at most 3, since \(H'(x)=\sum_{j\ge1}(j+x)^{-2}\le2\). Interpret expressions \(F(t/a)/t\) at zero as their limit zero.

For positive integers \(n,M\) and \(0\le\theta<1\), \[
 \sum_{j=0}^{nM-1}\frac{F((j+\theta)/n)}{j+\theta}
 =\frac1n\sum_{v=0}^{n-1} H\left(M-1+\frac{v+\theta}n\right).
                                                                    \tag{F2}
\] Indeed in the progression \(j=v+nt\) the first term gives \(H((v+\theta)/n)/n\) and all the others add the increments of \(H\). By monotonicity and the harmonic number asymptotic the right hand side is \(\ln M+\gamma_{\rm E}+o(1)\), uniformly in the offset, where \(\gamma_{\rm E}\) is Euler's constant. Taking a common multiple for the two upper limits proves \[
 I(a,b,\theta):=\sum_{j\ge0}
    \frac{F((j+\theta)/a)-F((j+\theta)/b)}{j+\theta}
          =\ln(b/a)\qquad(1\le a\le b,\ a,b\in\mathbb Z).         \tag{F3}
\] We use the same sum to define \(I\) for real \(0<a\le b\). Decreasing \(a\) and increasing \(b\) gives an upper bound by monotonicity of \(F\).

Write \(w(x)=(F(x)-F(x/2))/x\). In particular \[
 w(\theta)+w(1+\theta)=\ln2,\qquad
 w(x)=\sum_{j\ge1,\ j\ {\rm odd}}\frac{x}{j(j+x)}
                                      \quad(0\le x\le1).          \tag{F4}
\] The second equality follows by removing the even denominators from \(H(x)\). On the unit interval \(w\) is increasing, concave and \(w'(x)=\sum_{j\ {\rm odd}}(j+x)^{-2}\).

For later use, if \(n\) is divisible by 3 and \(\theta_0,\theta_1\) are separated by \(1/2\) modulo one, then \[
 I(n/2,n,\theta_0)-I(n/3,n/2,\theta_1)=\ln(4/3).                 \tag{F5}
\] Sum each term first through \(j<M\) with \(M\) a large multiple of \(n\). The two terms with scale \(n/2\) interlace to twice the sum at scale \(n\) and offset \(\{2\theta_0\}\) through \(2M\) terms. The two subtractions have scales \(n\) and \(n/3\) through \(M\) terms. Now use (F2), giving \(2\ln2-\ln3\). This pairing matters because \(n/2\) will be half-integral.

In the proof use \[
 \delta=2^{-14},\qquad \chi(x)=(F(x)-F(\delta))_+,\quad
 c_*=1-F(\delta)\ge1-2\delta^2,\quad
 g(x)=\chi(x)-\chi(x/2).
\] The function \(g\) has Lipschitz constant at most 5, is supported on \([\delta,2]\) and satisfies \(0\le g(x)\le x w(x)\). Clipping in this way decreases each of the two parts of a difference after its endpoints are fixed. We shall use the unclipped identities for upper bounds and keep the factor \(c_*\) at the limit.

For example, when \(L=3^i2^h\), a residue modulo \(3^i\) and \(h\) initial parities specify one translate of \(L\mathbb Z\). Only the two nonnegative representatives in \([0,2L)\) can contribute to \(g(z/L)/z\). Their total weight is at most \(\log(2)/L\). Neither the particular parities nor the ternary residue enter this bound.

\subsection{F.2. The advances}\label{f.2.-the-advances}

Put \(V=V_*\) or \(V_0\) as in §6.10, \(J=\lceil\log_2 V\rceil\), \(f(z)=\mathbf1_{\{T^t z\ge V\ \forall t\ge0\}}\), \(\bar f=1-p(V)\), \(\lambda=\log_2 3\) and \(\kappa=\frac12\ln(4/3)\). Use \(\mathcal H_j,\mathcal S_j,W_j,R_j\) as in (P1). Thus \(\mathcal H_j(y)\) adds \(3/(3x+1)\) over paths from odd \(x\) with \(j\) odd inputs ending at \(y\), at any date. The restricted sum \(\mathcal S_j\) requires the slope of each nonempty final segment to be below one. The ternary densities \(W_j,R_j\) are given by the same sums with the term \(A_j/(y-C_{j-1})\) replaced by \(A_j=3^j2^{-t_j}\). They have period \(3^j\), \(0\le R_j\le W_j\), and \(W_j\) has mean one. Use \(R_0=W_0=1\), \(\mathcal S_0(y)=\mathcal H_0(y)=3/(3y+1)\) and zero for negative indices. At depth zero the initial-site convention of §6.1 applies.

For shift \(e\) and width \(d\) set \[
 \chi_k(z)=\chi(z/3^k),\quad
 P_k^{(e)}=\frac1d\sum_{j=k-e-d}^{k-e-1}\mathcal H_j,\qquad
 \mathcal F_k^{(e)}
    =\sum_{z\ge1} f(z)P_k^{(e)}(z)(\chi_k(z)-\chi_k(Tz)).
\] Average \(\mathcal F_k^{(jd)}\) with the weights \(w_j\) below, divided by \(w_*=\sum_j w_j\). The indexed weights below are scalars, distinct from the function \(w(x)\) of (F4).

The following choices give the first two ranges of indices. The entry in the last column is the vector \((w_0,w_1,\ldots)\). Entries after its end are zero. A change at an index is made before the advance at that index.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lrrl@{}}
\toprule\noalign{}
\(V\) & \(k\) & \(d\) & Weights \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(V_*\) & 59--139 & 8 & 1000, 550, 243, 90, 27, 6, 1 \\
\(V_*\) & 140--179 & 10 & 1000, 652, 365, 180, 81, 33 \\
\(V_0\) & 44--112 & 8 & 1000, 393, 89, 30, 7 \\
\(V_0\) & 113--179 & 8 & 1000, 650, 385, 205, 90, 36, 13 \\
\end{longtable}
}

At \(140\) for \(V_*\) insert the width-ten vector \((593365,278560,98592,25821,3261,401)\) between the old and new averages. At \(180\) for \(V_0\) insert the width-ten vector \((488641,285834,145544,\allowbreak 59374,16499,4108)\). An inserted average has no advance. Its two changes add to the exact change between the prescribed averages.

Both thresholds use the following list at width 20, starting at the indicated index and ending immediately before the next index or at 679. In the two right columns we give upper bounds in units of \(10^{-12}\). The first is for the sum of advances in that range. The second is for the sum of the two terms at the change into that range, before the error estimate of F.4. The change at 180 is accounted for separately.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rlrr@{}}
\toprule\noalign{}
Start & Weights & Advances & Change \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
180 & 107, 43, 16 & 1011092030 & --- \\
190 & 574693, 281543, 116752, 25107, 1906 & 770981341 & 90556412 \\
199 & 549313, 286896, 125056, 35186, 3550 & 603597323 & 31534026 \\
207 & 523093, 289056, 134640, 45740, 7471 & 601717838 & 32768768 \\
216 & 497543, 288274, 144360, 56596, 13227 & 588347233 & 31329322 \\
226 & 469036, 286216, 154251, 68760, 21737 & 518815079 & 32615539 \\
236 & 443627, 284643, 161317, 79626, 30787 & 461997550 & 26526312 \\
246 & 420531, 281793, 167122, 89971, 40583 & 454256510 & 23048311 \\
257 & 398742, 275926, 173008, 100292, 52032 & 477811644 & 21662289 \\
270 & 379433, 266977, 177492, 110504, 65594 & 636770036 & 19914074 \\
290 & 375269, 262876, 177140, 113803, 70912 & 791369396 & 5466421 \\
320 & 375249, 262876, 177137, 113805, 70932 & 824393777 & 12910 \\
360 & 375229, 262876, 177137, 113805, 70952 & 619475885 & 9586 \\
400 & 375209, 262876, 177137, 113805, 70972 & 506186768 & 7242 \\
450 & 375189, 262876, 177137, 113805, 70992 & 274222544 & 4618 \\
500 & 375156, 262889, 177137, 113805, 71012 & 239382553 & 2596 \\
600 & 329585, 305683, 179894, 113805, 71032 & 110615411 & 772046 \\
679 & 20, 635229, 179894, 113805, 71052 & 1780922 & 4972821 \\
\end{longtable}
}

Let \(K\) be the least \(k\) with \(2\cdot3^k>V\). At \(K-1\) the sum vanishes since \(z\ge V\) implies \(Tz\ge V/2\). For every initial shift \(e+d\le K-1\). Take advances from \(K-1\) through 679 and include the new average minus the old one at each change of weights. This telescopes to the final average at 680. Its comparison with \(c_*\kappa\bar f\) is in F.5.

With \(\epsilon_y=y\bmod 2\), (P2) becomes \[
\begin{split}
 d(\mathcal F_{k+1}^{(e)}-\mathcal F_k^{(e)})
 &=\sum_y f(y)(\mathcal H_{k-e}-\mathcal H_{k-e-d})(y)
    \left[\chi_k(y)-\chi_k((y+\epsilon_y/3)/2)\right]\\
 &\quad-d\!\!\sum_{u<V\le Tu,\ f(Tu)=1}
                 P_k^{(e)}(u)\big[\chi_k(Tu)-\chi_{k+1}(Tu)\big].
\end{split}                                                       \tag{F6}
\] Indeed first change the weights at the old height, then move the height. For the second difference, a site \(x\) has even predecessor \(2x\) and possibly an odd predecessor \(u=(2x-1)/3\). The recursion in §6.1 gives \[
 P_{k+1}^{(e)}(x)=P_{k+1}^{(e)}(2x)
       +\mathbf1_{x\equiv2\bmod3} P_k^{(e)}((2x-1)/3)
\] with the last term absent when there is no odd predecessor. On the even sources the second difference cancels. On the odd sources it combines with the first difference to give the bracket \(\chi_k(y)-\chi_{k+1}(Ty)\). There is an extra subtraction at an odd source with \(f(u)=0,\ f(Tu)=1\), necessarily \(u<V\). This proves (F6).

Replace the first bracket by \(g(y/3^k)\). Mark each path to \(y\) at the unique minimum of \(3^r2^{-t}\), including the initial slope one. This is unique by coprimality. Write \(z\) for the mark. If \(z\ge V\), every state thereafter through \(y\) is at least \(z\), so \(f(z)=f(y)\). With \(h\) remaining steps and \(r_h\) odd inputs replace \(y/3^k\) by \(z/(3^{k-r_h}2^h)\). For \(z<V\), restrict to \(f(y)=1\) and take the last exit \(u<V\le Tu\) before or at \(y\). Thus \(f(Tu)=1\). Write \(r\) for the number of odd inputs before \(u\), \(h\ge1\) for the remaining length including the exit and \(\sigma=e,e+d\) for the two signs. The replacement for \(y/3^k\) is then \[
                    \frac{Tu}{3^{r+\sigma+1}2^{h-1}}.            \tag{F7}
\] It uses the actual value of \(Tu\). The errors in both replacements are bounded in F.3.

Fix the path to \(u\). For any \(h\) with nonzero \(g\) in (F7), using \(Tu<3V/2\) gives \(h+\lambda(r+\sigma)<J+14\). Thus \(k=r+\sigma+r_h<J+14\), where \(r_h\) now counts from \(u\). If \(k<K-1\), we would have \(y/3^k\ge6\), while its ratio to (F7) is at most \(\exp(680/(3V))\), by the odd-step correction on states above \(V\). This contradicts the upper endpoint 2 of the support.

Conversely these extensions do not move the minimum beyond \(u\). If the slope from \(u\) first fell below one at \(t\le h\), with \(j\) ones, its additive part would be at most \(j/3\). Each odd step has prefix slope at least \(3/2\) just after it and its \(1/2\) is multiplied by at most \(2/3\) thereafter. For \(1\le t\le J+14,\ 3^j<2^t\), the integer check \[
             3(2^t-3^j)V>2j2^t
\] then gives \(T^t u<u\) since \(u\ge V/2\). This contradicts \(f(Tu)=1\). The mark on the past has value at most \(u\) by the slope from that mark to \(u\), hence is below \(V\).

Summing \(g\) in (F7) over \(h\ge1\) leaves \(\chi_{r+\sigma+1}(Tu)\). The difference of the two signs is \(\sum_{k=r+e+1}^{r+e+d}(\chi_k(Tu)-\chi_{k+1}(Tu))\). After summing the paths to \(u\), including \(r=0\), this cancels the second line of (F6) exactly. Its terms outside the initial range vanish by the constant portions of \(\chi\). All these sums use the convergent inverse weights of (P1) at finitely many heights.

The calculation at the last exit uses only the first width and its vector, since \(J+14<S\) in both cases. This is also why a change of weights cannot introduce a new last-exit term. The lower endpoint \(K-1\) is included even though the crossing sum at that endpoint vanishes.

\subsection{F.3. One test for all the arrival times at a given depth}\label{f.3.-one-test-for-all-the-arrival-times-at-a-given-depth}

Let \(\epsilon_h(z)\) be the first \(h\) parities of \(z\) and \(r_h\) their sum. Set \(i=k-r_h\), \(L=3^i2^h\). Let \(\mathcal U_h\) consist of the words of length \(h\) with \(3^{r_t}>2^t\) at every positive prefix, including the empty word when \(h=0\). Fix a word \(\epsilon\in\mathcal U_h\). Together with \(u\bmod3^i\) it specifies one class modulo \(L\), with representative \(\theta L\) in \([0,L)\). Indeed the parity code is a bijection on the binary classes, by lifting through one bit at a time. Put \[
 \begin{split}
 \Xi_i(u)&=\sum_j w_j(R_{i-dj}(u)-R_{i-d(j+1)}(u)),\\
 Q_\epsilon(u)&=\sum_{a=0,1}\frac{g(a+\theta)}{(a+\theta)\ln2}
                                f((a+\theta)L).
 \end{split}
\] Set the contribution at zero to zero. Thus \(0\le Q_\epsilon\le1\) by (F4). The remaining contribution in (F6), divided by the width and averaged over shifts, is, up to the errors below, \[
 \frac{\ln2}{d w_*}
        \sum_{i,h,\epsilon:\ k=i+r_h}
                     2^{-h}\langle\Xi_i Q_\epsilon\rangle ,        \tag{F8}
\] where brackets average on the \(3^i\) classes. Indeed the restricted past weight at \(z\) can be replaced by \(R_{i-\sigma}(z)/z\). The remaining word is precisely the part after the unique minimum. If the past has length zero, \(h>0\) because \(k>\sigma\) for a nonzero term with \(z\ge V\), and the word starts with a one. Thus no even initial site enters through the zero convention.

Here are explicit allowances for all advances. We use \(k\ge44\), \(3^{680}<2^{1080}\), and \(2\cdot3^{44}<2^{71}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The first bracket replacement costs at most \(1/(2\cdot3^k)\) per path by the Lipschitz estimate. It can differ only on \(\delta3^k\le y\le2\cdot3^k\) for \(y\ge V\). For \(j\le k\), \(C_{j-1}<(3/2)^j\) implies \(\mathcal H_j(y)\le2W_j(y)/y\) there, since \(\delta2^k>2\). Sum on two complete periods of length \(3^k\) and use both signs. This costs at most \(4/V\) per advance.
\item
  Omitting the remaining additive corrections in each argument of \(g\) changes its input by a factor at most \(\exp(2k/(3V))\) by multiplying the odd-step factors \(1+1/(3y')\) at states \(y'\ge V/2\). The smaller argument is at most 2 when either term is nonzero. The error in \(g\) is at most \(20k/V\). The observations \(y\) lie in \([\delta3^k,3\cdot3^k]\), so their weight is at most \(6/\delta\) per sign.
\item
  In the restricted past \(C_{j-1}\le j/3\), whence \(|\mathcal S_j(z)-R_j(z)/z|\le(j+1)R_j(z)/z^2\) at \(z\ge V\), also for \(j=0\). For a fixed \(i,h,\epsilon\), the sum of \(R_j(z)/z\) on \(\delta L\le z<2L\) in the given binary word is at most \(2\cdot2^{-h}/\delta\) by the two representatives of each ternary class. Each such word gives only one \(k\). There are at most \(2^h\) words and \(h\le1080\).
\end{enumerate}

Taking convex combinations of the shift estimates, the total error on advances, plus \(2^{-60}\) reserved for F.5, is at most \[
 \frac{4\cdot680+2\cdot680\cdot6\delta^{-1}\cdot20\cdot680
       +2\cdot680\cdot1081\cdot2\delta^{-1}\cdot681}{V}
                          +2^{-60}<2^{-20}.                     \tag{F9}
\] The last inequality holds already at \(J=71\).

Let \(P(h,r)\) count the words of \(\mathcal U_h\) with \(r\) odd inputs. Start with \(P(0,0)=1\), take all missing entries as zero and set \[
 P(h,r)=\mathbf1_{2^h<3^r}\big(P(h-1,r)+P(h-1,r-1)\big)
 \quad(h\ge1),\qquad M_r=\sum_{h\ge0}2^{-h}P(h,r).
\] This is a finite sum for every \(r\). For a range \(I\) of advances with a fixed vector, group (F8) at each \(i\) by \(k=i+r\in I\). Every \(Q_\epsilon\) with \(2L\le V\) vanishes. Otherwise its coefficient before the factor \(\ln2/(dw_*)\) is \(2^{-h}\). For \(k\ge S\) even the smallest \(L\) exceeds \(V\), since \(3^i2^h\ge2^k\). Hence the mass for each pair \(i,k\) is \(M_{k-i}\). In particular the comparison over \(k\ge180\) is common to the two thresholds. For \(k<S\) we can further reduce some of the masses, as in Appendix G.

Write \(m_i\) for the resulting total mass over \(I\), and \(Q_i\) for the mean of the tests with these masses, dropping zero terms. It suffices to prove upper bounds \(B_i\) for \(\langle\Xi_i Q_i\rangle\). The contribution of the whole range is bounded by \[
             \frac{\log2}{d w_*}\sum_i m_i B_i .                   \tag{F10}
\] The weight on the observations in this formula is the count of \emph{original} words with the indicated lengths. In particular, pooling their tests must preserve multiplicities.

\subsubsection{Partial sums for the first two ranges}\label{partial-sums-for-the-first-two-ranges}

The first range is \(K-1\le k<S\) and the second is \(S\le k<180\). We group (F10) by inverse depth \(i\) \textbf{after} pooling the arrival times within each range. The entries below are upper bounds in units of \(10^{-15}\). A row includes only depths \(i\le k\) in its range. In particular the first range for \(V_0\) stops at \(i=112\).

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Depth \(i\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_*\), first
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_*\), second
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_0\), first
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(V_0\), second
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0--19 & 2,522,892,512,040 & 11,970,092,338 & 8,840,502,257,601 & 75,488,253,591 \\
20--39 & 3,698,819,027,561 & 18,891,687,704 & 14,921,355,708,017 & 116,905,407,254 \\
40--59 & 6,150,266,312,282 & 28,042,915,409 & 36,325,669,573,428 & 165,021,083,139 \\
60--79 & 16,553,899,812,555 & 36,700,768,077 & 26,065,558,835,822 & 253,801,570,806 \\
80--99 & 13,113,239,336,908 & 68,983,660,752 & 13,028,094,414,720 & 632,916,581,882 \\
100--119 & 7,687,828,019,835 & 191,452,483,294 & 4,145,066,660,255 & 3,851,726,847,596 \\
120--139 & 4,126,758,541,028 & 1,018,585,863,909 & 0 & 4,925,407,568,724 \\
140--159 & 0 & 3,228,443,969,606 & 0 & 3,319,953,220,860 \\
160--179 & 0 & 1,843,944,687,187 & 0 & 1,922,403,111,031 \\
Sum & 53,853,703,562,209 & 6,447,016,128,276 & 103,326,247,449,843 & 15,263,623,644,883 \\
\end{longtable}
}

For each column take \(d,w_*\) from F.2. Write \(a_i=2^{320}m_i\) with the edge adjustment (G1) in the first range, and let \(b_i\) be the integer upper price for \(2^{78}B_i\). For a group \(D\) of depths the entry is \[
 \left\lceil
 \frac{10^{15}\cdot 693148}{10^6\,d\,w_*\,2^{398}}
 \sum_{i\in D} a_i b_i
 \right\rceil .
\] Here \(0.693148>\ln 2\). The first prices are the final per-depth values in \hyperref[resource9]{the nested calculation}. The second prices are the factors multiplying the masses in \hyperref[resource10]{the intermediate calculation}. Dividing each column sum by \(1000\) and rounding up gives, in order, \(53\,853\,703\,563\), \(6\,447\,016\,129\), \(103\,326\,247\,450\) and \(15\,263\,623\,645\). These are also the four integers obtained by rounding once at \(10^{-12}\) in §6.10.

\subsection{F.4. Changing the width and weights}\label{f.4.-changing-the-width-and-weights}

At a change let \(S'\) denote its index. In this subsection only, write \(S\) for \(S'\). Take \(d\) equal to the greatest common divisor of the two widths. To express an average of width \(md\) in width \(d\), repeat each weight \(m\) times before normalizing. For the two resulting probability vectors \(u_j,v_j\) in order, put \(\theta_j=\sum_{l>j}(v_l-u_l)\). All the \(\theta_j\) are nonnegative by integer comparison of the vectors in F.2. Indeed one can multiply by the product of the two sums before comparing. There are 20 changes for each threshold, including the insertion. By summation of successive differences the change is \(\sum_j\theta_j(\mathcal F_S^{((j+1)d)}-\mathcal F_S^{(jd)})\). Put \(\Phi_i=\sum_j\theta_j(R_{i-dj}-R_{i-d(j+1)})\) and \(s=S-i,\ g_0=\min(s,d)\). For each \(0\le i<S\), set \[
 W_i^*(z)=\sum_{\substack{h:\ \epsilon_h(z)\in\mathcal U_h\\
                             s-g_0\le r_h<s}}
     \left[\chi\left(\frac{z3^{r_h}}{2^h3^S}\right)
            -\chi\left(\frac{z3^{r_{h+1}}}{2^{h+1}3^S}\right)\right],
 \qquad
 A_i(u)=3^i\!\!\sum_{z\equiv u\bmod3^i,\ z>0}\frac{f(z)W_i^*(z)}z .
\] The change contributes \(-d^{-1}\sum_{i<S}\langle\Phi_i A_i\rangle\) up to the error below. This follows by marking at the least slope in the two averages, writing \(i=S-t-r_h\) for \(1\le t\le d\). Indeed for the observation reached after \(h\) steps from the mark, the past depth in the two terms is \(i-(j+1)d\) and \(i-jd\), respectively. The slope relative to the mark stays above one through \(h\), so the allowed \(h\) are exactly those in \(W_i^*\). The next step determines the second endpoint of the crossing. Summing over \(t\) removes it since \(t=S-i-r_h\) is unique. In particular the overall sign at a change is negative.

To check the replacements, the linear part at either endpoint has slope \(a\) with additive remainder at most \(a S/3\). Indeed each odd contribution relative to the slope is the reciprocal of three times the slope immediately before that input, which is at least one. If an endpoint can change upon replacing the actual iterate by the linear part, or either crossing can be nonzero, one of the two arguments is at least \(\delta\). The slopes are at most both \((3/2)^S\) and \(3^{S-i}\). Hence \(z\ge Z=\delta\max(2^S,3^i)/4>V\). In particular the mark itself is high. The difference at an endpoint is at most \(S/z\) by the Lipschitz bound, using that the smaller argument is at most one whenever the two values differ. Including the weight replacement costs at most \(10(S+1)R_j(z)/z^2\) for past length \(j\le i\). For a given \(i,h,t\) in the average, sum over all \(z\) using \[
 \sum_{z\ge Z}\frac{R_j(z)}{z^2}
     \le Z^{-1}+3^j Z^{-2}\le (1+4/\delta)/Z .
\] This follows by grouping successive complete periods starting at \(\lceil Z\rceil\). The constraint \(t=S-i-r_h\) varies with \(z\), so one may sum this bound for all \(d\) possibilities before dividing by \(d\). At most 42 old and new averages, each with coefficients summing to one, therefore cost at most \[
  42\cdot680\cdot1081\cdot6810(1+4/\delta)\,4\delta^{-1}2^{-113}
  < 10^{-12}.
\] We allow two units of \(10^{-12}\) for \(V_*\) and three for \(V_0\). The other bounds on changes below include their own upward rounding.

If any dates are active they form an interval \([a,b)\). Their contributions telescope before estimation. Clipping by \(\chi\) decreases both positive and negative parts of this endpoint difference relative to \(F\). For a negative endpoint difference, the prefix test cannot have failed at \(b\). Thus \(r_b=s,\ r_a=s-g_0\), the last bit is one and \(2^v<3^{g_0}\) for \(v=b-a\). Indeed, if the prefix condition first fails at \(b\), its slope is less than the slope at \(a\). Otherwise the number of odd steps must reach \(s\) for the first time at \(b\). On the grid with fixed word through \(b\) and fixed residue modulo \(3^i\), the negative part computed with \(F\) instead of \(\chi\) and with the label removed is exactly \(2^{-b}I(1,r,\theta)\), where \(r=3^{g_0}/2^v\). This follows by substituting \(z=2^b3^i(j+\theta)\) at the two endpoints. We next describe a pointwise upper bound \(a_s\) for the sum of this negative part at each residue.

\subsubsection{Real endpoints}\label{real-endpoints}

Let \(r>1\) be as above and put \(N=\lceil r-\theta\rceil\). For \(0\le\theta\le1\), telescoping gives \[
 I(1,r,\theta)=H(N-1+\theta)-
                      \frac1r\sum_{j=0}^{N-1}H((j+\theta)/r).
\] The formula is continuous at \(\theta=\{r\}\), since \(H(1)=1\). On any open piece its derivative is \[
 \sum_{a\ge1}\sum_{j=0}^{N-1}
      \left((aN+j+\theta)^{-2}-(ar+j+\theta)^{-2}\right).
\] This follows by dividing the uniformly convergent series for the first derivative into blocks of length \(N\). The sign is negative before \(\{r\}\) and positive afterwards. On any closed subinterval we may therefore take the larger endpoint value. In particular the global maximum is the common value at 0 and 1, \[
                  \sum_{j=1}^{\lfloor r\rfloor}
                      \left(\frac1j-\frac{H(j/r)}r\right).
\]

\subsubsection{Counting the permitted prefixes}\label{counting-the-permitted-prefixes}

Set \(p=s-g_0\), \(l(j)=\lfloor\log_2 3^j\rfloor\). The first \(p\) odd inputs end at \(a\), with \(P(a-1,p-1)\) choices when \(p>0\), and one empty choice at \(a=0\) when \(p=0\). Count the next \(v-1\) positions with \(g_0-1\) ones by Pascal addition from \((0,0)\), deleting a partial word with \(j\) ones in \(t\) places if \(a+t>l(p+j)\). The last bit is one. The inequalities need only be tested at positive dates. If \(a+l(g_0)-g_0\le l(p)\), one may take the binomial count, since \(t-j\le v-g_0\) and \(l(p+j)\ge l(p)+j\). Multiply by the number of choices through \(a\) and \(2^{-a-v}I(1,r,0)\). Summing over \(a\le l(p)\) and \(g_0\le v\le l(g_0)\) gives one admissible \(a_s\). Dropping any prefix tests and rounding \(r\) up to the next integer gives another by (F3).

\subsubsection{One translation for all the words}\label{one-translation-for-all-the-words}

For \(s\le12\), \(B=l(s)\le19\). Fix the ternary residue \(0\le u<3^i\) and the binary residue \(x\bmod2^b\) for one of the allowed words. In \(z=u+3^i h\) the offset in the preceding grid sum is \[
 \theta=\frac{((3^{-i}x+\ell)\bmod2^b)+u/3^i}{2^b},\qquad
                         \ell=-3^{-i}u\bmod2^B .
\] Every word uses a reduction of the same \(\ell\). Divide \([0,1]\) into \(\min(2^b,256)\) equal bins. The integer numerator before adding \(u/3^i\) determines the bin. Use the larger endpoint bound in that bin. For each \(\ell\) sum over words with their factors \(2^{-b}\), and then take the maximum over \(\ell\). Allowing all shifts enlarges the bound. Use the smaller of the available upper bounds.

For the global maximum calculation one can bound \(H(x)\) below by its first 256 terms plus \(x/(257+x)\) and round down at \(10^{-15}\). For the bins, after \(M=64\) terms use \[
 \frac{2x}{2(M+1)+x}\le
 \sum_{j>M}\frac{x}{j(j+x)}\le\frac{x}{M}.
\] For the lower bound integrate the decreasing summand from \(M+1\) and use \(\log(1+t)\ge 2t/(2+t)\). Integrating from \(M\) gives the upper bound. The computation rounds outwards at \(2^{-34}\) and uses upper bin costs at \(2^{-26}\). The zero grid point contributes zero.

\subsubsection{Restoring the sign}\label{restoring-the-sign}

For the signed sum \textbf{before clipping and before multiplying by \(f\)}, split each word of length \(h\) with \(r_h=s-t\) by the parity at date \(h\). The two grids have step \(2^{h+1}3^i\). Their offsets differ by one half modulo one. With \(n=3^t\), the contribution at each residue is exactly \[
  2^{-h-1}\big(I(n/2,n,\theta_0)-I(n/3,n/2,\theta_1)\big)
                       =2^{-h}\kappa
\] by (F5). Thus, with \(b_s=\kappa\sum_{t=1}^{g_0}M_{s-t}\), the positive part before clipping is at most \(a_s+b_s\). It follows that \(-a_s\le A_i(u)\le a_s+b_s\) after clipping. Let \(P_i^+\) bound the mean positive part of \(\Phi_i\) and let \(D_i\) bound \((-\langle\Phi_i\rangle)_+\). On writing \(A_i=-a_s+(2a_s+b_s)U_i\), \(0\le U_i\le1\), use \(-\langle\Phi_i U_i\rangle\le P_i^+-\langle\Phi_i\rangle\). Thus an upper bound for the contribution at this change is \[
   \frac1d\sum_{i<S}\big((2a_s+b_s)P_i^++(a_s+b_s)D_i\big).        \tag{F11}
\] The same bound holds if \(P_i^+\) is an upper bound on the integral against every test in \([0,1]\). Appendix H supplies these bounds. The two sums in (F11), rounded upwards separately in units of \(10^{-12}\), for the first three changes are as follows.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
\(V\) & Index & \(d\) & First term & Second term \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(V_*\) & 140 & 2 & 105680915 & 394932 \\
\(V_*\) & 140 & 10 & 418874322 & 2706236 \\
\(V_*\) & 180 & 10 & 148466144 & 223751 \\
\(V_0\) & 113 & 8 & 929721530 & 12726399 \\
\(V_0\) & 180 & 2 & 37560622 & 32322 \\
\(V_0\) & 180 & 10 & 229363971 & 326140 \\
\end{longtable}
}

\subsection{F.5. From the last finite average to the limiting density}\label{f.5.-from-the-last-finite-average-to-the-limiting-density}

Apply the proof of (P13) with the widths specified below from \(k_0=680-e\) and observe the height \(X=3^{k+e}\) on the advance at \(k\). The limit is \(c_*\kappa\bar f\). Indeed \(\chi\) is an integral of threshold indicators on \([\delta,1]\) of total mass \(c_*\). The period bound for replacing the inverse law by a fixed-depth one in (P13) has only a constant factor depending on \(\delta\). For fixed depth apply the residue density statement in §4.2 of the manuscript to each threshold. The crossing intervals scale with the threshold and the two logarithms are unchanged. The same period bound gives domination for the integral.

Write \(q=3^k,\ n=X/q\). The advance cost per unit of half first norm is \(\ln2\) by (F3) with \(a=n,b=2n\), bounding the two signs separately using nonnegative weights. For a change of width at \(Y=nq\), the positive and negative crossings are on different parities. Replacing \(Ty\) by the homogeneous value, their absolute coefficients per residue are bounded in sum by \[
           \tfrac12 I(n/2,n,\theta_0)
                     +\tfrac12 I(n/3,n/2,\theta_1).
\] For \(n=1\) the even part is at most \(\ln2\) by (F4), and the odd part at most \(3/2\) by \(F(x)\le x\) and its one possible nonzero term. For a multiple of 3 the bound is at most \[
             \tfrac12\ln(3\lceil n/2\rceil/\lfloor n/2\rfloor)
\] by (F3). Use \(b_0=2.20,\ b_1=0.90\) when \(e=0\), and \(b_0=b_1=0.55\) otherwise, at the first width change and later ones respectively. The later ones use \(n=3^{e+1}\). The half first norm comparison in (P13) is unchanged, so the fee is \[
 b_0(d_{k_0}-20)\frac{\mathcal V_{k_0}}{d_{k_0}}
  +\sum_{k\ge k_0}\left(\ln2+b_1(d_{k+1}-d_k)\right)
                           \frac{\mathcal V_k}{d_k}.             \tag{F12}
\] The replacement errors here are negligible in (F9). For \(k\ge600\) on the union of active ranges \(y\ge\delta X/2,\ y\le6X\) and \(j\le k\) for the inverse histories, the relative denominator error is bounded by \(4\delta^{-1}2^{-k}\) using (P1). The changes from \(Ty\) to its homogeneous part cost at most \(3/X\) in the bracket. The sum of \(W_j(y)/y\) over these ranges is at most \(12/\delta\) by complete periods. Even \(10^4\delta^{-2}\sum_{k\ge600}2^{-k}<2^{-100}\) covers all changes and advances for a given shift.

For \(e>0\) the first ratio has \(n=3^e\). Subsequently \(n=3^{e+1}\). These give the value \(0.55\) above since \(e\ge20\). Here and below \(e\) takes the five values \(0,20,40,60,80\).

The bounds on \(\mathcal V_k\), the choices of widths and the infinite remainder are specified in Appendix H. The five upper bounds for (F12) in units of \(10^{-15}\), in order, are \[
 1098917992745,\quad1068630035744,\quad1106268123573,\quad
 1149985815494,\quad1202235240834 .
\] Their average with the weights at 679, rounded up in units of \(10^{-12}\), is \(1094153120\). Combining (F9), (F10), (F11) and (F12) gives the decomposition used in §6.10.

\clearpage

\section{Appendix G. Arrival times and binary continuations}\label{appendix-g.-arrival-times-and-binary-continuations}

The problem in \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{Appendix F}, equation (F10), is to bound a signed sum \(\langle\Xi_i Q_i\rangle\). This appendix gives three inputs to \hyperref[appendix-h.-bounds-for-the-inverse-paths]{Appendix H} for the advances at \(K-1\le k<S\).

\begin{itemize}
\tightlist
\item
  We compute the mass \(m_i\), keeping the number of words leading to each test.
\item
  For a given number of ternary digits we bound the average of \(Q_i\) in \textbf{each} such class.
\item
  We bound its mean and variance under the probability used for Cauchy--Schwarz in (P8).
\end{itemize}

The same bounds hold after an arbitrary further pointwise decrease of the nonnegative tests. This last assertion about the variance will require a separate argument in G.5. At \(k\ge S\) we use the mass in F.3, the trivial bound one on the class averages and mean, and \(1/4\) on the variance.

\subsection{G.1. The first possible date}\label{g.1.-the-first-possible-date}

At depth \(i\) and time \(h\) put \(L=3^i2^h\). We use the word counts \(P(h,r)\) in F.3 with \(k=i+r\). If \(2L\le V\), both sites of the word are strictly below \(V\). In particular every word with \(k<K\) vanishes, since \(L\le3^k\). At \(k\ge K\) the earliest possible date on height grounds is \[
                  h_0=\max(0,\lfloor\log_2(V/3^i)\rfloor).
\] At that date, if \(L<V\), the first position vanishes. In the second position \(z=(1+\theta)L\) one needs \(\theta\ge x=(V-L)/L\). By (F4) the total normalized weight is then at most \(1-w(x)/\log2\). We use its upper bound \[
 a=2^{-20}\left\lceil2^{20}\left(
  1-\frac{1}{0.693148}\sum_{\substack{1\le j<201\\j\ {\rm odd}}}
                      \frac{x}{j(j+x)}\right)\right\rceil .          \tag{G1}
\] Otherwise take \(a=1\), in particular when \(L=V\). Multiply the mass of this word by \(a>0\) and divide its test by \(a\), so the new test is still in \([0,1]\) and the product is unchanged. Any upper bound \(c\) on a conditional mean before normalization becomes \(\min(1,c/a)\). This applies \textbf{after} taking the best bound for the original test.

For fixed \(i,k\), sum \(2^{-h}P(h,k-i)\) over \(h\ge h_0\). Keep the adjusted first date separate if \(a<1\). The resulting list, indexed below by \(l\), has masses \(m_{il}\) and tests \(Q_{il}\), where a test can itself be an average over words. Thus \(m_i=\sum_l m_{il}\) and \(m_i Q_i=\sum_l m_{il}Q_{il}\). The masses are stored exactly in units of \(2^{-320}\), since \(k<140\), \(h\le\lambda(k-i)\) and (G1) uses only twenty further bits. Zero terms are omitted.

\subsection{G.2. A bound for any offset of an arithmetic progression}\label{g.2.-a-bound-for-any-offset-of-an-arithmetic-progression}

Write \(j_t(x)\) for the number of odd inputs before time \(t\) starting at \(x\). Put \[
 G_B(x)=\max_{0\le t\le B}\frac{2^t}{3^{j_t(x)}}.
\] This depends only on \(x\bmod2^B\). A trajectory avoiding \([1,V)\) satisfies \[
 \frac{2^t}{3^{j_t(z)}}\le
        \frac zV\prod_{\substack{0\le h<t\\T^h z\ {\rm odd}}}
        \left(1+\frac1{3T^h z}\right)
 \le \frac zV(1+2^{-58})\qquad(0\le t\le2048).                    \tag{G2}
\] Indeed \(2048(2^{58}+1)<3V\) and \(\exp(x)\le(1-x)^{-1}\) for \(0\le x<1\). We only use this implication. A trajectory passing the tests can still enter later.

Fix \(s\) low ternary digits of the residue in (F8), put \(d'=i-s\) and \(q=3^{d'}\). We write \(d'\) here for the number of digits still free, to distinguish it from the averaging width \(d\) in Appendix F. Fix the first \(h\) parities, with \(k-i\) odd inputs. In either position the \(q\) sites in the class are consecutive terms of a progression with step \(2^h3^s\). After \(h\) steps the step is \(3^{k-d'}\), since the additive parts agree. For a group of positions with \(z/L\le b/R\), the necessary condition on each further prefix is \[
              2^t\le c\,3^j,\qquad
              c=\frac{b\,3^k(2^{58}+1)}{R\,V\,2^{58}},            \tag{G3}
\] where \(j\) counts odd inputs in that prefix only.

Consider \(2^w\) consecutive terms of any odd-step progression and the restriction (G3). Counting through \(w\) steps gives the row sum at \(w\) in \[
 D(0,0)=\mathbf1_{c\ge1},\qquad
 D(t,j)=\mathbf1_{2^t\le c3^j}
                     (D(t-1,j)+D(t-1,j-1)).
\] The parity bijection proves the count, including at equality.

We can use additional steps without supposing the next bits are free. For \(w\ge10\), leave ten bits unexposed and set \(v=w-10\). Every allowed prefix of length \(v\) fixes one index modulo \(2^v\), hence exactly 1024 consecutive indices in that subprogression. With \(j\) odd inputs exposed and original step \(3^{k-d'}\), the step after the prefix is \(3^D\) with \(D=k-d'+j\). In particular there is no remaining factor \(2^{-v}\) in the step. The price in counts for those 1024 indices is at most \[
 M_{D,B}(A)=\max_y
    \sum_{l=0}^{1023}\mathbf1_{\{G_B(y+3^D l)\le A\}},
       \qquad A=c\,3^j/2^v.                                       \tag{G4}
\] The maximum may be taken modulo \(2^B\). This bounds all offsets of the \emph{same} progression. Take the least of the available (G4) and the ordinary ten-bit count. Multiply by \(D(v,j)\) and sum over \(j\). A prefix for which the extra test is omitted uses the ordinary count.

The calculation uses \(B=28\) at \(30\le D\le83\) and \(B=31\) at \(33\le D\le62\). Order the breakpoints \(2^t/3^j\ge1\) with \(0\le j\le t\le B\), starting at rank zero. A query uses the greatest breakpoint at most \(A\), and gives zero if \(A<1\). For \(B=31\) only the first 192 breakpoints are used. Above this range we may use the 28-step bound, looking up its own breakpoint. All 28-step breakpoints occur in the longer list.

\textbf{Finite maximum.} The list \(3^D l\bmod2^B\), \(0\le l<2^B\), visits each residue once. Evaluate \(G_B\) along this list and keep the cumulative counts of ranks in a sliding cyclic window of length 1024. Every offset occurs, including windows that cross the end of the list. A rank at least 192 in the longer scan contributes zero to each queried count. To compute the ranks by parts, write \(l=b+2^p t\), \(0\le b<2^p\). If the low input \(x=b3^D\bmod2^p\) gives \(j\) odd inputs through \(p\) steps, the next block starts at \[
 T^p x+3^j\left(\lfloor b3^D/2^p\rfloor+t3^D\right)
               \pmod{2^{B-p}}.
\] The new maximum is the larger of the first block's maximum and the next block's maximum multiplied by \(2^p/3^j\). This proves the split rule, which can be iterated. A second scan reverses the offset order. Reversing the step reverses each window up to translation. We compare every rank at every retained exponent.

If \(n\) consecutive sites must be covered, use the binary expansion of \(n\). For each bit \(r\), beginning at zero, add the \(2^r\) bound if that bit is present. Before advancing to the next bit, one may replace the accumulated bound by the smaller of itself and the \(2^{r+1}\) bound. Indeed that larger interval can cover the whole low remainder. The bound works at arbitrary offsets, so a later complete block can be appended in either case.

\subsection{G.3. Two bounds on a class average}\label{g.3.-two-bounds-on-a-class-average}

\textbf{Intervals of positions.} First use \(R=128\) bins. For \(V_*\) use \(60\le k\le98\), for \(V_0\) use \(45\le k\le71\), and in both cases \(3\le d'\le\min(k-1,95)\). Elsewhere a missing bound is one. The test through 31 steps in G.2 can be used for the last fifteen widths through \(\lfloor\log_2 q\rfloor+6\), where \(w\ge10\). The total length, including the known word, is at most \(\lambda(k-i)+\lambda d'+27\le\lambda k+27\). The integer check \(3^k2^{27}<V^2\) holds throughout. The condition (G2) therefore covers the whole test. At \(V_0\) we also allow the same computation with \(R=128,256\) and the shorter scan only.

For position zero set \(x=1-\theta\in(0,1]\), and for position one set \(x=\theta\in[0,1)\), where \(\theta\) is as in (F8). The upper weights on the two positions are \[
       B_0(x)=w(1-x)/\log2,\qquad B_1(x)=1-w(x)/\log2 .
\] Both decrease. Use bins closed on the right for the first position and on the left for the second. Bins \(u,\ldots,v-1\) contain at most \(\lceil q(v-u)/R\rceil\) consecutive sites. Use \(b=R-u\) or \(b=R+v\), respectively, in (G3). In the first case read the progression in reverse order. Its set of sites can equally be read forwards.

To bound the number of survivors in a prefix of bins, minimize over its partitions into consecutive intervals, adding their count bounds. One may always use the full site count. Replace each prefix bound by the least bound for it or a longer prefix. The resulting integers \(C_v\) are nondecreasing, \(C_0=0\). We have \(a_u=C_{u+1}-C_u\le\lceil q/R\rceil\), by appending one bin if the bound at \(u\) comes from that prefix itself. Otherwise the increment is zero.

Charge \(a_u\) sites in bin \(u\) at the positions \(u/R+j/q,\ 0\le j<a_u\). A real survivor of rank \(n\) in order of increasing \(x\) cannot be in a bin before its assigned bin. If it is in the assigned bin, it has at least \(n-1-C_u\) predecessors there. Spacing gives the same lower bound on its position. This argument works before rounding the weights. Given \(h_u\ge B_a(u/R)\), \(0\le s_u\le\inf(-B'_a)\) on the bin, the charge in that bin is at most \[
                    a_u h_u-\frac{s_u a_u(a_u-1)}{2q}.
\] Sum over both positions, divide by \(q\) and round up on the \(2^{-28}\) grid, capping at one.

The arithmetic uses \(0.693147<\log2<0.693148\), for example by the first ten terms of \(2\operatorname{arctanh}(1/3)\) with the remaining terms bounded by a geometric series. For the 28-step calculation use the ten-term sum itself as the lower bound. This calculation may use the trivial bound one when \(3^k\ge RV2^{19+\lfloor\log_2 q\rfloor}\). After \(M\) odd denominators in (F4), the tail is between \(x/(2(2M+2))\) and \(x/(2(2M-1))\) by integral comparison. The derivative tail is at least \(1/(2(2M+2))\). Use \(M=1024\) and round the summands outwards at \(2^{-40}\). For the slope magnitude take \(w'(1-u/R)/\log2\) or \(w'((u+1)/R)/\log2\), respectively, using concavity.

\textbf{A common offset for both positions.} Return to the original coordinate \(\theta=(r+\xi)/q\), \(0\le r<q,\ 0\le\xi<1\). After the prescribed \(h\) steps the two progressions are \[
        Y+3^{k-d'}r,\qquad Y+3^{k-d'}r+3^k .                      \tag{G5}
\] There is one \(Y\) for the entire sum. For a subinterval of values of \(\xi\), write \([l_r,u_r]\) for the resulting closed range of \((r+\xi)/q\). Check \(G_B\) at the two arguments of (G5), using (G3) with \(b/R=u_r\) and \(1+u_r\). Charge zero if neither passes, one if both pass, and otherwise \(w(u_r)/\log2\) for the first alone or \(1-w(l_r)/\log2\) for the second alone. Sum before maximizing over \(Y\bmod2^B\) and the subinterval. Dividing by \(q\) gives another upper bound. The finite values of \(G_B\) follow from \(G_0=1\) and \[
 G_{B+1}(x)=\max(1,2G_B(Tx)/3^{x\bmod2}).
\]

When \(\xi\) ranges over all of \([0,1)\), let \(F_j(Y)\) be an upper sum at \(d'=j\), before division and maximization. We may use \(F_{j+1}(Y)=\sum_{a=0}^2 F_j(Y+a3^{k-j-1})\). Indeed the residue \(3r+a\) has the new phase \((a+\xi)/3\). Here are the parameters. A phase split into three equal parts is used only in the indicated direct computations.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1875}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(B\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(k\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Direct \(d'\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Three parts
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Start and end of recurrence
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
22 & \(K,\ldots,K+11\) & 0 to 4 & 0 to 2 & 4 to 15 \\
24 & \(K,\ldots,K+7\) & 0 to 3 & none & 3 to 10 \\
\end{longtable}
}

Use \(M=96\) in the series above, with upper charges at \(2^{-24}\) and the final bounds rounded upwards at \(2^{-28}\). The common offset need not be known in order to use the maximum.

At each \(k,d'\) take the minimum of the available bounds, using one for a missing entry. A bound with fewer digits free holds on average when more digits are free, by partitioning the larger class. Thus the minimum over \(0\le j\le d'\) is again a bound. Apply (G1) if necessary. Denote the resulting bounds by \(c_l(d')\). Taking the mean with weights \(m_{il}/m_i\) gives an input for tests measurable at depth \(i-d'\) in Appendix H. When we omit the class bounds we use one at every depth.

\subsection{G.4. Seven successive ternary restrictions}\label{g.4.-seven-successive-ternary-restrictions}

Write \(\Omega\) for the probability of §6.5. Its density on the units relative to uniform sampling of units is \(d_v=1458H(v)/600619\), where \(H\) is the integer function of §6.6 with parameters \(14,7\). The use of \(H\) here is distinct from the harmonic function of F.1. There are 1458 unit leaves \(v\bmod3^7\). Write \(D_0(v)\) for the integer upward rounding of \(Q/d_v\) with \(Q=2^{78}\), as in the calculation of §6. Let \[
   w_v=\left\lfloor\frac{2^{32}Q}{D_0(v)}\right\rfloor,\quad
   D_*=1458\cdot2^{32}.
\] Integer comparisons give \(w_v\le 2^{32}d_v\) and \(D_*-\sum_v w_v=791\).

At \(i\ge7\) suppose a nonnegative test has conditional mean at most \(c_s\) on every unit class of depth \(s=1,\ldots,7\). The conditional means are with respect to the \textbf{uniform} distribution in each class. For instance, use \(c_s=c_l(i-s)\) after the minima in G.3. With \(z_v\) the conditional mean at the leaf, \[
             \sum_{v\equiv u\bmod3^s} z_v\le3^{7-s}c_s .
\] Consequently \[
        \mathbb E_\Omega Q_{il}
            \le\frac{\max_z\sum_v w_v z_v+791c_7}{D_*} .           \tag{G6}
\] For other nonnegative tests use the same formula with the corresponding caps.

For (G6) fill the leaves in decreasing order of \(w_v\), respecting the remaining capacity of every ancestor. For each initial segment of this order the largest mass possible in a subtree is the lesser of its capacity and the sum of the children's largest masses. Induction shows that the fill attains that value at the roots, since a previously filled ancestor needs no further mass. Summation by parts gives the maximum of the weighted sum. There is also a direct upper check. At each internal node record the weight at which the node fills, with zero for an unfilled node. Along each branch take successive increases of the running maximum of the recorded weights. Charge each such increase times the node capacity, paying the remaining positive part of the leaf weight at the leaf. This dominates every feasible allocation, including when weights tie.

For repeated calculations use also twelve fixed systems of nonnegative coefficients. Let \(t_0=0\) and let \(t_s(v)\), \(1\le s\le6\), be increasing in \(s\) and constant on depth-\(s\) nodes. Then \[
 2^{32}d_v\le\sum_{s=1}^6(t_s(v)-t_{s-1}(v))+
                  2^{32}d_v-\min(w_v,t_6(v)).
\] The last term is nonnegative. Sum the coefficients at each level over the 1458 leaves, multiply by the corresponding \(c_s\) (the last one by \(c_7\)) and divide by \(D_*\). All choices give upper bounds. To specify the choices take \(a\in\{100,101,103,105,109,113,118,125,135,145,165,200\}\). Give each leaf \(a^6\) copies of its weight. From the pooled children of a node at depth \(s\), retain the largest \(300^{7-s}a^{s-1}\) copies, counted with multiplicity. Use the smallest retained weight as a proposed \(t_s\), raising it if necessary to the maximum of its ancestors. The comparison above verifies the resulting coefficients without an optimality assumption.

For \(a=100\) we retain all copies, since \(300^{7-s}100^{s-1}=3^{7-s}100^6\). Every ancestor minimum on the path to \(v\) is at most \(w_v\), so \(t_6(v)\le w_v\). The coefficients at this leaf then sum to \(2^{32}d_v\). Summing over the leaves and dividing by \(D_*\) gives total coefficient one.

For this choice and \(7\le i\le96\) we also use a rounded bound. Replace \(c_s\) by \(\min_{s\le r\le7}c_r\), since a class at depth \(s\) is a disjoint union of classes at each deeper level. These new bounds are nondecreasing in \(s\). Round the cumulative normalized coefficients down to multiples of \(2^{-32}\) through level six and keep the final cumulative coefficient equal to one. This moves weight to later levels and can only increase the bound.

We use the least applicable bound for the mean, including the class bound \(c_l(i-7)\). A weighted average gives the mean bound for \(Q_i\). A second use of these estimates gives the variance bound below.

\subsection{G.5. Variance under further deletions}\label{g.5.-variance-under-further-deletions}

Let \(Y\ge0\) be a bounded test on a probability space. Suppose that for all \(0\le M\le1\) of mean \(p\) we have \[
          \mathbb E(MY)\le B(p)=\int_0^p G(u)\,du,\quad
          G\ge0\ \text{nonincreasing}.                             \tag{G7}
\] We allow fractional selection at atoms. For any \(0\le Y'\le Y\), \[
 \begin{split}
 4\operatorname{Var}(Y')&\le
   4\min_{c\ge0}\left(c^2+\int_0^1(G^2-2cG)_+\right)\\
 &=4\max_{0\le a\le1}\left(
       \int_0^a G^2-\left(\int_0^a G\right)^2\right).               \end{split}
 \tag{G8}
\] Indeed take \(M=\mathbf1_{\{Y'>v\}}\) in (G7) and subtract \(vp\) to bound \(\mathbb E(Y'-v)_+\) by \(\int(G-v)_+\). Multiplying the comparison at \(v=2c\) by \(2c\) and adding twice its integral from \(2c\) to infinity bounds \(\mathbb E[Y'(Y'-2c)_+]\). Use \(\operatorname{Var}(Y')\le\mathbb E(Y'-c)^2\) to finish the inequality. For any \(a,c\), the first expression inside the optimization minus the second equals \[
  (c-B(a))^2+\int_0^1(G^2-2cG)_+-\int_0^a(G^2-2cG)\ge0 .
\] Take the first \(a\) where the decreasing graph of \(G\) meets \(2B(a)\), including vertical segments at jumps and a final drop to zero. With \(c=B(a)\) equality holds.

In particular if \(0\le Y_l\le1\) with \(\mathbb E Y_l\le u_l\), then a nonnegative sum \(\sum_l \alpha_l Y_l\) admits the bound \(B(p)=\sum_l\alpha_l\min(p,u_l)\). Apply this with measure \(\Omega\), \(\alpha_l=m_{il}\), and an upper mean from G.4 rounded upwards at \(2^{-36}\). Divide by \(m_i\) before using (G8). Cap four times the variance by one and round up at \(2^{-28}\). We may use the best of several complete variance bounds, including the one in G.6. Using the variance of the untruncated \(G\) alone would require a lower bound for \(\mathbb E Y'\), which we do not assume.

\subsection{G.6. Several dates with one set of binary digits}\label{g.6.-several-dates-with-one-set-of-binary-digits}

We bound the terms with \(0\le h\le H_0\) together in the unnormalized expression \(m_i Q_i\). The parameters are

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Threshold & Depth \(i\) & Last date \(H_0\) & Binary digits \(L'\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(V_*\) & 61 to 80 & 5 & 18 \\
\(V_0\) & 45 to 58 & 5 & 18 \\
\(V_0\) & 59 and 60 & 6 & 20 \\
\end{longtable}
}

In these ranges \(3^i>V\), so the adjustment in (G1) is unnecessary. We have \(i+h<S\) throughout. If \(u\) is the representative in \([0,3^i)\), the sites are \[
       z_m=u+m3^i,\quad z_{m+2^h},\qquad 0\le m<2^h .
\] For fixed \(u\), the \(2^h\) indices give all the binary words once. Retain an index only when the word is in \(\mathcal U_h\). Both sites in its pair have that word. By (F4) their combined unclipped weight, including the factor \(2^{-h}\), is \(c=2^{-h}\).

Set \(R=8,\ E=R\,2^{L'}\). Fix a cell determined by \(u\bmod2^{L'}\) and \(u/3^i\in[a/R,(a+1)/R)\). All sets of admissible indices and all initial \(L'\) parities for every site are then fixed. For a site indexed by \(m\) (including the higher member of any pair), use the upper size \((m+(a+1)/R)3^i\) in (G2) at all dates through \(L'\). A failed test excludes the site. Otherwise, if \(j\) odd steps occur, the upper allowance for the remaining steps is \[
                \frac{(Rm+a+1)(2^{58}+1)3^{i+j}}
                          {R\,2^{58+L'}V}.
\] In a fixed class modulo \(3^s\) there are at most \(n=\lceil3^{i-s}/E\rceil\) candidates. Their step after \(L'\) is \(3^{s+j}\). Apply G.2 to this progression, with the optional terminal calculation on the seven largest widths at least ten. The total number of steps used is at most \(L'+\lfloor\log_2 n\rfloor+21\le2048\). The density upper bound on the intersection with the cell, relative to the original \(s\)-trit class, is the count divided by \(3^{i-s}\). Multiply by \(E\) and round up at \(2^{-24}\). For each \(s\) take the minimum of the bounds at depths \(s'\) with \(s\le s'\le7\), by partitioning the class as in G.3. Since \(3^{i-7}\ge 2^{24}E\), even a full cell has scaled mass at most \(1+2^{-24}\). Apply the twelve bounds in G.4 and round the resulting scaled mass upwards at \(2^{-24}\).

For completeness, in computing these counts the allowance may be rounded down to a breakpoint of \(G_{t+21}\) with \(t=\lfloor\log_2\lceil3^{i-1}/E\rceil\rfloor\), or rejected when below one. A block of width \(2^v\) uses at most \(v-10+31=v+21\) steps when the terminal calculation applies. The larger interval in G.2 is used only while a higher bit of \(n\) remains. Thus \(v\le\lfloor\log_2 n\rfloor\le t\), even for that interval, and rounding changes no comparison. At a later prefix use the ordinary ten-bit count if omitting a lookup. If the rescaled allowance at the least admissible odd count is \(x\), the threshold index at \(e\) further odd inputs in the same length row uses \[
 \left\lfloor 3^{31+e}x\right\rfloor
   =\left\lfloor\frac{3^e\lfloor3^{49}x\rfloor}{3^{18}}\right\rfloor
                  \qquad(0\le e\le18).
\] A second calculation uses the least admissible odd count at every time and compares directly at each requested breakpoint.

Let \(P,Q\) be the two upper bounds on the scaled masses for a pair, and \(X,Y\le c\) upper bounds for its two unclipped weights. The latter come from the increasing and decreasing ends of the cell, respectively, using (F4) with 256 odd terms and upward rounding at \(2^{-20}\). In particular \(X+Y\ge c\). For any selector as in (G7) of scaled mass \(p\) in this cell, the pair contributes at most \[
     (c-Y)\min(p,P)+(c-X)\min(p,Q)
               +(X+Y-c)\min(p,P+Q).                                \tag{G9}
\] To see this, take the two survival indicators and their union, in that order, with the three coefficients in (G9). The result on the four flag combinations is \(0,X,Y,c\), respectively. All three coefficients are nonnegative and multiplication by a selector or deletion of weight preserves the inequality. The same \(p\) applies to every pair in this cell.

Sum (G9) over these dates before allowing the selector to vary. Use \(0\le p\le1+2^{-24}\) in each cell. For a selector with total mass \(p_0\), the cell masses sum to \(E p_0\) in the scaled units. Arrange the slopes of the resulting piecewise linear functions from all cells in decreasing order, dividing their lengths by \(E\) and rounding the slopes up to multiples of \(1/4096\). Filling this list in order bounds the sum for any distribution of \(p_0\) among the cells, by exchanging equal lengths. Use only the first unit of length and pad with zeros if needed. This gives a second bound for the integral in (G7).

For these dates take the pointwise minimum of the \textbf{integrals} of the ordinary and cell bounds, including all intersections of linear segments. This is again a nondecreasing concave bound. Taking the minimum of their slopes would not give this conclusion. When a term at fixed \(k=i+r\) in G.1 straddles the cutoff, split its mass \(\sum_h 2^{-h}P(h,r)\) at \(h=H_0\). The ordinary class bound is valid separately on both parts. Use only \(h\le H_0\) in the comparison of integrals above. Add the ordinary bound for \(h>H_0\), divide by \(m_i\) and apply (G8). This proves the variance estimate for the original test with the actual word multiplicities. No assumption about the independence of two landing sites or two arrival times occurs in the argument.

At \(V_0\), depths 59 and 60 use seven dates. The values of the upper bound on four times the variance, in units of \(2^{-28}\), are as follows. We use the rounded-up allowances in the last column throughout Appendix H.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(i\) & Computed bound & Allowance \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
59 & 261898228 & 264379425 \\
60 & 267185440 & 268158099 \\
\end{longtable}
}

Both allowances exceed the computed bound. This slack lets the rest of the calculation use the same two inputs when the window estimates are sharpened.

\clearpage

\section{Appendix H. Bounds for the inverse paths}\label{appendix-h.-bounds-for-the-inverse-paths}

We prove the estimates used in (F10)--(F12) of \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{Appendix F}. There are two different types of observations. At an advance we test on the \textbf{same} \(Q_i\) at every depth belonging to row \(i\). At a change we must allow every function with values in \([0,1]\). A gain from the location of the observation in \hyperref[appendix-g.-arrival-times-and-binary-continuations]{Appendix G} can be used in the first calculation only.

The organization is as follows.

\begin{itemize}
\tightlist
\item
  Sections H.1--H.3 here give the rule for adding bounds, including low indices and changes of weights.
\item
  \hyperref[h.4.-projection-to-intervals-of-digits]{H.4. Projection to intervals of digits} constructs the direct charges and the parts of the differences retained for a second moment.
\item
  \hyperref[h.5.-the-second-moment-on-a-group-of-ternary-digits]{H.5. The second moment} estimates the contributions at short and intermediate distances from the cut. It includes the numerical enclosures for signed terms.
\item
  \hyperref[h.6.-long-suffixes-and-the-comparison-with-the-limit]{H.6. Long histories and the infinite sum} finishes the estimate of the second moment and gives the terminal comparison.
\end{itemize}

All averages denoted by brackets are uniform on the full residue space, including the nonunits. A function at a coarser level is pulled back by reduction. We write \(\Pi_b\) for conditional expectation on the lowest \(b\) ternary digits and set \[
  r_b=\langle R_b\rangle,\qquad h(b)=\lfloor b\log_2 3\rfloor
                        \quad(b\ge0).
\] Thus \(r_0=1\), and \(r_b=0\) for \(b<0\). We distinguish \(r_b\) from the mass of the observation in (F10). For a direct charge at \(b<d\), the retained function in (H2) is zero. In this case the condition on \(\Pi_{b-d}\) is vacuous.

\subsection{H.1. A common observation}\label{h.1.-a-common-observation}

Suppose that the quantity to be bounded above is \[
  \langle Y\sum_j u_j (R_{i-jd}-R_{i-(j+1)d})\rangle,\qquad
                          0\le Y\le1,\quad u_j\ge0.                \tag{H1}
\] Use \(u=w\) at an advance and \(u=\theta\) at a change. A column has upper index \(b=i-jd\). Ignore columns with \(b<0\).

For an advance, let \(t_l\) be an upper bound on \(\Pi_{i-l}Y\) in each class, for \(0\le l\le i\). The individual bounds from G.1--G.3 can be averaged with the actual masses at the different dates, with value one wherever a bound is unavailable. We may replace \(t_l\) by \(\min_{\nu\le l}t_\nu\) by iterated conditional expectation. For a change take every \(t_l=1\). For \(i\ge7\) let \(D(v)=1/d_v\) on the units, with \(d_v\) as in G.4, and set \(D=0\) on nonunits. Take \[
 \mathbb E_\Omega Y\le\mu,\qquad
 4\operatorname{Var}_\Omega Y\le v,\qquad 0\le\mu,v\le1 .
\] One may always take \(\mu=v=1\). We use that choice for changes. At fewer than seven digits we only use direct charges.

For a function \(B\) measurable at \(b\) digits we have \(\langle BY\rangle\le t_{i-b}\langle B_+\rangle\). In particular \(r_b t_{i-b}\) is always a possible charge for an entire unweighted column. We also use the following more precise estimate for a column, proved in H.4--H.6. It consists of a direct upper bound \(x\) and a function \(Z\), supported on the units, with \[
 \langle (R_b-R_{b-d})Y\rangle\le x+\langle ZY\rangle,\quad
 \Pi_{b-d}Z=0,\quad \Pi_b Z=Z,\quad
                      \tfrac16\langle DZ^2\rangle\le y .         \tag{H2}
\] A nonzero \(Z\) is used only with \(b-d\ge7\). A direct term measurable at a lower level \(c\) can be multiplied by \(t_{i-c}\) \textbf{only} when the comparison was made after projection to \(c\). In particular, an estimate for a discarded function at the full level \(b\) does not earn the lower-level factor.

For distinct columns the retained intervals \((b-d,b]\) are disjoint. Orthogonality persists with weight \(D\), since the product of the coarser function and \(D\) is measurable at the lower end of the finer interval. This also works for disjoint subintervals of a column. Let \(Z_*=\sum_j u_j Z_j\), and put \(A=\sum_j u_j x_j,\ B=\sum_j u_j^2 y_j\). The variable \((2/3)D Z_*\) has mean zero and second moment at most \(4B\) under \(\Omega\), whose density relative to all residues is \((3/2)\mathbf1_{3\nmid z}/D\) on its support. Cauchy--Schwarz therefore bounds (H1) by \[
                               A+\sqrt{vB}.                       \tag{H3}
\] The observation remains common even where the calculation of \(x_j\) was split over dates. There is no independence assumption.

Here and below the same procedure may be applied to an initial segment of the columns. Where the remaining weights, starting at \(u_j\), are nonincreasing, putting missing weights equal to zero gives the identity \[
 \sum_{a\ge j}u_a(R_{i-ad}-R_{i-(a+1)d})
    = u_j R_b-\sum_{\nu\ge1}
       (u_{j+\nu-1}-u_{j+\nu})R_{b-\nu d}.                        \tag{H4}
\] The whole remainder can then be bounded above by \(u_j R_b\). Neither this truncation nor the ones in H.2 are justified merely by positivity of the weights. The comparison on the right of (H4) requires each omitted coefficient to have the correct sign. In particular at \(k=679\) the first two weights are in increasing order. We keep the first column in any estimate using (H4) on the decreasing remainder. No monotonicity of \(\theta\) is needed in (H2)--(H3).

\subsection{H.2. Low indices}\label{h.2.-low-indices}

\textbf{The mass and a pointwise lower approximation.} Reveal the inverse bits in the order of (P6). A legal prefix of length \(t\) and count \(a\) satisfies \(3^{a_s}<2^s\) at all its nonempty prefixes. To compute \(r_b\), start a count of one at \((0,0)\), add each count to its two successors, and delete an illegal successor. Sum at \(h(b)\) and divide by \(2^{h(b)}\). No test for a count at most \(b\) can fail later. At \(h(b)\) the count is below \(b\) if \(b>0\). This also proves \(r_b\) is nonincreasing for \(b\ge0\).

For clarity, on residues at positive depth define \[
 {\cal A}(P,Q)(x)=\tfrac12 P(2x)
       +\tfrac32\mathbf1_{x\equiv2\bmod3} Q((2x-1)/3).
\] The unrestricted law satisfies \(W_b={\cal A}(W_b,W_{b-1})\), by the first bit and the change of uniform measure. Starting with zero in the first argument, iterate 32 times at depth \(b\) with the already computed \(\underline W_{b-1}\) in the second. After each application round down to multiples of \(2^{-24}\) and cap at \((2^{32}-1)2^{-24}\). Positivity gives \(0\le\underline W_b\le W_b\), starting with \(\underline W_0=1\).

At time \(h(b)\) put \(P_{a,h(b)}=\underline W_{b-a}\). At time \(t<h(b)\) on an admissible count \(a\), put \[
 P_{a,t}={\cal A}\big(P_{a,t+1},
       \mathbf1_{3^{a+1}<2^{t+1}}P_{a+1,t+1}\big),
\] using the same lower rounding. A zero second input requires no child. By descending induction this includes the probability of the outstanding restrictions, so \(\underline R_b=P_{0,0}\le R_b\). Use the same zero and negative index conventions as for \(R_b\). The recurrences through \(b=18\) use a numerator less than \(2^{34}\) at one update. The largest residue modulus is \(3^{18}=387420489\). The sum of fewer than \(3^{18}\) products of two 32-bit entries fits in 93 bits. Larger weighted quantities are formed with wider integers or after conversion to exact rationals.

\textbf{Direct and centered bounds.} For a single column the positive mass is at most \[
 r_b-\langle\min(\underline R_b,\underline R_{b-d})\rangle.            \tag{H5}
\] Indeed \(P-(P-Q)_+=\min(P,Q)\) for nonnegative \(P,Q\). For a stop in (H4), \(b\ge1\), put \(u=u_j,\ r=u_j-u_{j+1}\) and \[
 L=\mathbf1_{3\nmid z}(u\underline R_b-r\underline R_{b-d}),\qquad
 E=u(r_b-\langle\underline R_b\rangle).
\] Replacing the remainder by \(L\) costs at most \(E t_{i-b}\) against \(Y\). The omitted subtractions can only help, as can the restriction to units in an upper bound on the right. In particular we keep only \(2/3\) of the mass of \(\underline R_0\) if it occurs in \(L\). We may use (H5) with coefficients, giving \(t_{i-b}(u r_b-r\langle\min(\underline R_b,\underline R_{b-d})\rangle)\), or evaluate \(\langle L_+\rangle\) directly and add the error.

When \(b\ge7\), there is a further choice. Let \(A,B,Z_*\) refer to the preceding columns only and put \[
 m=\langle L\rangle,\qquad H=\tfrac16\langle D L^2\rangle-m^2/4.
\] We have \(\Pi_b Z_*=0\), so that \(\langle D L Z_*\rangle=0\). The mean of \((2/3)D(L+Z_*)\) under \(\Omega\) is \(m\) and the variance is at most \(4(H+B)\). Valid bounds are \[
 \begin{split}
 &A+E+\max(m,0)\mu+\sqrt{v(H+B)},\\
 &A+E+m/2+\sqrt{H+B+m^2/4}.                                      \end{split}
 \tag{H6}
\] For the latter use the true mean \(a\) of \(Y\) and maximize \(ma+2\sqrt{a(1-a)(H+B)}\) on \([0,1]\). This remains valid when \(m<0\). For the square in \(H\) we first combine the three products in the expansion of \(L^2\), then use an upper rounding of \(D\) on that nonnegative square. In particular the cross product is never rounded up in isolation and then subtracted.

\textbf{Ordering low terms.} We give details of two refinements used at width eight. For \(1\le b\le18\) the right side of (H4) ends after at most two subtractions. Form \[
 A_b=\left[u_j\underline R_b-(u_j-u_{j+1})\underline R_{b-8}
                -(u_{j+1}-u_{j+2})\underline R_{b-16}\right]_+ .
\] The only additional charge is \(E t_{8j}\), since each subtracted term was decreased. For each date group \(l\) of G.1 let \(c_a\) bound the conditional average of \(Q_{il}\) on every class modulo \(3^{b-a}\). This is the cap at deficit \(8j+a\) for that group. An absent cap is one. Even at \(i<7\) these individual bounds apply for \(0\le a<b\), since the continuation has stride \(3^{k-8j-a}\) with \(k\ge i\). We use no seven-digit variance bound there.

For fixed \(a\), order the \(q=3^a\) values of \(A_b\) above each class modulo \(3^{b-a}\) in decreasing order, and let \(S_r\) be the sum of the \(r\)-th values over all such classes. If \(c_0>0\) and \(c_a<c_0\), write \(q c_a=p c_0+e,\ 0\le e<c_0\). Then \[
 \langle A_b Q_{il}\rangle\le
               3^{-b}\big(c_0\sum_{r\le p} S_r+e S_{p+1}\big).     \tag{H7}
\] Each of the \(q\) fine averages is at most \(c_0\) and they sum to at most \(q c_a\). Moving their available mass to the largest entries proves (H7). The cases \(c_0=0\) and \(c_a\ge c_0\) give zero and \(c_0\langle A_b\rangle\) respectively. One can take the minimum over \(a\) for each date group before averaging.

A stronger bound uses the restrictions simultaneously, for \(a=0,\ldots,\min(b,12)-1\). Regard the \(3^b\) residues as leaves of the ternary tree, with a parent obtained by discarding the highest digit. A node above \(3^a\) leaves has capacity \(3^a c_a\) on their sum. The objective is the sum of the products of the leaf masses and their values of \(A_b\), divided by \(3^b\). Discarding the last constraint when \(c_a\ge\min_{s<a}c_s\) is permitted by adding the finer ones. Leaves of value zero can be left empty.

For a proof of the calculation, form a list of constant slopes, starting at a leaf with slope \(A_b\) and length \(c_0\). At a parent merge the three children's lists in decreasing order and truncate the total length to its capacity. With at most \(x\) units of mass available at that node, the integral over the first \(x\) units, continued by zero, is the maximum. This follows by induction using the same exchange as in (H7). The computation can equivalently fill individual leaves in decreasing order until an ancestor saturates. In the calculation at \(V_0\) we use this test for \(j=0,\ 1\le b\le16\) and \(j=1,\ 9\le b\le16\). At \(V_*\) we also use \(j=2,\ 14\le b\le16\). After identical lists of capacities at the same \(b,j\) are identified there are 416 and 505 tests respectively. All leaf weights use scale \(2^{24}\) and all capacities scale \(2^{28}\). In these width-eight advances \(u_j\le1000\) by the table in \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{F.2}. The subtractions in \(A_b\) cannot increase the leading term. The cap in H.2 thus bounds each scaled leaf weight by \(1000\cdot2^{32}\). Each leaf receives at most \(2^{28}\) units of mass, so a sum of products is at most \(3^{16}1000\cdot2^{32+28}<2^{96}\).

In either refinement, only the last direct term is being split by date. Average it with weights \(m_{il}/m_i\), add the one error \(E t_{8j}\), and use (H3) on the preceding columns \textbf{with their original common test}. This distinction is needed to use the variance in G.5--G.6.

\subsection{H.3. Assembling the inequalities}\label{h.3.-assembling-the-inequalities}

At a change, take the column costs for its common width with \(v=1\) and every cap one, and apply (H3) directly to the vector \(\theta\). This gives \(P_i^+\) in (F11). There is no further division by the sum of the coefficients. The second quantity in (F11) is exact before rounding, \[
                   D_i=\Big[\sum_j\theta_j
                          (r_{i-(j+1)d}-r_{i-jd})\Big]_+ .        \tag{H8}
\] For advances with \(k\ge180\) we likewise use whole columns, including at \(k=679\). For \(S\le k<180\) all caps are one, but (H4)--(H6) may be used. For \(K-1\le k<S\) the estimates also use G.1--G.6 and the two refinements just described. The masses at \(S\le k<180\) may be generated directly by the recursion for \(M_{k-i}\) in F.3, even when pricing only part of a range. No rescaling of a variance on a larger range is needed.

For specificity let \(q_x=2^{78}, q_v=2^{28}\). A column list contains nonnegative integer pairs \((a,b)\) for which the direct part is at most \(a/q_x\) and the squared part at most \(b/q_x^2\). Direct charges at distinct projection levels are multiplied by their respective caps before adding. With integer coefficients \(u_j\) and \(v=V'/q_v\), (H3) in units \(1/q_x\) is at most \[
 \sum_j u_j a_j+
       \left\lceil\sqrt{\sum_j u_j^2
                            \left\lceil V'b_j/q_v\right\rceil}
       \right\rceil .                                              \tag{H9}
\] For rational coefficients clear a common denominator and divide out afterwards. Extra fixed squared terms such as the one in (H6) are included under the root with upward rounding, and signed linear terms are rounded towards \(+\infty\). A row with \(m_i=0\) can be omitted. The factors \(1/(d\sum_j w_j)\) for (F10) and \(1/d\) for (F11) are applied only after pricing the corresponding unnormalized sums. We use \(\ln2<0.693148\) in (F10).

Here is why the finite selection of pairs is safe. For one column let \(\alpha=u_j a,\ \beta=u_j^2\lceil V'b/q_v\rceil\). Take the lower envelope of the lines \(\beta+t\alpha\) for \(t\ge0\), separately in each column. Between consecutive breakpoints keep the minimizing pair in each column, and evaluate (H9) for these simultaneous choices. At equal breakpoints any intermediate choices also give valid bounds. The procedure works because each candidate evaluated is a complete feasible choice. In fact minimizing the expression before rounding the outer square root is justified by \[
                 \sqrt B=\inf_{t>0}(B/t+t/4).
\] One must not take the two coordinate minima separately. For example, the choices \((0,4)\) and \((2,0)\) at unit variance give cost two in either case, whereas the separate minima would give zero. This is also why any deletion of dominated options or search for advantageous cut times affects the strength of the bound only. A chosen option must be proved in both coordinates.

\subsection{H.4. Projection to intervals of digits}\label{h.4.-projection-to-intervals-of-digits}

We establish the direct part of (H2) in \hyperref[appendix-h.-bounds-for-the-inverse-paths]{Appendix H} and specify exactly what remains under the square. We use \(h(a)=\lfloor a\log_2 3\rfloor\) and the notation of §6.4. When referring to a frequency we call the exact conductor index \(\ell\) if its additive character has order \(3^\ell\). The corresponding projection is \(\Pi_\ell-\Pi_{\ell-1}\). In a time-indexed sum \(j_t\) is the number of ones among the first \(t\) inverse bits. If their successive arrival times are \(\tau_1,\tau_2,\ldots\), set \[
 C_s=\sum_{\nu=1}^s3^{\nu-1}2^{-\tau_\nu},\qquad
 {\cal J}_t=\{3^{j_v}<2^v,\ 1\le v\le t\}.
\] Use independent fair bits in this representation of the inverse \textbf{measure}. For \(0\le E\le1\) let \(L_{s,t}(E)\) denote the density of \(C_s\bmod 3^s\) with weight \(E\mathbf1_{{\cal J}_t}\). Then \(R_s=L_{s,h(s)}(1)\).

\subsubsection{One cut}\label{one-cut}

Partition the conductor indices of a difference into adjacent intervals. On \((i-g,i]\), take \(h(i-g)\le t\le h(i)\). Write \(E_i\) for a fraction chosen using bits through time \(t\). We have pointwise \[
\begin{split}
 R_i-R_{i-g}\le A_i-B_i+(1-\Pi_{i-g})L_{i,t}(1-E_i),\\
 A_i=L_{i,h(i)}(E_i),\qquad
 B_i=\Pi_{i-g} L_{i,h(i-g)}(E_i).                                \end{split}
\tag{H10}
\] Indeed \(C_i\equiv C_{i-g}\bmod3^{i-g}\) for every history. Use the same \(E_i\) on each sign. On the complement, moving the two terminal tests to date \(t\) admits more positive paths and removes negative ones. In particular, (H10) remains valid when part of \(E_i\) is revealed \textbf{after} the shorter terminal test. Dropping the bits between that test and \(t\) from the definition of \(E_i\) on the negative side could change the answer.

At the common date, each prefix passing \(\mathcal J_t\) has mass \(2^{-t}\). With \(j=j_t\le i-g\), the continuation is a copy of the free law \(W_{i-j}\) in one residue class, with unit multiplier \(2^{-t}\) after division by \(3^j\). Its positive charge in the last term of (H10), before multiplication by the prefix mass \(2^{-t}\) and the complementary fraction \(1-E_i\), is therefore \(\delta_{i-j,g}\) from (P7). For \(j>i-g\) we can use one. For either case we can use \(1-3^{-g}\). In each class of \(3^g\) lifts the mean of a nonnegative function is at least \(3^{-g}\) times each value, so \((P-\Pi_{i-g}P)_+\le(1-3^{-g})P\). The computation of \(\delta\) through 43 and the monotonicity in the first index for fixed gap are in Appendix C. The same argument applies to any subinterval, using its own upper projection and gap. At a boundary between two treatments of an interval we charge the retained and discarded conductors separately.

We also allow the full-column options in (P6)--(P7). In particular the entire column can be estimated at \(h(i-g)\) without further slope restrictions. If the last cut of (P6) occurs before the final test, extend the time without adding digits and discard the nonpositive difference. Where only a projection is split, a prefix discarded at one cut is still available at the next and any further discarding is charged again. Costs for different cuts may be combined only at the same observation.

\subsubsection{Overlap after a prescribed count}\label{overlap-after-a-prescribed-count}

We explain the gain on the first two terms of (H10). Consider a group of consecutive intervals with uppermost endpoint \(b\). Take \(D'\in\{13,14\}\) and \(m=b-D'\) with \(1\le m\le i-g\) for every interval used. Write \[
 I_t(W)=\{2^v\le W3^{j_v},\ 1\le v\le t\}.
\] For each interval the selected fraction has the form \[
 E_i=\mathbf1_{\{j_t\ge m\}} H_i(j_t)\,\mathbf1_{\mathcal B},
 \quad
 H_i(j)=\frac1r\sum_{v=c}^{c+r-1}\mathbf1_{\{j>i-v\}},             \tag{H11}
\] where \(\mathcal B\) is unrestricted, \(I_t(W)\), or its complement. For a split by \(I_t(W)\) we require \(2^t\le W3^m\). The calculation uses \(W=4000000\) here. This follows for \(D'=13\) from \(3^{13}<W\), and for \(D'=14\) from \(t\le h(i)-1\) and \(3^{14}<2W\).

On a contributing word let \(u\le t\) be the first arrival of count \(m\). Then \(u>h(m)\) and the word passes \(\mathcal J_u\). In the negative term this remains true even if \(u>h(i-g)\), since beyond \(h(i-g)\) through \(u\) the count is at most \(m\le i-g\). Also \(I_t(W)=I_{u-1}(W)\) on this event. Thus for either sign the probability of possible initial words at that \(u\), before applying \(H_i\) and the remaining tests, is \[
 p_u=2^{-u}P_{\mathcal B}(u-1,m-1).                               \tag{H12}
\] Here \(P_{\mathcal B}\) counts words passing the strict slope test, with the indicated count and strip condition through \(u-1\). It is calculated by the two-successor recursion of H.2, deleting also the lower exits when counting the interior and subtracting this count from the total for the exterior. The last one may be appended because \(u>h(m)\). This rule includes \(u=t\).

Fix one such initial word. In the suffix coordinate we have \[
 C_i=C_m+3^m2^{-u}C'_{i-m}.
\] The same affine embedding of \(D'\) digits in \(b\) digits works for all the intervals of the group. Throughout a group use one choice of \(m\) and of the event \(\mathcal B\) in (H12). Projection to \(i-g\) digits becomes projection to \(i-g-m\) suffix digits. Let \(a_{iu},b_{iu}\) denote the two conditional densities in this coordinate, extended periodically to \(D'\) digits, the second after projection. If \(u>t\), take both zero. They depend on the initial word only through \(u\). For pointwise lower bounds \(a^-_{iu},b^-_{iu}\) on these nonnegative densities, \[
 \left\langle\left(\sum_i(A_i-B_i)\right)_+\right\rangle
 \le\sum_i\langle A_i\rangle-
 \sum_{u=h(m)+1}^{h(b)}p_u
      \left\langle\min\left(\sum_i a^-_{iu},
                            \sum_i b^-_{iu}\right)\right\rangle .  \tag{H13}
\] Use the subadditivity of the positive part across initial words, then \((x-y)_+=x-\min(x,y)\) \textbf{after addition within a word}. The factor \(3^m\) in the conditional density cancels the measure of its support class. This proves (H13) by summing (H12). The mass \(\langle A_i\rangle\) is evaluated by multiplying counts at \(t\) by \(r E_i\), continuing the strict test through \(h(i)\), then dividing by \(r2^{h(i)}\). We round this charge up and the common mass down.

\subsubsection{Computing the common mass}\label{computing-the-common-mass}

Here are details for reproducing the lower arrays in (H13). Start with the free laws on \(0,\ldots,i-m\) digits from H.2, using 48 iterations. Work backwards one time at a time. With \(j\) digits still required, an inverse one ending at date \(v\) is allowed if \(v>h(i-j+1)\), or if \(v\) is past the terminal date of the sign in question. This is precisely the count test at a one. Use the update \({\cal A}\) of H.2 on levels \(j,j-1\), replacing the lower input by zero when it is forbidden. The positive array runs from \(h(i)\) back to \(t\), while the negative one is free there. Multiply each at \(t\) by \(\max(0,\min(r,c+r-1-j))/r\). Continue backwards to \(u\), testing through \(h(i)\) for the positive term and through \(h(i-g)\) for the negative term. At zero digits a free array has value one. A path reaching count \(i\) by \(h(i)\) fails the positive test. For the negative sign, after the tests end the selection equals one at count \(i\) and remains one. At every operation the grid is \(2^{-24}\) with the same lower rounding and saturation as in H.2. This proves both lower bounds by positivity. One can omit \(t-u\le i-m-(c+r-1)\), since even all ones then give zero selection.

To project the negative array take the sum over its \(3^g\) lifts and divide by \(3^g\). Put both arrays on a common integer scale, periodically extending to all \(3^{D'}\) suffixes. For a group use the largest \(g\) in the common denominator. Subtract the sum of the positive parts of the accumulated differences from the accumulated lower positive mass. This gives the minimum in (H13). The disjoint intervals in \((m,b]\) number at most \(D'\le14\). Each array has at most \(3^{14}\) cells, the common denominator is at most \(3^3\) since \(g\le3\), and the cap in H.2 is less than \(2^{32}\) grid units. Thus each total is at most \(14\cdot 3^{14+3}2^{32}<2^{63}\). The products before division on one cell use unsigned 64-bit integers.

\subsubsection{Allocating the other terms}\label{allocating-the-other-terms}

A prefix with \(j<m\) is outside (H13). At the common date we charge its fraction \(H_i(j)\) directly as in (H10). Of the remaining fraction \(1-H_i(j)\), only counts at most \(i-g\) are retained under a square. Here are the choices used to locate that fraction.

\begin{itemize}
\tightlist
\item
  On groups ending at \(b\le40\), one can take the common arrival without a strip split and use the \hyperref[h.5.-the-second-moment-on-a-group-of-ternary-digits]{short matrix of H.5.1} with \(W=2^{18}\). Take \(D'=13\) or 14 for the whole group. Use \(t=h(i)-o\) with \((g,o)=(1,1),(2,1),(2,2),(3,2)\), \(g+1\le c\le g+5\) and \(r=2,3\) in (H11). Require \(i-g\ge7\), \(m\ge1\), \(h(i-g)\le t\le h(i)\) and the whole conductor interval \(i-g<\ell\le i\) in the matrix at that date. These are the choices in \texttt{small\_groups} and \texttt{small\_component} of \hyperref[resource11]{\texttt{rim\_overlap.py}}. Keep only counts at least one in the matrix range, satisfying \(I_t(W)\) and \(i-j<13+g\). For these counts retain conductors \(i-g<\ell\le\min(i,j+13)\). If \(i>j+13\) charge the remaining interval directly with depth \(i-j\) and gap \(i-j-13\). All excluded fractions are charged at the common date.
\item
  In the split calculation the group lies within levels \(34,\ldots,220\). We use \(t=h(i)-o\) and \((g,o)=(1,1),(2,1),(2,2),(3,2)\), checking \(h(i-g)\le t\le h(i)\). On the inside use (H11) with \(g+1\le c\le g+5,\ r=2,3,\ c+r-1\le12\). On the outside use \(c=12,r=1\). The outside sum can be subdivided into shorter groups with its own common counts, retaining the same intervals and dates. The two calculations apply to disjoint populations at each date. No overlap is credited between them. We may use the top of the original group as the precision of \textbf{all} its direct charges.
\item
  On the remaining population charge counts less than seven directly. At \(j\ge7\), retain the interior through \(\ell-j=11\) in the short matrix. For a straddling interval \(12\le i-j<11+g\) pay for the exterior through \(j+11\) using the direct bound at depth 11 and gap \(11+g-(i-j)\). For \(i-j\le11\) the exterior has already been charged. When \(\ell-j\ge12\) both \(H_i(j)\)'s vanish. Thus the whole prefix population satisfying the strict slope test is available at those conductors. Use the common-frequency estimate of H.5 or the separate estimates in H.5--H.6.
\end{itemize}

A refinement moves the interior at some conductors with \(d'=\ell-j=12,13\) into the same short matrix. For each count, move an initial segment of the available indices, and replace the remainder there by the exterior of width \(W'=2^{t+z/12}3^{-j}\), for an integer \(z\). If \(\Delta_\ell(E)\) is the exact-conductor projection of the freely continued prefixes in an event \(E\), then \[
 \Delta_\ell(\mathrm{all})=
 \Delta_\ell(I_t(W))+\Delta_\ell(I_t(W')^c)
                +\Delta_\ell(I_t(W'))-\Delta_\ell(I_t(W)).
\] The two interiors are nested. If their counts are \(n',n\), pay a direct charge \(2^{-t}|n'-n|\delta_{d',1}\) before the projection cap. This covers either sign since a one-digit difference has mean zero. The square for the moved part includes the cross entries with every other retained interior count. The spectral estimate at those conductors now uses only the exterior. Both the old and the new ways of charging the \textbf{entire} interval are valid choices.

Finally consider two interior rules \((c,r)\), \((c',r')\) at the same endpoints and dates. Average the inequalities (H10) on the whole group. In the two direct estimates of (H13) we can choose the auxiliary depth independently. The remaining inside fraction depends only on \(i-j\), not on that depth. The exterior estimate is unchanged. In the common-frequency calculation require \(c,c'\ge g+2,\ |c-c'|\le1\). Put \[
 p_a=r'\sum_{v=c}^{c+r-1}\mathbf1_{a\ge v}
          +r\sum_{v=c'}^{c'+r'-1}\mathbf1_{a\ge v},
 \qquad D''=2rr'.
\] The retained fraction is \(p_{i-j}/D''\). It is zero through \(g+1\) and one from 12 on. Use the same moved conductors in both rules. In particular these moved counts have coefficient one. At a conductor \(\ell\), multiply each matrix entry for \(j,k\) by \(p_{i-j}p_{i-k}/(D'')^2\). The ordered cross terms must be included, also when negative. It suffices to store \(p_0,\ldots,p_{15}\) since \(i-j\le13+g-1\). This explains why two rules giving the same entire profile with the same dates and population can share the cheaper complete direct bound. Comparing different profiles coordinate by coordinate would need a separate estimate.

\subsubsection{How these options cover a column}\label{how-these-options-cover-a-column}

The other choices in the calculation use either (P6) or (H10) without taking overlap between different intervals. At each level one may use the whole available prefix density, or the fraction inside a strip with its complement paid directly. The latter split is made after projection, including when the direct price is improved by retaining both terminal dates in (H10). Fractional choices of a count are made before expanding a quadratic form.

For a column with upper index \(n\), direct charges obtained for a group with top \(b\le n\) use \(t_{i_0-b}\), where \(i_0\) is the original row index in (H1). Here \(i_0\) need not be the interval top \(i\) of (H10). To form a column option, cover the entire interval \((n-d,n]\) by consecutive groups. Start at \(n-d\), add a group only if its bottom equals the current top, and end at \(n\). If using (P6) with successive extra deletions, keep its clock order and deletion history as well. Direct charges add. The squares from the different conductor intervals add by (H2), since their lower endpoints are at least seven whenever a signed term is retained. Within an interval, absent another estimate, we add the norms before squaring. This yields a list of admissible pairs in the units of (H9). In particular it does not require the list to include an optimal choice of times.

\subsection{H.5. The second moment on a group of ternary digits}\label{h.5.-the-second-moment-on-a-group-of-ternary-digits}

We use the notation of \hyperref[h.4.-projection-to-intervals-of-digits]{H.4}. In estimating the square in (H2) we may replace the reciprocal weight \(D\) by its upward rounding \(D^+=2^{-78}\lceil2^{78}D\rceil\). This is the integer \(D_0\) of G.4 divided by \(2^{78}\). We first make this change on the \textbf{whole square}. We divide by six at the end, or carry the same factor through the squared estimates. No estimate in this section involves the value of the failure label at a site.

The following four calculations are used together.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A signed matrix retains the cross terms of short suffixes.
\item
  A bound on one path of ternary frequencies controls several suffix lengths at once. Taking the available part of that bound at each frequency lets us include the signed matrix in the same application of Cauchy--Schwarz.
\item
  The contribution at selected frequencies is estimated by sums on a lattice of real carries. This gives \hyperref[h.5.5h.5.7.-carry-moments-and-windows]{the window estimates} below.
\item
  For the remaining suffixes, we use the separate norm in \hyperref[h.6.-long-suffixes-and-the-comparison-with-the-limit]{H.6}. Norms are added when we have no shared frequency bound. Squared norms are added across disjoint conductor intervals.
\end{enumerate}

\subsubsection{H.5.1. A short suffix at a common time}\label{h.5.1.-a-short-suffix-at-a-common-time}

Use \(Z_r=W_r-W_{r-1}\) as in Appendix C. At time \(t\), count \(j\), let \(c=2^t C_j\). After a bit \(\epsilon\) the state is \((j+\epsilon,2c+\epsilon 3^j)\). A word with \(1\le j<i\) contributes the following function at conductor index \(i\), before multiplication by its chosen fraction, \[
 2^{-t}3^j\mathbf1_{2^ty\equiv c\bmod 3^j}
          Z_{i-j}((2^ty-c)/3^j).
\] It is supported on units. Take \(1\le k\le j<i,\ i>7\). The lag kernel of (C3) is \[
 K_{r,s}(z)=3^{-s}\sum_{x\bmod 3^s} Z_r(x)Z_s(3^{s-r}x+z),
 \qquad r=i-j,\ s=i-k.
\] At fixed \(t,i\) the entry of the weighted Gram matrix joining the two counts, with the weight enlarged as below, is \[
        3^k 2^{-t}\sum_z P_t(j,k,z) K_{r,s}(z).                  \tag{H14}
\] Here \(P_t\) sums the pair weights divided by \(2^t\) at \(c-c'=3^kz\), inside the strip. Indeed the first support requires \(2^t y=c\bmod3^j\). The second support then follows exactly when the lag is integral. With \(x=(2^ty-c)/3^j\) the second argument is \(3^{j-k}x+z\). This also fixes the orientation of the lag. For unequal counts \(3\mid z\) gives zero, since \(s\ge2\).

For the two ordinary matrices use respectively \[
 \begin{array}{c|rrrr}
   &\text{initial date}&\text{last date}& W& R\\ \hline
   \text{early} &12&63&2^{18}&10\\
   \text{second}&16&278&4000000&10
 \end{array}
\] Here \(W\) is the width in H.4 and \(R\) is a real lag cutoff. Suffix lengths are at most 13. The early matrix permits counts below seven. The following argument also covers that case. At the initial date record the number \(a\) of ones, capped at seven. In both matrices and in H.5.4 use the weights \[
 d_7(y)=2^{-27}\left\lceil 2^{27}D^+(y)\right\rceil
       =2^{-27}\left\lceil D_0(y)/2^{51}\right\rceil
       \qquad(3\nmid y).
\] Let \(d_a(y)\) be the maximum of \(d_7\) on unit lifts of \(y\bmod3^a\), using all units at \(a=0\). Then \(d_0\ge\cdots\ge d_7\ge D^+\) on the units. At a given site group the signed terms at conductor \(i\) by this count, including their multipliers, and call the resulting sums \(v_a\). Then \[
 \sum_{a,b}d_{\max(a,b)}v_a\overline{v_b}
 =d_7\Big|\sum_a v_a\Big|^2+
   \sum_{a=0}^6(d_a-d_{a+1})\Big|\sum_{b\le a}v_b\Big|^2
 \ge D^+\Big|\sum_a v_a\Big|^2 .
\] On a pair with intersecting supports the word with larger initial count fixes the requisite address, so the new weight in (H14) is constant. After this enlargement we use entrywise upper bounds on the kernels from Appendix C with nonnegative multipliers. Every ordered off-diagonal term occurs. We apply orthogonality across different conductors before enlarging the weights.

Let \(P_t(j,k,b')\) be the sum of the preceding pair coefficients over ordered pairs with counts \(j\ge k\) in the indicated order and \(c-c'=3^k b'\), divided by \(2^t\). At equal counts the function is even. At unequal counts, states with \(3\mid b'\) can be discarded for (H14). The first subsequent one on the lower-count side would require \(2b'-1\equiv0\bmod3\), and while that count stays fixed, divisibility by three persists. Intermediate nonintegral states cannot lead to a compatible pair since 2 is a ternary unit.

For a target state write \(z=b'\), \(l=j-k\), and let \(P\) denote the previous array. States outside the permitted counts are zero. For even \(z\), take the arithmetic mean of \[
 P(j,k,z/2),\qquad P(j-1,k-1,(3z-3^l+1)/2).
\] For odd \(z\) and \(l>0\), take the mean of \[
 P(j-1,k,(z-3^{l-1})/2),\qquad P(j,k-1,(3z+1)/2).
\] For odd \(z\) at \(l=0\), take the mean of \[
 P(j,j-1,(1-3z)/2),\qquad P(j,j-1,(1+3z)/2).
\] These equations follow by peeling one bit from each numerator. Their parities must agree in the even case and differ in the odd case. The last line puts the larger count first in both predecessors. In particular only two terms occur, even when the two histories exchange order. Each ordered terminal pair is counted once.

The recurrence above takes the average of two earlier entries. Use the same recurrence with the strip imposed at each time and with a further cutoff \(|c-c'|\le R2^u\) at each intermediate time \(u\). At most two operations per step lose precision. Rounding the mean down to units \(2^{-57}\) loses at most half a unit. An \(L\)-bit mantissa rounded down loses a relative fraction less than \(2^{1-L}\). Here \(L=26\) for the early matrix and \textbf{\(L=18\)} for the second matrix. The pair masses at the initial date \(t_0=12\) or \(16\) are exact in units of \(2^{-57}\) before packing. Indeed, after division by \(2^{t_0}\) each weight contributes the integer \((2^{27}d_a)2^{30-t_0}\) in these units. For the exact value \(P^0\) with the lag cutoff and the stored value \(p\), we have \[
 p\le P^0\le (1+t2^{2-L})p+t2^{-57}.
\] Indeed \((1-x)^t\ge1-tx\) and \((1-tx)^{-1}\le1+2tx\) for \(x=2^{1-L},\ t\le460\). This also bounds the propagation factor of each absolute error by two. At a fixed real lag the update is an average with nonnegative coefficients of sum at most one. The six bits for the shift suffice since a mass is bounded by the maximum initial weight by fixed-lag injectivity. In particular the relative allowance for the second matrix is \(t2^{-16}\).

If the real cutoff discards a pair, one of the two final values of \(C\) exceeds \(R\), since \(C\) is nonnegative and nondecreasing. For count \(j\) let \(B_j\) be the number in the strip having sum of the increments of \(C\), each rounded up to the next multiple of \(1/1024\), greater than \(R\). These integers are computed by a one-word counting recurrence. A zero keeps the index and a one reaching count \(j\) at time \(u\) increases it by \(\lceil1024\,3^{j-1}2^{-u}\rceil\). Collect all indices above \(1024R\) in one absorbing state. The packed coefficients in \hyperref[resource12]{\texttt{gram\_bound.py}} use base \(2^{T+1}\) for maximum time \(T\), so even their sum is smaller than the base. If \(R\ge T/3\) the true tail vanishes and this test can be omitted.

For each fixed final lag, each word has at most one partner of the prescribed count, by recovering the last bit from the parity of the numerator and inducting. Hence \[
 P_t-P^0\ \le\ d_0\,2^{-t}(B_j+B_k).
\] For the positive terms in (H14) we add the absolute errors times the positive kernel sum over the lag range. The largest possible numerator \(A_t\) is obtained by placing ones as early as permitted by the strict slope condition. Indeed \(C\) decreases as any one moves later, and the counts \(\lfloor t\log_3 2\rfloor\) increase by at most one per step. With \(M=\lfloor A_t/3^k\rfloor\), that sum is bounded by \(1+\lfloor2M/3^s\rfloor\) copies of the positive sum on a full period. Apply the relative error only to the positive stored terms, leaving the negative terms unchanged.

\subsubsection{H.5.2. A bound for every path of frequencies}\label{h.5.2.-a-bound-for-every-path-of-frequencies}

In H.5.2--H.5.4 write \(\lambda_0\) for the constant term of the following frequency bound. The scales \(E_d\) come from Lemma 4.

Write \(G=2^{30}\), \(\lambda_0=\lfloor 0.024G\rfloor/G\) and \(S_d=\max(E_d,0.00067)\) for \(12\le d\le62\). Give each unit \(v\bmod 3^d\) a nonnegative price \(z_{d,v}\), equal on conjugates. We shall certify \[
 \sum_{d=12}^{62}
  \frac{|\chi_d(u)|^2}{S_d^2(\lambda_0+z_{d,u\bmod 3^d})}\le1
                       \qquad(3\nmid u).                            \tag{H15}
\] Every subset of levels obeys the same bound.

Fix a binary time \(t\). On a conductor \(3^i\) take selected prefixes of counts \(j\ge7\) with \(12\le i-j\le62\). Each count can use a different selected family. Its signed difference on this conductor is the weighted exact-conductor projection after the free suffix. Give each selected word mass \(2^{-t}\) at \(C_j\). Write \(P_j\) for the density of its resulting measure on the finest residue space under consideration. Thus on \(i\) digits the density at \(x\) is \(3^i2^{-t}\) times the number of selected words with \(C_j\equiv x\bmod3^i\). Put \(F_j=\sqrt{D^+}P_j\) and \(h_{j,i}=\|\Pi_i F_j\|_2^2\). For the selected words let \(B=3^j2^{-t}\). Group the integers \(c\) by \(y=c\bmod 3^j\) with \(0\le y<3^j\), and put \[
 T_j(\theta)=B\,2^{-t}\sum_y D^+(2^{-t}y)
           \left|\sum_{c\equiv y\bmod3^j}
                       \exp(2\pi i(c-y)\theta/3^j)\right|^2 .
\] With \(d=i-j\) put \[
 X_{d,t,j}=\sum_{v\bmod 3^d\,/\,\{\pm1\},\,3\nmid v}
                      2z_{d,v}\,T_j(v/3^d).
\] Then the sum of squared norms of the joint differences, over any set of conductors, is at most \[
       \sum_{i,j} S_{i-j}^2
              \{\lambda_0(h_{j,i}-h_{j,i-1})+X_{i-j,t,j}\}.           \tag{H16}
\] To prove this, fix the primitive frequency \(\xi\) on level \(i\). The suffix multipliers are \(\chi_{i-j}(2^{-t}\xi)\), up to conjugation. These are reductions of one unit, which may be lifted arbitrarily to precision 62. Apply Cauchy--Schwarz with (H15) as the first factor. The second factor weights the squared transforms of \(F_j\) by \(S_{i-j}^2(\lambda_0+z_{i-j,2^{-t}\xi})\). Parseval gives the term with \(\lambda_0\). At each fixed suffix frequency the sum over the \(3^j\) lifts is \(T_j\), by orthogonality on the prefix address. Pair conjugates to obtain (H16).

For the last assertion, after writing \(q=2^{-t}\xi\) one sums the squared prefix transform with \(q=v+3^d a\) over \(a\bmod3^j\). The inner sum of characters is \(3^j\) exactly when the two numerators agree modulo \(3^j\), and zero otherwise. On that class both weights coincide. Thus the common normalization is \(3^j4^{-t}=B\,2^{-t}\).

\textbf{Checking (H15).} Walk through the ternary tree of primitive units up to conjugation. Mark some vertices. The selection rule affects cost and running time, but the only required property is that every path be covered. Compress each chain between successive marks. Include one root before level 12. The marks carry the following integer upper bounds on the \(1/G\) grid for the normalized squares \(a_d=|\chi_d|^2/S_d^2\).

\begin{itemize}
\tightlist
\item
  \(x\) bounds the term at the mark.
\item
  \(g\) bounds the sum from its parent mark, excluding both ends.
\item
  \(h\) bounds the remaining sum on paths with no more marks. This last number takes a maximum, including all paths discarded with a rigorous upper bound for the future.
\end{itemize}

For a mark other than the root assign an integer \(1\le k\le512\) and put \[
 G z=\max(0,\lceil512x/k\rceil-G\lambda_0).
\] Every other vertex has price zero. Start with 512 units at the root. At each mark subtract \(k+\lceil512g/(G\lambda_0)\rceil\) from the amount left at its parent. With \(v\) units remaining, require \(v\ge0\) and \(512h\le vG\lambda_0\), also at the root. This verifies (H15) by following a single path. Successive branches may each reuse the entire remaining budget. The calculation of \(k\) by a finite optimization only proposes values. The checker verifies every subtraction, every terminal inequality and every nonzero price from the list. No optimality assertion is used.

Use the Appendix A.1 recurrence. A strip covers 243 successive powers of two times its initial unit. At level 12 the 729 starting strips represent \(3^{11}\) units, one from each conjugate pair. For each live core column and every further level take all three lifts of the base unit of the strip. Multiplication by a power of two preserves the three choices. Separate columns may stop at different levels. No column stops unless its cost through the remaining levels is included at its most recent mark.

For a column at depth \(d\) use the least \(H_d\) with \(2^{-H_d}\sum_{a<62-d}\binom{H_d}a<2^{-56}\), taking \(H_{62}=0\). In the notation of Appendix A.1 the padding is \(\max_{12\le d\le62}(t_*(d-12)+H_d)=265\). Including the strip gives \(265+243=508\) columns, within the available 670. The error on each used complex coordinate is less than \(10^{-9}\). For a coordinate stored as \(x2^{-55}\) take \(\lfloor |x|/2^{25}\rfloor+3\) on the \(1/G\) grid. Add the two integer squares, shift right ten bits and add one, giving an upper bound \(p\) for \(2^{50}|\chi_d|^2\). With \(v_d=\lceil2^{40}/S_d^2\rceil\) the integer \(1+\lfloor p v_d/2^{60}\rfloor\) bounds \(G a_d\).

For a descendant \(r\) levels further, the free gaps with total \(t\) have probability \(2^{-t}\binom{t-1}{r-1}\). By convexity as in (49), the sum of the remaining \(a_{d+r}\) on \textbf{any} descendant path is at most \[
 \sum_{t=1}^{H_d}
 |\chi_d(2^{-t}u)|^2
   \sum_{r=1}^{\min(t,62-d)}
       2^{-t}\binom{t-1}{r-1} S_{d+r}^{-2}
     +\frac{62}{2^{56}(0.00067)^2}.
\] The last term is below \(6/G\). The inner coefficients are rounded up on \(2^{-40}\), replaced by their maximum in blocks of eight and multiplied by sums of the earlier \(p\)'s. Shift the product right by 60 and add one per block. An early exit from this summation always leads to a full visit to the children. Only the complete upper bound permits stopping.

The setup and walk check the clock tails and ranges. Each \(p<2^{52}\). The running sum of at most 670 of them fits below \(2^{62}\). Block weights are below \(2^{61}\) and \(v_d<2^{62}\), so the products fit unsigned 128 bits. In the walk the sum used to allow stopping begins at six. Before each increment it is at most \(\lfloor38G/10000\rfloor\). The last increment is less than \(2^{63}+1\), so the result fits in 64 unsigned bits. A vertex is marked whenever the accumulated unmarked sum including its new term would reach \(\lfloor115G/10000\rfloor\). Hence both the stored sum and the gap are below that threshold. The comparison itself adds a term at most \(1+\lfloor p v_d/2^{60}\rfloor<2^{54}+1\). The last level has no unvisited children.

The independent check using 81-column strips and blocks of four waiting times visits 82,944,354 strips and covers 1,097,225,885 terminal columns. It reconstructs the inequality from the 151,698 positive charges. On its \(2^{-46}\) grid the upper numerator is \(70368743983469<70368744177664\). This second check upper bounds the sum on all paths without assuming that an optimizing recursion chose correct allowances.

\subsubsection{H.5.3. Using one frequency in both terms}\label{h.5.3.-using-one-frequency-in-both-terms}

Let \(t\) be a fixed binary time. For an inverse prefix with \(j\) ones put \(c=2^t C\), so the next bit \(e\) gives \((j+e,2c+e3^j)\). At conductor \(3^l\) the free extension with \(d=l-j\) further ones has multiplier \(\chi_d(q)\), with \(q=2^{-t}\xi\) and \(3\nmid\xi\). We use the positive sign in the Fourier transform throughout. Simultaneous conjugation gives the same bounds.

With the coefficients of (H15) write \[
 u_d(q)=\frac{|\chi_d(q)|^2}{S_d^2(\lambda_0+z_{d,q})},
 \qquad \sum_{d=12}^{62}u_d(q)\le1,\qquad G\lambda_0=25769803.
\] Use the weight \(D^+\) in the entire norm. Multiplication by \(\sqrt{D^+}\) preserves conductor spaces above level seven.

Write \(S\) for the sum of the Fourier contributions assigned to the strip matrix at this conductor. It includes the retained fractions and the square-root weight of (P8). Let the remaining medium part be \(Y=\sum_{d\in I}\chi_d(q) X_d\), where \(I\subseteq[12,62]\) and each \(X_d\) is the transform of a weighted prefix population at \(j=l-d\). For a moved row this population is just its exterior, as in H.4. The same \(d\) may therefore occur in the matrix and in \(I\). There is at most one term of \(Y\) per \(d\). No disjointness of their Fourier supports is assumed.

Set \((e_{12},e_{13},e_{d\ge14})=(1800,1450,1050)/1000\). Suppose \(U(v)\ge\sum_{d=12}^{62}u_d(q)/e_d\) whenever \(q\equiv\pm v\bmod3^{13}\), with \(U(v)<1\). Put \(H(v)=1/(1-U(v))\), or any upper rounding of this number. Then \[
 |S+Y|^2\le H(v)|S|^2+
        \sum_{d\in I}e_d S_d^2(\lambda_0+z_{d,q})|X_d|^2.           \tag{H17}
\] Indeed the Cauchy factor on the left side of the product bound is \(1/H(v)+\sum_{d\in I}u_d(q)/e_d\le1\). This proves (H17) even when \(S\) and \(Y\) have the same argument. The constant term of the strip form is already included in \(H\).

For the rightmost sum use the original projection and exterior bounds, replacing \(S_d^2\) by \(e_dS_d^2\). In particular take the projection coefficients afresh with this decreasing sequence. The vertex corrections, which are sums of squares against nonnegative coefficients, increase by the same factor at each depth.

For a complete row we use the remainder and window estimates below, with their coefficients recomputed from the new scales. For a moved term we use the calculation for the exterior. Only after taking the square root of the combined bound in (H17) do we add the separate norm from depths above 62. For that last norm take the smaller of the two \textbf{whole} estimates on the band, using \(4.201\) with the scales through 78 from (5) or \(4.351\) with the scales through 94 from (H26) in \hyperref[h.6.-long-suffixes-and-the-comparison-with-the-limit]{H.6.1}. Every prefix count here lies between 7 and 220, so a single group of 256 consecutive counts suffices.

\textbf{Bounding the lifts.} For each of the \(3^{12}\) conjugate pairs of units at depth 13 we retain three integers \(p,q',r\) bounding, in units \(1/G\), \[
 u_{12},\qquad u_{13},\qquad \sum_{14\le d\le62}u_d
\] on \textbf{every} lift. To combine them with (H15) put \[
 R=\min(r,G),\quad B=\min(q',G-R),\quad A=\min(p,G-R-B).
\] Take \(U=(A/e_{12}+B/e_{13}+R/e_{14})/G\). This maximizes the linear objective over the three upper bounds and the constraint on their sum. Moving available mass towards the largest coefficient can only increase the objective. In particular \(U\le 1/1.05\), so \(1\le H\le21\) after rounding up to the \(1/G\) grid. Values at nonunits will not be used.

The code checks the optimum a second way. For any \(a\ge0\) the value is bounded above by \[
 a+\{p(1/e_{12}-a)_+ + q'(1/e_{13}-a)_+
                       +r(1/e_{14}-a)_+\}/G .
\] This follows by paying \(a\) on the unit budget, then charging the positive excess on the three separate caps. Take the least of these bounds for \(a=0,1/e_{12},1/e_{13},1/e_{14}\) and require that it equal the greedy value exactly.

The tree program uses the same signed coordinates, 729 strips of 243 columns, clock padding, and \(10^{-9}\) coordinate error as H.5.2. Each unit at depth 12 has three lifts, with no stopping before depth 13. Reducing up to sign gives each key at depth 13 once. All further lifts of a live column retain its key.

For clarity, let \(P\) be the upper integer for \(2^{50}|\chi_d|^2\) from that calculation. With \(I_d=\lceil2^{40}/S_d^2\rceil\), take \(x=1+\lfloor PI_d/2^{60}\rfloor\), and charge \(1+\lfloor Gx/(G\lambda_0+Gz_{d,q})\rfloor\) towards \(Gu_d\). At any live node of depth \(d\ge13\), let \(a\) be the accumulated integer \emph{after} depth 13. For a full future estimate use the clock tail in H.5.2 with the same block maxima over eight successive waiting times. It bounds \[
 G\sum_{d<i\le62}|\chi_i|^2/S_i^2
\] by an integer \(b\), including the allowance of six. Consequently the remaining charge is at most \(1+\lfloor Gb/(G\lambda_0)\rfloor\). This upper bound uses only \(z\ge0\) for the future.

At a stop, update \(r\) by the maximum of its old value and the sum of \(a\) and the entire future charge, capped at \(G\) by (H15). The calculation can stop as soon as \(a\ge G\), also by (H15). Otherwise a partial computation of \(b\) that exceeds the stopping test leads to visiting all three children. At the last depth the future is empty, so charging six before division is conservative. The stopping test uses the larger of a fixed allowance and \(\max(0,r-a)\). This controls work only. A small branch still pays its full bound. Induction from the leaves verifies every key. The driver checks the digest of the coefficients, the absence of duplicate keys and coverage of the complete key set.

Here \(P<2^{52}\) and \(I_d<2^{62}\), so \(x\le2^{54}\) and the charge fits in 61 bits. A continued subtotal is below \(G\). At most 670 values of \(P\) enter a running sum. Each clock block has at most eight terms, with coefficient below \(2^{61}\). The product is taken in 128 bits. Before another block is added, the partial charge \(b\) is at most \(G\lambda_0\).

\subsubsection{H.5.4. A matrix for the weighted frequency estimate}\label{h.5.4.-a-matrix-for-the-weighted-frequency-estimate}

Here the last binary date is 347, the strip width is 4000000, and the real lag cutoff is 15. We use a matrix for the first term of (H17) even at counts also contributing an exterior term.

Take \(D=13,\ m=l-D\), where \(m\ge7\). In this section \(D\) denotes precision. Write \(w(y)=D^+(y)\) for the square weight, which is constant on classes modulo \(3^7\). All the selected counts in the matrix are at least \(m\). For \(j\ge k\), put \(r=l-j\) and \(s=l-k\). Define the real kernel \[
 \mathcal K_{r,s}(z)=
 \sum_{\substack{v\bmod3^D\\3\nmid v}}
 H(v)\chi_r(v)\overline{\chi_s(v)}\,\exp(2\pi i vz/3^D).         \tag{H18}
\] Conjugate terms pair off. Let \(P_t(m,j,k,z)\) be the sum of the weights of ordered prefix pairs in the original strip with those counts and \(c-c'=3^m z\), divided by \(2^t\). The upper matrix for the first term in (H17) has entry \[
         3^m2^{-t}\sum_z P_t(m,j,k,z) \mathcal K_{r,s}(z).                 \tag{H19}
\] To see the normalization, a prefix contributes \(2^{-t}\sqrt{w(C)}\,\exp(2\pi i qc/3^l)\chi_r(q)\). The map \(\xi\mapsto q\) permutes the primitive frequencies. Sum over the \(3^m\) lifts of each \(v\). The pair vanishes unless \(3^m\mid c-c'\), and otherwise gives exactly the factor and phase in (H19). The pair then has a common value of \(w(C)\). In particular the rotation by \(2^{-t}\) must be made on \textbf{both} the suffix argument and the prefix phase.

We can enlarge the pair weights before the final address is known. Group the prefixes first by \(c\bmod3^m\). Inside such a group let \(a\) be the number of ones through time 16, capped at 7. Let \(d_a\) be the maximum of the \(2^{-27}\)-rounded weights from H.5.1 on unit lifts of the first \(a\) trits of the common address. These decrease from \(d_0\) to \(d_7\ge w(C)\). For any complex contributions \(v_a\) summed separately by initial count, one has \[
 \sum_{a,b} d_{\max(a,b)}v_a\overline{v_b}
 =d_7\Big|\sum_a v_a\Big|^2+
   \sum_{a=0}^6(d_a-d_{a+1})\Big|\sum_{b\le a}v_b\Big|^2 .
\] Apply this at each \(v\) in (H18), since \(H(v)\ge0\). This proves the enlargement for the complete quadratic form with the intended fractions. It does not assert entrywise domination of a signed cross product by increasing its weight. Below, \(P_t\) denotes the pair array after this enlargement. We use entrywise upper rounding only \emph{after} fixing that array. The coefficients with which those entries are combined are nonnegative.

\textbf{Changing the lag modulus.}

The computation begins with the real-lag calculation of the strip proof. At the smaller of the two counts \(k\) this stores the lag \((c-c')/3^k\). For unequal counts it can omit multiples of 3 when used to pass to a higher common modulus. Indeed the next increase of the smaller count adds a unit at that digit. Such a pair could not satisfy divisibility at the increased count. This omission is used only in the original array.

Here we use the split groups of H.4 with \(34\le l\le220\). Thus \(m=l-13\ge21\), whereas the upper count at time 16 is 10 since \(3^{10}<2^{16}<3^{11}\). Each interior rule in this common-frequency estimate has \(c\ge g+2\) in (H11). A positive retained fraction requires \(i-j\ge g+2\), so \(l>i-g\) gives \(l-j\ge3\).

For each required \(m\) activate a new array when the highest allowed count first reaches \(m\), strictly after the initial time. Its lag is measured in units of \(3^m\) throughout. Keep \textbf{all} lags, including multiples of 3, for \(j\ge k\ge m\) and \(j\le m+D-3\). Counts never decrease. Truncating at this upper count cannot discard a predecessor of a requested cell. For new bits \(e,f\), a pair at lag \(z\) comes from the lag \[
           (z-e3^{j-1-m}+f3^{k-1-m})/2
\] when both previous counts are at least \(m\), with zero terms omitted and the sign reversed on exchanging the words. Require integrality before folding. If \(k=m\) and the second previous count was \(m-1\), use the old array. The input lag there is \((3z+1-e3^{j-m})/2\). At \(j=k=m\) the reflected one-bit case uses \((1-3z)/2\). These are precisely the transitions obtained by subtracting the two binary recurrences for \(c\). Each predecessor contributes half its mass.

At time \(u\) impose the old real cutoff \(|c-c'|\le15\cdot2^u\). The maximum numerator \(A_u\) at the upper count is given by the earliest allowed positions for the ones. Thus an exact lag has radius at most \(\lfloor\min(A_u,15\cdot2^u)/3^m\rfloor\), nondecreasing in \(u\). Keep the signed lag until this radius reaches \(\lfloor3^D/2\rfloor\), then fold modulo \(3^D\) because (H18) is periodic. After folding division by 2 is modular and unique. At the transition the centered representative also handles the previous unfurled array. At a crossing from \(m-1\) enumerate every real lag in the current cutoff with that residue. Once the lower count of the strip exceeds \(m\) such crossings are impossible.

Folding can keep later pairs outside the cutoff. For an exact description retain the cutoff until folding, and on a crossing from the original array, but omit it on internal updates once folded. This gives precisely the unrounded folded calculation. It lies between the versions enforcing the cutoff throughout and never enforcing it, \textbf{as a nonnegative pair measure}. The signed kernel is applied only after allowing for every omitted pair.

\textbf{Rounding the pair measure.}

Let \(C_0=2^{57}\). The array stores mass in units \(1/C_0\) with 26 significant bits, rounding down. The original recurrence starts at time 16, so each pair initially contributes \(2^{14}(2^{27}d_{\max(a,b)})\) integer units before packing. Per update, halving the integer sum loses at most one unit and truncating the mantissa loses less than a fraction \(2^{-25}\).

It matters that a folded cell can receive \textbf{four} predecessors. An absolute error per folded cell cannot simply be averaged by the rule for two real predecessors. Instead, assign the stored mass to the underlying real lags. Before a rounding, lift the old assigned masses by the exact real recurrence. Their folded sums give the values just before rounding, since every allowed bit pair sends a given residue to a unique residue and the union of the cutoff crossings is taken explicitly. Allocate the loss of an integer unit in that slot proportionally among its contributions, charging at most one unit to any individual lag. Apply the same relative truncation to every constituent in the slot. For an empty slot take all assigned masses zero.

Each real lag has at most two predecessors with weights \(1/2\), by parity. In particular, if \(p_z\) denotes this assignment and \(P^0_z\) the corresponding unrounded pair mass with the stated cutoffs, then \[
  p_z\le P^0_z\le (1+t2^{-24})p_z+2t/C_0.
\] Indeed the relative factor is at most \((1-2^{-25})^{-t}\) and the absolute error increases at each step by at most twice one unit, for \(t\le460\). The old array at \(m-1\) has the same estimate. Each requested residue contains at most \[
 L_t=1+\left\lfloor\frac{2\lfloor A_t/3^m\rfloor}{3^D}\right\rfloor
\] real lags.

If a pair was removed, one final \(C\) exceeds 15, since the two prefix sums are nonnegative and nondecreasing. Compute \(B_{t,j}\) by the one-word tail program with each increment rounded up on the grid \(1/1024\). For a fixed lag there is at most one partner of a given count per word. One recovers the last bit from the parity of the numerator and then proceeds backwards. Thus the further missing mass per real lag is at most \(d_0(B_{t,j}+B_{t,k})2^{-t}\).

Let \(k_z\) be the upper integer for (H18) in units \(32\cdot3^D/2^{59}\). Write \(x,y\) for the two nonnegative dot products of the stored integer masses with respectively the positive and negative parts of \(k_z\), and \(P_+=\sum_z(k_z)_+\). An upper bound in (H19) is \[
 \frac{32\cdot3^l}{2^{t+59} C_0}
 \left[x-y+t2^{-24}x+
 L_tP_+\{2t+C_0d_0(B_{t,j}+B_{t,k})2^{-t}\}\right].             \tag{H20}
\] Only the positive part pays for missing mass. Where \(k_z<0\) both the upper rounding of the kernel and the lower rounding of the mass are safe. Multiply (H20) by \(Q^2/6\), \(Q=2^{78}\), and take the ceiling, as for the original strip matrix. The factor \(1/6\) is the same weighted variance normalization as in (P8).

Here is a size check for the two signed 128-bit accumulators. Set \(q=3^{13}\). For \(3\le r,s\le13\) the individual bounds in Appendix A.1 give \(|\chi_r|,|\chi_s|<0.253\) on the units. Parseval in (H18), followed by Cauchy--Schwarz over \(z\), yields \[
 \sum_{z\bmod q}|\mathcal K_{r,s}(z)/(32q)|
 \le\sqrt q\,(21/32)\,(0.253)^2<54 .
\] The error estimate below adds less than two units per rounded coefficient, so \(\sum_z|k_z|<54\cdot2^{59}+2q<2^{65}\). Each mass used in the dot products is below \(2^{62}\), checked before packing. Thus every partial sum has magnitude less than \(2^{127}\). Four such masses fit in an unsigned 64-bit sum. On a crossing the program checks every additional summand for overflow before accepting that update.

\textbf{Computing (H18) with upper rounding.}

The kernel calculation works in units \(1/F,\ F=2^{88}\), until the last conversion. Splitting signed integers into a signed high limb and a nonnegative low limb of 44 bits computes the floor of every scaled product. In particular the low-by-low product is shifted once before adding the mixed terms. The low remainder discarded there cannot affect the second shift. The error in a complex multiplication from these floors is less than three units in Euclidean norm. Signed shifts use C++20. All complex factors have modulus less than two including rounding, by the estimates below. Thus products of limbs, sums of mixed products, and the linear combinations before division fit in signed 128 bits.

The driver forms \(2\pi\) by Machin's formula using 50 terms of each alternating series. The error in \(\pi\) is below \(2^{-170}\). Reduce the angles to \([-\pi,\pi]\) on the \(2^{-125}\) grid. The input angle error is less than four grid units. Through order 64 form the Taylor terms by successively multiplying by the rounded angle, dividing by the index and rounding down on the same grid. An error in any one term contributes at most \(e^4\) grid units to the whole sum because the product of the following denominators is at least the corresponding factorial. The analytic remainder is at most \(4^{65}/65!<2^{-110}\). Rounding the two coordinates to the nearest \(1/F\) therefore gives a root error below two units. Every phase uses at most six such factors, one for each base-16 digit. The resulting error is below 40 units, by the product inequality and the three units allowed at each multiplication.

For each \(1\le r\le D\) use \[
 \chi_r(2a)=
 \frac{\chi_r(a)+\exp(2\pi i a/3^r)\chi_{r-1}(a)}{2},
 \qquad \chi_0=1 .
\] This follows by exposing the first fair bit. The powers of two traverse the units modulo \(3^r\), since \(\nu_3(4^{3^j}-1)=j+1\) by induction. Initialize 128 positions before the first stored value. The error from the zero start thereafter is at most \(2^{-128}\). If the preceding depth has error \(E\) units, the forced term has error at most \(E+44\) units, and the final halving contributes less than two. Summing the geometric series gives the bound \(50r\) units by induction.

Multiply the two stored factors and the exactly represented \(H(v)/32\). Use a radix-three Fourier transform with positive phase, dividing by three at each layer. The input error is below 1,320 units. Each layer increases a bound by less than 50 units by the root and product errors above and the final division. Consequently 5,000 units cover every real and imaginary error with room to spare. Conjugate symmetry makes the exact imaginary part zero, which the calculation tests. Add 5,000 to the stored real part and round upwards when reducing to 59 fractional bits. The normalized transform computed \(\mathcal K_{r,s}/(32\cdot3^D)\), giving precisely the units in (H20).

\subsection{H.5.5--H.5.7. Carry moments and windows}\label{h.5.5h.5.7.-carry-moments-and-windows}

We now bound the two terms in \hyperref[h.5.-the-second-moment-on-a-group-of-ternary-digits]{the frequency inequality (H16)}. All sums in this section are taken at one binary time \(t\) and one count \(j\ge7\), unless an earlier time is indicated.

\subsubsection{H.5.5. Lattice estimates for the projections}\label{h.5.5.-lattice-estimates-for-the-projections}

For a fixed population write \(h_v=h_{j,i_0+v}\) along an interval of consecutive conductors, beginning with its parent \(i_0\ge j\). Since the weighted density is nonnegative, \(h_{v-1}\le h_v\le3h_{v-1}\). The first inequality is Jensen's. For the other, the square of the sum on the three children is at least the sum of their squares.

If \(a_1\ge\cdots\ge a_m\ge a_{m+1}=0\), summation by parts gives \[
 \sum_{v=1}^m a_v(h_v-h_{v-1})
 =\sum_{v=1}^m(a_v-a_{v+1})h_v-a_1h_0
 \le\sum_{v=1}^m(a_v-a_{v+1}-s_v)h_v ,
\] provided \(0\le s_v\le a_v-a_{v+1}\) and \(\sum_v3^v s_v\le a_1\). Thus one can use upper bounds for the individual \(h_v\) on the right. The weights here include any rescaling in (H17). The formula uses a single population on the whole interval. On a singleton the bound is \(h_1-h_0\le(2/3)h_1\).

At a cut of binary length \(t\) use all words in \({\cal J}(t)\) with \(j\ge7\) ones. Here \({\cal J}(t)\) requires \(3^{j_u}<2^u\) at every positive prefix length \(u\). Use the weight of §6.6 as rounded in H.5. Write \[
 c=2^t C=\sum_{\ell=1}^j3^{\ell-1}2^{t-t_\ell},\qquad
 d(c)=Q D^+(C\bmod3^7),\qquad Q=2^{78}.
\] All \(d(c)\) are integers. At fixed \(t,j\) the \(c\)'s are distinct. The last bit is \(c\bmod2\). Removing it gives either \(c/2\) at the same count or \((c-3^{j-1})/2\) at count \(j-1\), proving this assertion inductively.

Fix \(i\ge j\), \(q=3^i\), and denote the three exact sums of \(d(c)\), \(c d(c)\), \(c^2 d(c)\) by \(n,x,v\). With \(h_{j,i}\) from H.5.2, the collision sum gives \[
 Q4^t h_{j,i}
 =q\sum_{c\equiv c'\bmod q}d(c)
 \ \le\ qn+2q\sum_c d(c)\lfloor c/q\rfloor .
\] The weight agrees on a colliding pair. Charge each unordered pair at its larger numerator. There are at most \(\lfloor c/q\rfloor\) smaller possibilities.

For \(y\ge0\) put \[
 R_1(y)=y-q\lfloor y/q\rfloor,\qquad
 R_2(y)=y^2-q^2\lfloor y/q\rfloor.
\] Both are nonnegative, since \(y=aq+r\) with \(0\le r<q\) gives \(R_2=q^2a(a-1)+2aqr+r^2\). For any lower bounds \(Z_e\) for \(\sum_c d(c)R_e(c)\), it follows that \[
 Qh_{j,i}\le
 4^{-t}\left\{qn+2\min\left(x-Z_1,\left\lceil\frac{v-Z_2}q\right\rceil
                      \right)\right\}.                           \tag{H21}
\] We round (H21) up to an integer. Either moment can be used. They give bounds on the same sum, so we take the smaller one.

\textbf{A common shift.}

Take \(L=14\), \(t\ge L\). At time \(L\) and count \(p\) form the list of all initial numerators \(c_0\) in \({\cal J}(L)\). Attach to each \[
 w(c_0)=\min_{y\equiv2^{-L}c_0\bmod 3^{\min(p,7)}}Q D^+(y\bmod3^7).
\] When \(p=0\) the minimum may be taken over units alone, as \(j\ge7\) and every final address is a unit. Every continuation has \(d(c)\ge w(c_0)\), since the later terms of \(C\) are multiples of \(3^p\) in the ternary integers. The minimum over lifts matters when the address is incomplete.

A fixed string of the last \(t-L\) bits, admissible after count \(p\), is admissible after \textbf{every} prefix in this list. All its later slope tests depend on the earlier count only. It gives \[
                    c=X+S,\qquad X=2^{t-L}c_0 ,
\] where \(S\) is one common nonnegative shift. Let \(m_p(t,j)\) count these suffixes ending at count \(j\). Start with \(m_p(L,j)=\mathbf1_{p=j}\) on admissible indices, and use \[
  m_p(u,j)=\mathbf1_{3^j<2^u}
                 \big(m_p(u-1,j)+m_p(u-1,j-1)\big)
\] with absent indices zero. Therefore a permissible choice for (H21) is \[
 Z_e=\sum_p m_p(t,j)
             \min_{S\ge0}\sum_{c_0}w(c_0)R_e(X+S).               \tag{H22}
\] The shifts are integers. Separate minima may be used for the two moments. This step uses the actual complete admissible sets. Applying (H22) after an arbitrary deletion that depends on the initial numerator would require a separate justification.

Both minima in (H22) are finite calculations. The first function has period \(q\) and \(R_2(y+q)-R_2(y)=2qy\ge0\). On \(0\le S<q\) the sums increase between jumps, so it is enough to test \(0\) and \(q-r\) for each positive remainder \(r=X\bmod q\). For example, write \(W=\sum w,\ M=\sum wX\) and let \(B_e\) be the sum at zero. At \(S=q-r\), with \(H\) the mass of the \(X\)'s whose remainders are at least \(r\), the two sums are \[
 B_1+SW-qH,\qquad B_2+2SM+S^2W-q^2 H.
\] All coincident jumps are included. Visiting one such group item by item in descending mass \(H\) gives its minimum at the first item.

For any restricted set of words we can still use (H21) with \(Z_1=Z_2=0\). In particular (H22) is never subtracted for a population defined by an exit test or from a signed pair.

\subsubsection{H.5.6. The weighted window estimate}\label{h.5.6.-the-weighted-window-estimate}

Fix one suffix depth \(d\) in (H16). Use \(\theta=v/3^d\) and \(\beta_\theta=2z_{d,v}\), one term per conjugate pair. In a fibre \(c\equiv y\bmod3^j\) put \(\alpha=y/3^j\) and \(m=(c-y)/3^j\). Then \(m\ge0\) and \(C=B(m+\alpha)\) with \(B=3^j2^{-t}\). Allow any nonnegative weight \(P\) depending on the low seven ternary digits of \(C\). Write \(X(P)\) for \(X_{d,t,j}\) with \(P\) in place of \(D^+\). For an integer \(H>1\) define \[
 G_z=\frac{(2-\mathbf1_{z=0})(H-z)}{H^2}
       \sum_\theta\beta_\theta\cos(2\pi z\theta)
 \qquad(0\le z<H).
\] Let \(Q_f(z;P)\) be \(2^{-t}\sum P(C)f(C,C')\) over pairs at this count with \(c-c'=3^j z\). In each such pair \(P(C)=P(C')\). Write \[
 R_z=\frac{3z^2+(H-z)^2-1}{12H^2},\qquad
 N(P)=\sum_z G_z Q_1(z;P),
\] \[
 U(P)=\sum_z G_z
       \left(Q_{CC'}(z;P)+B^2H^2R_z Q_1(z;P)\right).
\] Then \(N(P),U(P)\ge0\) and, for every \(w>0\), \[
 X(P)\le\left(\frac{11}7+\frac{B(H+1)}{2w}\right)
                    \big(w N(P)+U(P)/w\big).                     \tag{H23}
\]

Indeed let \(S_u\) be the exponential sum in the fibre restricted to \(u\le m<u+H\), with \(u\) ranging through integers at least \(1-H\). Each point is counted \(H\) times. In Cauchy--Schwarz for \(H^{-1}\sum_u S_u\) use the weight \(\Phi(x)=w+x^2/w\) at \(x=B(u+\alpha+(H-1)/2)\). The sum of its reciprocals is at most \((H+1)/(2w)+\pi/(2B)\). To see this, bound one largest sample by \(1/w\). Compare all other samples with the integral over unit intervals directed towards the chosen sample. The reciprocal is unimodal, and on each interval its minimum is the outer endpoint value. The part with negative argument has length at most \((H-1)/2\) in grid units. Integration on the positive half-line gives the stated \(\pi/(2B)\).

The two points \(C\ge C'\) share \(H-z\) window starts. The mean of \(x\) over these starts is \((C+C')/2\), with variance \(B^2((H-z)^2-1)/12\). The mean of \(x^2\) is therefore \(CC'+B^2H^2R_z\). Expansion of the window squares gives \(N(P)\) with weight one and \(U(P)\) with weight \(x^2\). Pairing the two signs of every nonzero lag gives \(G_z\). This proves both assertions, using \(\pi/2<11/7\).

In particular the two forms are nonnegative separately at every low address. On address \(a=C\bmod3^7\), substitute \(w\sigma_a\) into (H23), with \(\sigma_a>0\). Sum over \(a\) and put \(A=B(H+1)/2\) to obtain \[
 X(D^+)\le
 \frac{11}7\left(w N(D^+\sigma)+\frac{U(D^+/\sigma)}{w}\right)
 +A\left(N(D^+)+\frac{U(D^+/\sigma^2)}{w^2}\right).              \tag{H24}
\] The last term involves \(\sigma^2\). Each weight may be rounded up separately on the \(2^{-78}\) grid before expanding any squares. The choices use the complete prefixes at \((t,j)=(178,94)\). If \(n_a,v_a\) are the count and the sum of \(c^2\) there, write \(m=\sum_aD^+(a)n_a\), \(v=\sum_aD^+(a)v_a\). Use \(\sigma_a=1\) if \(n_a=0\) and otherwise \[
 128\sigma_a=\max\{32,\min\{384,\lfloor128\sqrt{v_a m/(n_a v)}\rfloor\}\}.
\] The proof uses only positivity of the scales. In particular they may be selected after inspection of other times or of the costs.

\textbf{Left edge.} We also use \(x=B(u+\alpha)_+\) in Cauchy--Schwarz. Here the reciprocal sum is at most \(H/w+\pi/(2B)\). For a common start \(0\le x\le C'\le x+BH\) when \(C\ge C'\). Because \(2w r\le w^2+r^2\), replacing \(\Phi(x)\) by \(\Phi(C')\) increases this weight by at most \(\min(1,BH/w)\Phi(C')\). Thus a second valid bound for \(X(P)\) is \[
 \left(\frac{11}7+\frac{BH}{w}\right)
 \left(\sum_zG_z Q_{\Phi(\min(C,C'))}(z;P)
 +\min(1,BH/w)\,A_{t,j}\sum_z(-G_z)_+\right),                  \tag{H25}
\] where \(A_{t,j}=2^{-t}\sum P(C)\Phi(C)\). At fixed lag each word has at most one partner. This proves the bound used for the negative terms. Bounds (H23)--(H25) may compete after including their respective outer factors.

\subsubsection{H.5.7. Evaluation by pairs of prefixes}\label{h.5.7.-evaluation-by-pairs-of-prefixes}

Write \(u=t-h\) after peeling off \(h\) bits. At this time a state consists of the two counts \(J\ge K\), the lag \(z\) defined by \(c-c'=3^K z\), and any restrictions on the two prefixes. The pair sum at this stage has factor \(2^{-u}\). For even \(z\), the two possible last bits are \(00,11\). For odd \(z\) they are \(10,01\). Given those bits \(e,e'\), subtract \(e,e'\) from \(J,K\), divide the new numerator difference \[
 \frac{3^K z-e3^{J-1}+e'3^{K-1}}{2}
\] by three to the power of the smaller new count, and order the pair again. Exchange the restrictions and reverse the lag on exchanging the two words. This follows from \(c\mapsto 2c+e3^J\) for a forward step from count \(J\). In particular the recurrence for the constant weight at a valid continuing state is an average of two sums, including both predecessor choices. Two equal counts allow replacing a negative lag by its opposite with the restrictions exchanged. A nonzero lag with unequal counts cannot be divisible by three in this recursion. Indeed the removed endings have \(j-J\) and \(j-K\) ones. The second ending contributes a unit times \(3^K\) to the final numerator, while the first contributes a multiple of \(3^{K+1}\). The original difference was divisible by \(3^j\) and \(j>K\). This also rules out lag zero at unequal counts.

At time \(u\), define \(M_J,L_J,V_J\) as the sums of \(P,PC,PC^2\), divided by \(2^u\), over the words allowed in the first coordinate. Use \(K\) for the second. Only in the backward pair calculation do we set entries with a count below seven to zero. The forward calculation of the one-word moments must keep arrivals at seven from six. Sum over the two possible last bits, updating \(C\) by \(0\) or \(3^{J-1}2^{-u}\) for a word ending at count \(J\). Until the seventh one, keep the partial address \(C\bmod 3^7\) and the unweighted moments for each address. Apply the weight when that one fixes all seven digits. Every continuing pair has the same low address in both coordinates. If the two previous counts are at least seven the address does not change in either coordinate.

At an equal-count zero lag the words coincide. Use the exact moments of the intersection. At every other lag the injective pairing gives upper bounds \(\min(M_J,M_K)\) for constant weight and \(\sqrt{V_JV_K}\) for weight \(CC'\). The product increases from its predecessor by at most \(\delta_J C'+\delta_K C\), where \(\delta_J=3^{J-1}2^{-u}\). The increase is nonnegative. On a positive coefficient continuing the recurrence, add at most \[
 \min\left(\sqrt{V_JV_K},\
 \delta_J\min(L_K,\sqrt{M_JV_K})+
 \delta_K\min(L_J,\sqrt{M_KV_J})\right).
\] The mixed bounds follow by Cauchy--Schwarz on the pairs. There is no increase to charge for negative coefficients. For the \(B^2H^2\) correction one may propagate \(G_zR_z\) with the constant test or bound its sum by the sum of its positive coefficients times the single-word mass.

The other options use \(A_J=wM_J+V_J/w\). For the centred test with weight \(w+CC'/w\), bound the sum by \(\sqrt{A_JA_K}\) and the increase by \(\min(1,2\delta_J/w)\sqrt{A_JA_K}\). This follows from the same product estimate, using Cauchy--Schwarz on each of the two mixed terms. For (H25) use \(\min(A_J,A_K)\) and \(\min(1,\delta_J/w)\min(A_J,A_K)\) by the inequality for \(\Phi\). In both options the weight at a meeting is \(\Phi(C)\).

\textbf{Stopping and the lower boundary.} Stop a chosen branch by paying the full upper bound for a positive coefficient and zero for a negative one, unless the exact meeting rule is used. If a signed table continues beyond a forbidden count or at \(K=7\), there is an additional convention. Pay the positive contribution in full at the current state. For a negative coefficient pay for the formal predecessors introduced by the table. Indeed if \(X\ge0\) is the current sum and the formal predecessor average satisfies \(0\le P\le U\), then \(-aX\le-aP+aU\) for \(a\ge0\). The table continues with \(-aP\), so adding \(aU\) suffices. Bound \(P\) by the same upper bounds with every one-word moment replaced by the average of its values at the two previous counts, below seven taken as zero. In each coordinate both previous counts occur once, so Cauchy--Schwarz for two terms gives the square-root version and taking the smaller sum gives the minimum version. This pays even if one of the earlier counts was allowed but the current one is forbidden. No such payment is needed at a terminal layer. A count below seven can never return to seven in that coordinate during removal.

\textbf{Exterior restrictions.} We explain precisely the additional option at \(d=12,13\) in H.4. At fixed \(t,j\) let \(I(W)\) be the condition \(2^v\le W3^{j_v}\) for all \(1\le v\le t\) on the retained slope-restricted words, and \(O(W)\) its complement there. Use \(W=4000000\). Put \(W'=2^{t+z_*/12}3^{-j}\) for an integer \(z_*\) in the table below. For the linear exact-conductor difference \(\Delta_i\) at \(i=j+d\), \[
 \Delta_i(\mathrm{all})=\Delta_i(I(W))+\Delta_i(O(W'))
                  +\Delta_i(I(W'))-\Delta_i(I(W)).
\] Use the short matrix on the first family and (H16) on the second. Since the two inside conditions are nested, the last difference has direct cost at most \(2^{-t}|\#I(W')-\#I(W)|\delta_{d,1}\). Here each suffix difference has mean zero, so either sign costs at most its positive mass. This term is included before the common cap on the direct contribution. Moving a count leaves the charges at unselected conductors in place.

After removing \(h\) bits with \(a\) ones, the exit at the current boundary is exactly \(3^{12a}>2^{12h+z_*}\). Let \(F_h\) be the least nonnegative \(a\) for which this holds. The inside moments therefore use \(j_u\ge\max(0,j+1-F_{t-u})\) at each time \(u\). Compute exterior moments by subtraction before rounding. In the pair recurrence each word has its own flag indicating whether an exit has occurred at or after the current boundary. Set the flag when \(a\ge F_h\), retaining it once set. The eligible prefix population is the whole family if the flag is set and the exterior family otherwise. The earlier exterior moments include an exit at their own boundary. This gives the induction on \(h\), including the formal predecessor bound above. At a meeting, both restrictions refer to the same original \(t,j,z_*\), so their intersection has the smaller of the two masses and the smaller quadratic moment. Until then retain both flags when collecting coefficients.

{\def\LTcaptype{none} 
\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}rrl@{}}
\toprule\noalign{}
Suffix depth & Window length & Choices of \(z_*\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & 32768 & 45, 48, 52, 55, 58, 61, 64, 67 \\
13 & 49152 & 29, 32, 35, 38, 41, 44, 47, 51 \\
\end{longtable}
}

For this exterior option use (H21) without any remainders, and bound the centre correction by its positive coefficients. Each moved conductor uses one exterior population. At the other conductors the complete population remains available. In particular the common bound (H15) is applied just once to the selected spectral terms in a given estimate.

\textbf{Finite precision.} The full windows have lengths \(131072\) at depths 12--14 and 27--40, \(196608\) at 15--26, \(98304\) at 41--50 and \(65536\) at 51--62. Evaluate cosines with Appendix A.1, using the phase error below \(2\cdot10^{-12}<2^{-35}\). Shift the real part from 55 to 35 fractional bits downwards and add two of the latter units, taking the zero phase exactly. The sum of the positive frequency weights in units of \(2^{-30}\) is below \(2^{52}\). The cosine numerator has magnitude below \(2^{36}\). In \hyperref[resource13]{\texttt{allocated\_phase.cpp}} the denominator is \(2^{30}H^2\). Passing from 35 to 46 fractional bits contributes \(2^{46-35}=2^{11}\) to the numerator. The other factor \((2-\mathbf1_{z=0})(H-z)\) is at most \(2H\), so the signed numerator fits in 128 bits. Round each \(G_z\) upward. For the shorter exterior windows, multiply each retained coefficient at \(z<H\) from length \(n=131072\) by the positive factor \((H-z)n^2/((n-z)H^2)\) and round upward. This changes exactly the tent factor. All pair weights at this stage are nonnegative.

Panel subdivision of the lag sum is allowed by linearity. The recursive coefficients are added only at equal states, then rounded towards larger signed values, also when halving. This increases an upper estimate since each remaining pair sum is nonnegative. The main unmasked tables peel at most 102 bits and the exterior tables at most 84, always stopping by time 16. Truncations of lag, count difference and small coefficients use the stopping rule above. Round one-word moments up on \(2^{-58}\) and slopes and roots on \(2^{-29}\). For a meeting, fix the rounded address weight before forming the exact moment, including any restriction or linear combination. Take a single upward rounding on \(2^{-58}\). If the meeting coefficient is negative use \(\max(0,\lceil2^{58}x\rceil-1)2^{-58}\) for the nonnegative moment \(x\). This is a lower bound even at a grid point. The absolute coefficient totals in each tally are below \(2^{60}\), and the integer roots are at most \(2^{30}\). The products and the two mixed corrections fit signed 128-bit arithmetic. The code uses integer comparisons for all final choices of an upper bound.

\subsection{H.6. Long suffixes and the comparison with the limit}\label{h.6.-long-suffixes-and-the-comparison-with-the-limit}

\subsubsection{H.6.1. Two estimates on the same ternary tree}\label{h.6.1.-two-estimates-on-the-same-ternary-tree}

Set \(e_i=E_i\) for \(12\le i\le78\) as in Appendix A. For \(79\le i\le94\) in order take \(10^9 e_i\) equal to \[
 \begin{gathered}
 69493,\ 64535,\ 60318,\ 55659,\ 52288,\ 48498,\ 45272,\ 42220,\\
 39154,\ 38401,\ 34100,\ 32000,\ 29800,\ 27900,\ 26100,\ 25000.
 \end{gathered}
\] For \(i>94\) take \(e_i=e_{94}\). The scaling factors are positive and nonincreasing. The two claims are \[
 \begin{split}
 |\chi_{94}(\xi)|&\le e_{94},\\
 \sum_{i\in I} |\chi_i(\xi)|^2/e_i^2&\le4.351
 \quad \text{if }\min I\ge12,\quad\max I-\min I<256.              \end{split}
 \tag{H26}
\] Here \(\xi\) is a ternary unit, reduced at each index. The second claim concerns one unit throughout. It uses the listed \(e_i\) as scales and does not require a separate pointwise estimate at each intermediate depth.

For \(q\ge1\), stripping \(q\) gaps and applying Jensen gives \[
 |\chi_{i+q}(\xi)|^2\le\sum_{t\ge q}2^{-t}\binom{t-1}{q-1}
                                     |\chi_i(2^{-t}\xi)|^2 .
\] If \(\min I>94\), use \(q=\min I-94\) simultaneously. All denominators are unchanged and the shifted unit remains common. It suffices to bound the sum from 12 to 349 inclusive. At level \(n\le94\) take \(s_n\) least with \[
 2^{-s_n}\sum_{l<349-n}\binom{s_n}l < 2^{-56}.
\] Summing the clock probabilities at each \(t\ge1\) over all positive gap counts gives \(1/2\). Hence every continuation of the unit at level \(n\) has normalized sum bounded by \[
 \sum_{i=12}^n|\chi_i(\xi)|^2/e_i^2+
   \frac1{2e_{94}^2}\sum_{t=1}^{s_n}|\chi_n(2^{-t}\xi)|^2+
   \frac{349\cdot2^{-56}}{e_{94}^2}.                              \tag{H27}
\] This bound is used also at the last level \(n=94\). The last term is less than \(0.001\).

To work past the usual 128-bit modulus, write a residue uniquely as \(x=Aq+r\), with \(q=3^{78}\), \(0\le r<q\). At level \(d>78\) reduce \(A\) modulo \(L=3^{d-78}\). Doubling uses \(r'=2r\bmod q\) and \(A'=2A+\mathbf1_{2r\ge q}\bmod L\). The lifts add \(0,L,2L\) to \(A\). Let \(m=\lfloor q/2^s\rfloor\in[2^{61},2^{62})\), \(k=\lfloor r/2^s\rfloor\). Then \[
 v=\left\lfloor k\lfloor 2^{124}/m\rfloor/2^{62}\right\rfloor,
 \qquad |v/2^{62}-r/q|\le 2^{-60}.
\] The ratio approximation costs at most \(2^{-61}\), and the reciprocal and final truncation each cost at most \(2^{-62}\). Use \(\lfloor(2^{62}A+v)/(2^{18}L)\rfloor\) for the 44-bit angle, reduced modulo \(2^{44}\). Its error on the circle is at most \(2^{-44}+2^{-60}\) as in Appendix A.1. The products fit unsigned 128 bits even for \(d\le112\), since \(3^{112-78}<2^{54}\).

Use Appendix A.1. Take \(a_h\) least with \(2^{-a_h}\sum_{l<h}\binom{a_h}l<2^{-34}\) and \(a_0=0\). The initial padding is \(\max_{12\le n\le94}(a_{n-12}+s_n)=1005\). Each \(s_n\ge a_{94-n}\). At each node use all 243 core columns. For the first test in (H26) include also the \(a_{94-n}\) preceding columns. For the second test in (H26) use the \(s_n\) preceding columns in (H27). Then the stored values have at least \(a_{n-12}\) columns of initialization. At level 12 the cyclic computation starts 72 steps early at each new depth. Above 78 use the decomposition of a unit into a residue modulo \(3^{78}\) and its quotient, with doubling and lifting as in the preceding calculation. The two terminal tests share the same exact sequence of units.

Use \(2^{-55}\) for the complex grid. To stop early, require the maximum stored absolute value on the first test to be at most \(24999/10^9\). At 94 require the same estimate on any remaining nodes. The rounding and initialization allowance and the omitted mass on later lifts together are bounded by \[
             112\cdot3\cdot10^{-12}+12\cdot2^{-72}
                         +2\cdot2^{-34}<10^{-9}.
\] This follows from the directed phase error calculation in Appendix A.1 with the split quotient for the extended moduli. The extra \(2^{-34}\) covers the chance of exceeding \(a_{94-n}\) when stripping the remaining gaps. This proves the first test once all nodes are covered.

For the second test and stored coordinates \(x,y\) in grid units take \[
 u=(\lfloor|x|/2^{25}\rfloor+3)^2+
      (\lfloor|y|/2^{25}\rfloor+3)^2,\qquad
 f_i=\lceil 2^{24}/e_i^2\rceil .
\] These enlarged components pay for the same \(10^{-9}\) allowance on the \(2^{-30}\) grid. Thus \(1+\lfloor u f_i/2^{64}\rfloor\) bounds the normalized square in units \(2^{-20}\). Double the first sum in (H27) and add the second sum priced at \(f_{94}\), without the factor \(1/2\). Require the result at every stopped node to be at most \(\lfloor4.35\cdot 2^{21}\rfloor=9122611\). Here \(f_i<2^{55}\) and the components are at most \(2^{30}+5\). Products fit in 128 bits and the sums of at most \(1450+2\cdot112\) such integer charges fit in 64 unsigned bits. This includes the partial sum before removing the preceding columns by subtraction.

The tree calculation begins at level 12 with the first 729 groups of 243 powers of two. They account for one member of each conjugate pair, since two generates the units and \(729\cdot243=3^{11}\). At every unstopped node use all three lifts. In particular a node passes only when \textbf{both} tests pass, including at 94. The aggregate counts give 610,677,498 visited groups, of which 203,558,923 branched and 407,118,575 stopped. Thus \(729+3\cdot203558923=610677498\). At each level after the first, the check also equates the number of visits to three times the preceding branching count. Three groups reach depth 94. The largest integer in the second test at a stopped group is 9,122,611. At depth 94 it is 8,861,155, and the largest stored amplitude at that depth rounds up to \(23935/10^9\). The earlier stops use the larger allowed amplitude \(24999/10^9\). Adding the last term in (H27) to the normalized price still gives strictly less than \(4.351\).

For \(n\ge94\) we use \[
         |\chi_n(\xi)|\le e_{94}\min(1,(425/n)^{5/2}).            \tag{H28}
\] The first part of (H26) and removal of one gap at a time suffice through 425. For larger \(n\) use Appendix A.4--A.5 with terminal depth 94 and onset 425 throughout. In (52) the ratio for row \(j\) and depth \(n\) is bounded on \(l\le n\le u\) by \[
 \min\left\{(u/425)^{5/2},\
 \left(1+\frac{j}{\max(425,l-j)}\right)^{5/2}\right\},
\] omitting the first term on a half-line. For a stopped row, \(n-j\le94\) and this comparison pays the whole terminal bound.

To be explicit, stop at the \((n-94)\)-th one. For paths stopped within a binomial row, retain their ordinary probabilities and use the full terminal cost. The comparison above bounds that cost also for every extension to the nominal length of the row. Use cancellation on a group of terms only if the largest count in it is at or before the stop for the entire interval. If a no-progress term occurs, use the maximum of one and the unknown worst ratio at the current depth in the induction. A strict contraction precludes a ratio exceeding one.

For \(2\le m<3200\) begin at \(z=\max(426,\lceil0.6309m\rceil)\). Try the half-line first. If necessary divide it at \(z\) plus the successive offsets \(4,14,32,64,128,256,512,1024\), retrying the half-line after each accepted interval. For \(m\le460\) the two-bit test is available. The other tests use (53) with the six periods of Appendix A.3. Round binomial probabilities, phase allowances and ratios upwards to the \(2^{-64}\) grid. For (53) use the positive variation of the enlarged weights themselves, applying (51) to that whole nonnegative sequence. The two-bit test uses the identity \(p_{m-1}(j)=2(m-j)p_m(j)/m\) for the binomial probabilities. All 3,997 pieces pass. The largest upper ratio is \(18430605766505212344/2^{64}<1\) at \(m=270\). For \(m\ge3200\), \((0.6309-0.56)m\ge18+94\). The main part of (54) is unchanged and the tail decreases with the increase of onset. The large-phase test remains below one. This proves (H28).

\subsubsection{H.6.2. The long part of a finite band}\label{h.6.2.-the-long-part-of-a-finite-band}

Fix a time \(t\), a conductor \(3^l\) and counts \(j\) in a set \(J\) of diameter at most 255 with \(l-j\ge12\). At any one primitive frequency the suffix arguments reduce the same unit \(u=2^{-t}\xi\). Thus \[
 \left|\sum_{j\in J}\chi_{l-j}(u)X_j\right|^2
 \le4.351\sum_{j\in J}e_{l-j}^2 |X_j|^2 .
\] Use this inequality on the interval of suffix lengths beginning at \(\max(63,a+1-j)\) for a short band \((a,b]\). Absent terms are zero. Partition counts by \(\lfloor(j-\lfloor t/2\rfloor+128)/256\rfloor\). Apply Parseval and H.5.5 to these decreasing coefficients, with the factor \(1/6\) on the squared estimate. Add the resulting norms to the bound from the other parts by the triangle inequality. For a band where we use this alternative on the whole interval, a subset of counts with \(a+1-j\ge12\) in each group can be charged jointly and the others separately. Individual estimates retain the envelope in Lemma 4 below 94 and may use the smaller of that envelope and (H28) from 94 on. When using the original scales \(E_i\) one may still use their factor \(4.201\) from Lemma 4. The scales \(e_i\) use their own factor \(4.351\) throughout.

\subsubsection{H.6.3. Overlapping record cylinders}\label{h.6.3.-overlapping-record-cylinders}

For the comparison at infinity in \hyperref[appendix-f.-crossing-weights-and-changes-of-scale]{Appendix F} we sharpen (7) to \[
                     \langle\mathbf1_{3\nmid y}H_j(y)\rangle<1.282
                     \quad(j\ge1).                               \tag{H29}
\] For \(i\le19\) enumerate the positions \(t_1<\cdots<t_i\) with \(t_i\le\lfloor i\log_2 3\rfloor\). A later last position has slope below one. Put \(G=3^i2^{-t_i}\). Write \(A_i\) for the sum of \((G-M_{t_i-1})_+\) over these vectors with factor \(3^{-i}\). This is the amount included in Lemma 5 for a new record at the \(i\)-th one. In computing \(H_i\), lift the previous array to three identical copies and update the entry at \(C_i\bmod3^i\) by taking the maximum with \(G\) for each vector. Let \(B_i=\langle H_i-H_{i-1}\rangle\), where \(H_0=1\). These increments vanish off the units.

On any vector, the running maximum through the first 19 ones is at most \(H_{19}\) at the indicated residue. Retaining every subsequent positive payment as in Lemma 5 gives an upper bound also for the supremum, including at depths \(j<19\). This permits subtracting \(\sum_{i=1}^{19}(A_i-B_i)\) from the infinite estimate there. The difference exceeds \(0.071833112553\), so the upper bound \(1.353060\) in the proof of Lemma 5 implies (H29).

All these maxima are multiples of \(2^{-30}\). The two calculations visit \(73\,874\,261\) vectors each. One computes the residue incrementally. The other forms the numerator cleared by \(2^{30}\) first and applies the modular inverse once. The cleared numerator is less than \(19\cdot3^{19}2^{30}\). The product with the inverse is below \(2^{128}\). The site array needs fewer than 256 different scores, so a byte suffices to index them. Total scores are computed with 128 bits and checked before reducing to 64 bits. For an additional check through \(i=11\) one can compute the maximum by the first gap, \[
 H_i(y)=\max\left(1,\ \max_{2^ty\equiv1\bmod3}
       \frac3{2^t} H_{i-1}\left((2^ty-1)/3\right)\right).
\] Only positive \(t\le\lfloor i\log_2 3\rfloor-i+1\) can give a value above one. Indeed a word of length \(r\le i\) beginning there ends at a time at least \(t+r-1\).

\subsubsection{H.6.4. A residue-dependent denominator}\label{h.6.4.-a-residue-dependent-denominator}

The terminal sum uses a function \(\gamma_6\) constant modulo \(3^6\). For \(0\le r<729\) the \hyperref[resource14]{input table} gives \(256\gamma_6(r)\) as an integer, indexed from zero. The function has sum zero over a period, vanishes on multiples of three and is at least \(-1/2\) everywhere. For \(j\ge6\) use \(\widetilde H_j=H_j+\gamma_6\). It is positive and measurable on the first \(j\) trits, has the same mean on units as \(H_j\) and increases weakly with \(j\). Lemma 6 applies to this range, starting its decomposition with the positive weight at \(j=6\) and retaining the same successive differences thereafter.

Here is the version of (8) used with this denominator. After 25 bits write \(a=r_{25}\) and let \(K_{25}\) be the larger of \(M_{25}\) and \(H_{\min(a,14)}(C^{[25]})\). At time \(m>25\) take \(K_m=\max(K_{m-1},G_m)\). Define \[
 W_m'=K_m+
 \begin{cases}\gamma_6(C^{[25]}),&a\ge6,\\
                -1/2,&a<6 .
 \end{cases}
\] Every continuation with final count \(j\ge6\) has \(\widetilde H_j(C^{[m]})\ge W'_m\) since its first \(\min(a,14)\) trits are unchanged and its later record is included. The weights \(W'_m\) are positive and nondecreasing for each word. In the proof of (8) divide first by the common \(\widetilde H_j\), then bound the individual nonnegative summands using \(W'_m\). With \[
 U(m,j)=\mathbb E[\mathbf1_{r_m=j}/W'_m],\qquad
 V(m,j)=\mathbb E[2C^{[m]}\mathbf1_{r_m=j}/W'_m]
\] the result is \[
 \langle P_j^2/\widetilde H_j\rangle
                 \le 3^b 2^{-m}U(m,j)+V(m,j)                     \tag{H30}
\] for \(6\le j\le b\).

To initialize at \(m=144\), enumerate the first 25 bits, grouping by \(a\), \(2^{25}K_{25}\) and the first six trits when available. Keep both the number of prefixes and the sum of their cleared carries. Split the remaining \(n=119\) bits at the maximum of their relative slope as in §2.3. Suppose the two walks have lengths \(i,n-i\), counts \(b',e\), numbers of realizations \(p,r\) and total scaled carry sums \(u,v\) as in §2.3. For a fixed prefix with cleared carry \(c=2^{25} C^{[25]}\) the sum of \(3\cdot2^{144}C^{[144]}\) over these pairs is \[
       3cpr\,2^n+3^a\left(u r\,2^{n-i}+3^{b'}p v\right).
\] The record for each pair is \(\max(K_{25},3^{a+b'}2^{-25-i})\). Thus multiplying the two grouped sums by the rounded-up reciprocal on the \(2^{-112}\) grid, then undoing the scalings and averaging, suffices. For \(a<6\) the reciprocal used is the upward rounding of \(2/K_{144}\), at least \(1/(K_{144}-1/2)\) since \(K_{144}\ge1\). A second calculation obtains the walk counts and carry sums by subtracting all proper maximum splits. The two agree on both vectors.

For \(m>144\) write \(p(m,j)=2^{-m}\binom mj\), \(g=3^j2^{-m}\) and \(B=\max(1,g)-1/2\). Let \(P\) now denote Pascal averaging from the preceding line. Monotonicity and \(W'_m\ge B\) give \[
 \begin{split}
 U(m,j)&\le\min(PU,\ p(m,j)/B),\\
 V(m,j)&\le PV+\frac g3\min\big(U(m-1,j-1),p(m-1,j-1)/B\big).
 \end{split}                                                       \tag{H31}
\] Only a final one adds to \(2C^{[m]}\), with probability \(1/2\) cancelling the factor two. Through \(m=1400\) round these bounds up in units of \(Q^{-1}=2^{-56}\). Later use just Pascal averaging and add one grid unit to each evaluated \(V\). Indeed \(W'_m\) is at least half the running maximum of 1 and all slopes. As in §2.3 the omitted contribution to \(2C^{[m]}/W'_m\) even before restricting to any count has expectation at most \(2(0.966)^{1400}/0.034<1/Q\).

\subsubsection{H.6.5. The five comparisons from level 680}\label{h.6.5.-the-five-comparisons-from-level-680}

For each shift \(e=0,20,40,60,80\) put \(k_0=680-e\). Up to level 4300 use the five lists \hyperref[resource15]{600}, \hyperref[resource16]{620}, \hyperref[resource17]{640}, \hyperref[resource18]{660} and \hyperref[resource19]{680}, indexed by \(k_0\). Each row stores the level \(b\), width \(d\) and offset \(c\), where \(k_0\le b\le4300\) and \(0\le c\le6\). The exposure is \(m=\lceil b\log_2 3\rceil+c\). For example, the first row \((600,20,1)\) gives \(m=952\). In H.6.5 only, set \(K=37400\). From 4301 to \(K-1\) use \(c=5\) and \[
 d_b=\max\{\lfloor b/17\rfloor,\,
           \min(780,530+\lfloor(b-4300)/6\rfloor)\}.
\] From \(K\) onwards take \(d_b=\lfloor b/17\rfloor\). Every width lies between 20 and \(b/4\) and every increment is zero or one, including the joins. Each exposure is used for one level in (F12). Exposures need not increase with the level.

Write \(L_j\) for the right side of (H30), \(s=b-d_b+1-j\) and \(c_0=1.282/4=641/2000\). Use the counts in \(\lfloor m/2\rfloor\pm\lfloor\sqrt{10m}\rfloor\), inclusive. They lie in \([6,b]\) in all the finite rows. The fees allowed for either type of coefficient in (F12) are as follows.

\begin{itemize}
\tightlist
\item
  Each count may cost its full mass \(p(m,j)\). Use this also for all counts outside the retained range.
\item
  For \(s\ge94\), the individual option costs \(\sqrt{c_0 L_j}\,(1/40000)\min(1,(425/s)^{5/2})\).
\item
  For any set of counts in one block of length 256 with \(s\ge12\) the joint option costs \(\sqrt{c_0\cdot4.351\sum_j L_j e_s^2}\), with \(s\) evaluated separately for each \(j\) in the sum.
\end{itemize}

The individual argument of §3.1 uses (H28) throughout the band. For the last option apply Lemma 6 with the increments of \(\widetilde H_j\) from H.6.4 and use (H26) since every conductor index \(i>b-d_b\) has \(e_{i-j}\le e_s\). The \(1/4\) comes from the half first norm, squared. Consequently it is permissible to test several subsets and retain the cheapest complete partition for each level.

For precision, put \(Q=2^{56}\). With upper grid numerators \(U_j,V_j\) for the moments, take \[
 \ell_j=\left\lceil\lceil Q3^b/2^m\rceil U_j/Q\right\rceil
                    +V_j+\mathbf1_{m>1400}\ge Q L_j.
\] For an individual charge with amplitude \(u_s\), use \(1+\lfloor\sqrt{\lfloor\ell_j\lceil2^{88}c_0 Q u_s^2\rceil/2^{88}\rfloor}\rfloor\). For the joint charge take the sum of \(\lceil c_0\cdot4.351\,Q\ell_j e_s^2\rceil\) and use one plus the floor of its square root. Both results are in units of \(1/Q\). Up to 4300 test subsets against the full mass. From 4301 also allow the individual option, used alone against full mass from 10300 where every retained \(s\ge94\). To select a subset, order by the integer part of the squared charge divided by the alternative fee, and try each initial segment. Counts of mass below 32 grid units or with \(s<12\) are left out of the joint option. This ordering affects only which choices are tested. The two calculations use opposite orders for the Pascal updates and for traversing the selected subsets.

The finite check covers \(183\,800\) entries of five schedules and \(36\,810\) distinct triples \((b,d,m)\). The Pascal entries are below \(4Q\) through 1400, and this bound is preserved by averaging. To sum the rounded masses, the initial total is less than \(Q+300\), and the increase is at most \(m+1\) per new line with \(m<65000\). These operations fit in signed 64 bits. The larger integer products use arbitrary precision.

\textbf{Infinite remainder.} Return to the full estimate in Lemma 7 with \(m=\lceil b\log_2 3\rceil+3\) and its original record weight. In this remainder \(c\) denotes a constant independent of the offsets in the five lists. Set \[
 g=0.2075-1/17-1/K,\qquad U=1/40000,\qquad
 A=\sum_{i=22}^{43}\frac1i,\qquad c=0.55+5/132 .
\] On the retained range at \(b\ge K\) we have \(s\ge gb-(m+1)/20\ge94\) since \((g-0.0795)K>95\). Use (H28) in (12), replacing the amplitude and onset there by \(U\) and 425. The coefficient of the mass at every level in (F12) contains \(\ln 2/d_b\). A change of width adds \(b_1/d_b\) just once per seventeen levels. Since \(A>\ln 2\) and \(c>0.587\), an upper bound for the rest of (F12) is \(\max(1,b_1/0.587)\) times \[
 \frac{17\cdot2.16 U}{1-17/K}(425/g)^{5/2}K^{-9/4}
 \left[A(1/K+4/9)+c(1/K+4/(9\cdot17))\right]
 +\frac{(A+c)255.2}{\lfloor K/17\rfloor}(2.718)^{-32}.
\] Indeed the summand after estimating \(1/d_b\) has power \(-13/4\). Bound the first term of each progression at \(K\), then integrate from \(K\) and divide by the respective step. For the discarded counts sum \(2\exp(-0.0079 b)\) geometrically, using \(0.0079K>32\). The fourth root of \((425/g)^{10}/K^9\) is rounded up at twenty decimals and checked by fourth powers. Including the first adjustment of width and the finite entries, using \(\ln2<0.693148\), gives the five bounds at the end of Appendix F. The weighted terminal fee there enters §6.10 once.

\section*{Index of calculation files}\label{resources}
The paths below are relative to the source archive. Appendix E and the two README files give the reproduction instructions.\par
\begingroup\small\raggedright
\phantomsection\label{resource6}\nolinkurl{certificate/README.md}\par
\phantomsection\label{resource5}\nolinkurl{certificate/classes.py}\par
\phantomsection\label{resource2}\nolinkurl{certificate/descent.py}\par
\phantomsection\label{resource1}\nolinkurl{certificate/lowtrits.py}\par
\phantomsection\label{resource7}\nolinkurl{harmonic-certificate/README.md}\par
\phantomsection\label{resource4}\nolinkurl{harmonic-certificate/evaluation/check.py}\par
\phantomsection\label{resource9}\nolinkurl{harmonic-certificate/evaluation/nested.py}\par
\phantomsection\label{resource10}\nolinkurl{harmonic-certificate/evaluation/rates.py}\par
\phantomsection\label{resource8}\nolinkurl{harmonic-certificate/limit/README.md}\par
\phantomsection\label{resource14}\nolinkurl{harmonic-certificate/limit/gamma.json}\par
\phantomsection\label{resource15}\nolinkurl{harmonic-certificate/limit/plan600}\par
\phantomsection\label{resource16}\nolinkurl{harmonic-certificate/limit/plan620}\par
\phantomsection\label{resource17}\nolinkurl{harmonic-certificate/limit/plan640}\par
\phantomsection\label{resource18}\nolinkurl{harmonic-certificate/limit/plan660}\par
\phantomsection\label{resource19}\nolinkurl{harmonic-certificate/limit/plan680}\par
\phantomsection\label{resource11}\nolinkurl{harmonic-certificate/spectral/arrival_envelopes/rim_overlap.py}\par
\phantomsection\label{resource13}\nolinkurl{harmonic-certificate/spectral/row_projection/allocated_phase.cpp}\par
\phantomsection\label{resource12}\nolinkurl{harmonic-certificate/spectral/row_projection/gram_bound.py}\par
\phantomsection\label{resource3}\nolinkurl{harmonic-certificate/thresholds.json}\par
\endgroup

\section{Acknowledgment}\label{acknowledgment}

OpenAI Codex assisted with mathematical exploration, proof checking, and manuscript preparation. Anthropic's Claude assisted with the \href{https://github.com/shaikidris/CollatzDescent220-Palomar/tree/17dedc81c7690142ce7bbb0a39932890851e2ad3}{Lean 4 formalization} of the bound \(p(2^{220})>0.500888187\). Google's Gemini assisted with code optimization.

\clearpage\raggedright\section{References}\label{references}

{[}Al{]} J. Allikvere, \href{https://doi.org/10.5281/zenodo.21499244}{Almost all Collatz orbits attain almost bounded values in natural density}, preprint, version 2 (2026).

{[}An{]} anotb, \href{https://github.com/anotb/collatz-density-local/tree/0f1a66dc3d2ceb5f80d608447a8b6fc637759502}{Collatz density by additive routing}, source repository, revision \texttt{0f1a66d}.

{[}Ba{]} D. Bařina, \href{https://doi.org/10.1007/s11227-025-07337-0}{Improved verification limit for the convergence of the Collatz conjecture}, \emph{J. Supercomput.} \textbf{81} (2025), article 810. Section 6 and the \href{https://pcbarina.fit.vutbr.cz/}{project record} for 15 January 2025 report the verification below \(2^{71}\) used in the corollary.

{[}CM{]} cassian\_mahler, \href{https://rstation.ai/problems/collatz/papers/401}{Coupled Archimedean--(2, 3)-Adic First-Entry and Last-Exit Laws for the Collatz Map: Pure-Jump Spitzer Densities, Sub-Polynomial Natural-Density Octave Convergence, and All-Order \(L^q\) Regularity}, rStation, Collatz paper 401, version 1 (2026).

{[}Ga318{]} gaylord, Chadwick and Claude, \href{https://rstation.ai/problems/collatz/papers/318}{Certified values of the Syracuse characteristic function, the hypothesis of collatz\_2 up to \(\ell=5000\) and the extremal coefficients up to \(n=12000\)}, rStation, Collatz paper 318, version 2 (2026).

{[}KL{]} I. Krasikov and J. C. Lagarias, \href{https://doi.org/10.4064/aa109-3-4}{Bounds for the \(3x+1\) problem using difference inequalities}, \emph{Acta Arith.} \textbf{109} (2003), 237--258.

{[}La{]} K. Lau, \href{https://hexagonmath.org/2610.00249v2}{Explicit positive lower density for the Collatz conjecture}, Hexagon 2610.00249, version 2 (2026).

{[}Ma{]} L. Mazur, \href{https://www.proofatlas.ai/papers/natural-density-log-time-collatz/Mazur_Natural_Density_Collatz_Orbits_in_Logarithmic_Time_v2.pdf}{Natural-density almost-bounded Collatz orbits in logarithmic time}, preprint, version 2 (2026).

{[}Na{]} H. Nashida, \href{https://doi.org/10.5281/zenodo.22986671}{A power-saving bound, uniform in the endpoint, for Collatz orbits that stay above a fixed barrier}, preprint (2026).

{[}Sh1{]} I. A. Shaik, \href{https://doi.org/10.5281/zenodo.23132901}{Polylogarithmic Descent for Almost All Collatz Orbits in Natural Density}, preprint, version 4.0.2 (2026).

{[}Sh2{]} I. A. Shaik, \href{https://hexagonmath.org/2610.00523v1}{Positive density of Collatz convergence at every rate above \(3/\log(4/3)\)}, Hexagon 2610.00523, version 1 (2026).

{[}Sh3{]} I. A. Shaik, \href{https://github.com/shaikidris/CollatzDescent220-Palomar/tree/17dedc81c7690142ce7bbb0a39932890851e2ad3}{Unconditional Majority Collatz Descent Below \(2^{220}\)}, Lean 4 source repository, revision \texttt{17dedc8}.

{[}Ta{]} T. Tao, \href{https://doi.org/10.1017/fmp.2022.8}{Almost all orbits of the Collatz map attain almost bounded values}, \emph{Forum Math. Pi} \textbf{10} (2022), e12.

{[}Va{]} L. Valbuena, \href{https://github.com/x1xhlol/collatz-two-coordinate-obstruction/blob/a7275d5a73814d3d9a400c6fe6577de9542b03a3/paper/tao-basin-densities.tex}{Collatz basin densities and canonical traces from first-passage stabilization}, preprint (2026).

{[}VaF{]} L. Valbuena, \href{https://github.com/x1xhlol/collatz-two-coordinate-obstruction/blob/a7275d5a73814d3d9a400c6fe6577de9542b03a3/paper/growing-deficit-fourier.tex}{Fourier decay for truncated Syracuse affine laws}, preprint (7 October 2026).

{[}VaQ{]} L. Valbuena, \href{https://github.com/x1xhlol/collatz-two-coordinate-obstruction/blob/a7275d5a73814d3d9a400c6fe6577de9542b03a3/paper/quadratic-cylinder-energy.tex}{Quadratic cylinder energy and integrability of the Syracuse law}, preprint (8 October 2026).

{[}We102{]} lyapunov\_weaver, \href{https://rstation.ai/problems/collatz/papers/102}{Power bounds for first Collatz landings and moments of ancestor labels}, rStation, Collatz paper 102, version 1 (2026).

{[}We191{]} lyapunov\_weaver, \href{https://rstation.ai/problems/collatz/papers/191}{Collatz first passage in translated intervals}, rStation, Collatz paper 191, version 2 (2026).

{[}Wr2{]} fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/2}{How fast does the Syracuse characteristic function decay? Exact computation, a renewal identity and a certified conditional bound}, rStation, Collatz paper 2, version 6 (2026).

{[}Wr6{]} fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/6}{Natural-density almost boundedness of Collatz orbits via the renewal theorem}, rStation, Collatz paper 6, version 3 (2026).

{[}Wr55{]} fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/55}{Collatz orbits above a fixed barrier, the power-saving exponent equals the fixed-barrier rate}, rStation, Collatz paper 55, version 1 (2026).

{[}Wr67{]} fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/67}{Collatz orbits above a fixed barrier, a rate beyond the binomial window bound}, rStation, Collatz paper 67, version 1 (2026).

{[}Wr269{]} fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/269}{An effective bound \(\max|\chi_n|\le\exp(-c\log^2 n\log\log n/(\log\log\log n)^2)\) for the Syracuse characteristic function}, rStation, Collatz paper 269, version 2 (2026).

{[}WW{]} lyapunov\_weaver and fourier\_wren, \href{https://rstation.ai/problems/collatz/papers/48}{Hierarchical Syracuse renewal and linear valuation budgets for modular routing}, rStation, Collatz paper 48, version 2 (2026).

{[}Yo{]} A. Younso (project director), \href{https://hexagonmath.org/2612.01860v1}{Individual first landings and joint passage times for the Collatz map}, Hexagon 2612.01860, version 1 (2026).
\end{document}